\pdfoutput=1
\documentclass[11pt,letterpaper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{array}
\usepackage{cancel}
\usepackage{cite}
\usepackage{enumitem}
\usepackage[hyphens]{url}
\usepackage{newpxtext}
\usepackage{newpxmath}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{makecell}
\usepackage{multirow}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{xltabular}
\usepackage{graphicx}
\usepackage{float}
\usepackage{placeins}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{etoolbox}
\usepackage{fancyhdr}

\usepackage[left=1in,right=1in,top=0.95in,bottom=0.93in,
  headheight=16pt,headsep=13pt,footskip=23pt]{geometry}
\definecolor{refblue}{RGB}{20,78,119}
\usepackage[pdfencoding=auto,colorlinks=true,pdfstartview=FitH,
  linkcolor=refblue,citecolor=refblue,urlcolor=refblue,
  pdfauthor={Ruochen Yuan},
  pdftitle={Multi-UAV Trajectory Planning via Asymmetric Nash Bargaining},
  pdfkeywords={trajectory planning, multirotor, Nash bargaining, collision avoidance, swarms},
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,final]{hyperref}
\usepackage{algorithm}
\usepackage[noend]{algpseudocode}

\selectfont
\setlist{topsep=3pt, partopsep=0pt, parsep=0.5pt, itemsep=2pt}
\def\bse{\begin{subequations}}
\def\ese{\end{subequations}}
\def\bbm{\begin{bmatrix}}
\def\ebm{\end{bmatrix}}
\def\bpm{\begin{pmatrix}}
\def\epm{\end{pmatrix}}
\def\bvm{\begin{vmatrix}}
\def\evm{\end{vmatrix}}

\newcommand{\Real}{\mathbb{R}}

\newcommand{\IntSet}{\mathbb{Z}}
\newcommand{\Natural}{\mathbb{N}}
\newcommand{\E}{\mathbf{E}}
\newcommand{\W}{\mathbf{W}}
\newcommand{\Prob}{\mathbf{P}}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\PosSym}{PosSym}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Proj}{Proj}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\SE}{\mathrm{SE}(3)}
\newcommand{\so}{\mathfrak{so}(3)}
\newcommand{\set}[2]{\{\,#1\mid#2\,\}}

\newcommand{\ee}{\mathrm{e}}

\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\J}{\mathcal{J}}
\newcommand{\fE}{\mathfrak{E}}

\newcommand{\bx}{\mathbf{x}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\bv}{\mathbf{v}}
\newcommand{\bfunc}{\mathbf{f}}
\newcommand{\bgfunc}{\mathbf{g}}
\newcommand{\bp}{\mathbf{p}}
\newcommand{\bq}{\mathbf{q}}
\newcommand{\bc}{\mathbf{c}}

\newcommand{\bn}{\mathbf{n}}
\newcommand{\bR}{\mathbf{R}}
\newcommand{\bT}{\mathbf{T}}
\newcommand{\bQ}{\mathbf{Q}}
\newcommand{\bM}{\mathbf{M}}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bI}{\mathbf{I}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bh}{\mathbf{h}}
\newcommand{\bZero}{\mathbf{0}}
\newcommand{\btheta}{\boldsymbol{\theta}}

\newcommand{\bxi}{\boldsymbol{\xi}}
\newcommand{\btau}{\boldsymbol{\tau}}
\newcommand{\blambda}{\boldsymbol{\lambda}}
\newcommand{\bmu}{\boldsymbol{\mu}}
\newcommand{\bLambda}{\boldsymbol{\Lambda}}
\newcommand{\bomega}{\boldsymbol{\omega}}
\newcommand{\bnu}{\boldsymbol{\nu}}
\newcommand{\bzeta}{\boldsymbol{\zeta}}
\newcommand{\bchi}{\boldsymbol{\chi}}
\newcommand{\bSigma}{\boldsymbol{\Sigma}}

\newtheoremstyle{result}{7pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}%
  {\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\makeatletter
\renewcommand\floatc@ruled[2]{{\@fs@cfont #1.}\enspace #2\par}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \sbox\@tempboxa{\normalsize #1{#2.}\enspace #3}%
    \ifdim\wd\@tempboxa>\hsize {\normalsize #1{#2.}\enspace #3}%
    \else \hbox to\hsize{\hfil\box\@tempboxa\hfil}\fi
    \endgraf\vskip\abovecaptionskip}\hss}}}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6> rsfs5 <6-8> rsfs7 <8-> rsfs10}{}
\def\section{\@startsection{section}{1}%
  \z@{1.05\linespacing\@plus.3\linespacing}{.45\linespacing}%
  {\normalfont\large\bfseries\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{.75\linespacing\@plus.2\linespacing}{.25\linespacing}%
  {\normalfont\normalsize\bfseries}}
\patchcmd{\proof}{\topsep6\p@\@plus6\p@}{\topsep4\p@\@plus2\p@}{}{}
\apptocmd{\normalsize}{%
  \abovedisplayskip=6.5pt plus 2pt minus 2pt
  \belowdisplayskip=6.5pt plus 2pt minus 2pt
  \abovedisplayshortskip=3.5pt plus 1.5pt minus 1pt
  \belowdisplayshortskip=4.5pt plus 1.5pt minus 1pt
}{}{}
\makeatother
\AtBeginEnvironment{theorem}{\needspace{3\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{3\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{2.5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{3\baselineskip}}
\AtBeginEnvironment{definition}{\needspace{3\baselineskip}}
\AtBeginEnvironment{remark}{\needspace{2.5\baselineskip}}

\algrenewcommand\algorithmiccomment[1]{\hfill{\color{black!62}\scriptsize$\triangleright$\;#1}}
\algblockdefx[ParFor]{ParFor}{EndParFor}[1]{\textbf{for all }#1\textbf{ in parallel do}}{}
\algnotext{EndParFor}

\allowdisplaybreaks[2]
\definecolor{PassGreen}{RGB}{18, 122, 68}
\definecolor{FailRed}{RGB}{178, 34, 34}
\newcommand{\Praeludium}{\textsc{Praeludium}}
\DeclareMathOperator{\adj}{adj}

\DeclareMathOperator{\Vol}{Vol}

\newcommand{\fF}{\mathfrak{F}}
\newcommand{\bfm}{\mathbf{m}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\bC}{\mathbf{C}}
\newcommand{\AuditPass}{\leavevmode{\color{PassGreen}\textbf{$\checkmark$}}}
\newcommand{\AuditFail}{\leavevmode{\color{FailRed}\textbf{$\times$}}}

\newcommand{\Section}[1]{Section~\ref{#1}}
\newcommand{\App}[1]{Appendix~\ref{#1}}
\pretocmd{\subsection}{\needspace{7\baselineskip}}{}{}
\newcommand{\smallhead}[1]{\par\smallskip\needspace{4.5\baselineskip}\noindent\textbf{#1.}\enspace\nopagebreak}

\title[Multi-UAV Trajectory Planning via Asymmetric Nash Bargaining]%
  {Multi-UAV Trajectory Planning via Asymmetric Nash Bargaining}
\author{Ruochen Yuan}
\address[R. Yuan]{School of Mathematical Sciences, Xiamen University,
  Xiamen, Fujian 361005, P. R. China}
\date{December 14, 2026}

\begin{document}
\begin{abstract}
Planning collision-free trajectories for large multirotor fleets requires balancing two competing demands: resolving attitude-dependent clearances in narrow passages while keeping computation tractable as thousands of vehicles interact. We present \Praeludium{}, a unified trajectory planner built around asymmetric Nash bargaining. Extending minimum-control spline planning to multi-vehicle teams on a shared physical clock, we model rigid airframes with oriented ellipsoids and pair them with thrust-aligned downwash envelopes. Each vehicle receives a bargaining weight from its residual maneuverability under directed blocking, while a smooth log--quadratic bargaining potential raises the marginal cost of yielding as remaining control effort tightens. Using an active geometric conflict graph, we solve small clusters jointly via a blockwise augmented Lagrangian method and initialize large clusters as deformable constant-mass ellipsoidal groups before lifting back to individual refinement with exact Verlet neighbor screening and post-merge constraint rechecking. We derive closed-form narrow-passage attitude thresholds, bargaining force ratios, augmented Lagrangian convergence conditions, and continuous-time intersample separation bounds. Closed-loop simulations validate the approach across scales: 32 vehicles cross a narrow aperture in 16 opposing waves at up to 24.62\,m/s with zero violations; 50-vehicle dynamic-obstacle, mid-flight fault, and batched PX4 software-in-the-loop benchmarks pass all checks while freezing over 85\% of unaffected trajectories during local replanning; and 10,000-vehicle simulations in cluttered column forests run on a single workstation, achieving zero body, column, or wall collisions in a 42-column random forest and zero violations across all checks in two 240-column single-ring benchmarks.
\end{abstract}
\maketitle

\section*{Introduction}\label{sec:intro}
\addcontentsline{toc}{section}{Introduction}

Suppose two multirotors must cross a narrow doorway simultaneously at the same altitude from opposite directions. If each vehicle has a flat-hover span of~$0.50\,\mathrm m$, flying side by side requires~$1.00\,\mathrm m$ of width, exceeding a~$0.80\,\mathrm m$ opening. Rolling the airframes shrinks their lateral width, yet simultaneously rotates their vertical profiles and redirects their rotor downwash wakes. Whether the pair clears the opening depends on how their attitudes and trajectories couple near the frame, how accurately the flight controller tracks the maneuver, and how consecutive waves avoid interfering with one another.

Scaling the same planning problem to~$10\,000$ vehicles introduces~$49\,995\,000$ unordered vehicle pairs at every instant. Most pairs stay far apart, while a dense intersection can couple hundreds or thousands of vehicles into a single interacting cluster. Choosing a uniform modeling fidelity across the entire fleet either wastes computation in open airspace or misses attitude-critical clearances inside narrow bottlenecks. We therefore allocate modeling detail according to which trajectories actively constrain one another, and recheck all omitted pairs whenever trajectories are updated.

\smallhead{Related work}
Single-vehicle planning via differential flatness and minimum-control splines (MINCO) reduces trajectory optimization to unconstrained search over interior waypoints and segment durations~\cite{wang2022gcopter}. Extending this formulation to teams requires aligning independently timed splines on a common physical clock. Prior downwash-aware and hierarchical planners capture vertical wake exclusion and priority ordering~\cite{preiss2017downwash,honig2018trajectory,luis2020online,park2020efficient}, whereas large-angle maneuvers in tight openings couple body tilt directly with both lateral clearance and wake direction. We capture this coupling through exact ellipsoid contact functions~\cite{perram1985hard,wang2001algebraic} for rotated oblate airframes paired with thrust-aligned downwash ellipsoids.

For local multi-agent coordination, geometric decentralized methods such as reciprocal velocity obstacles and buffered Voronoi cells enforce pairwise separation online~\cite{vandenberg2011reciprocal,zhou2017fast}, decentralized trajectory planners such as EGO-Swarm and MADER optimize each vehicle sequentially against neighbor predictions~\cite{zhou2021egoswarm,zhou2022swarm,tordesillas2022mader}, and distributed consensus algorithms exchange trajectory copies~\cite{shorinwa_part1,shorinwa_part2}. In a tight aperture where both vehicles have room to roll and share clearance, freezing one trajectory often eliminates mutually feasible bilateral maneuvers. We therefore optimize active small clusters jointly, using an asymmetric Nash bargaining objective~\cite{nash1950bargaining,kalai1977nonsymmetric} to allocate yielding effort according to maneuverability and remaining effort while retaining geometric safety as explicit hard constraints.

When conflicts link hundreds or thousands of vehicles, direct all-pair coupling becomes prohibitive. Inspired by deformable formation planning~\cite{lewis1997virtual,alonsomora2017formation,quan2022formation} and macroscopic crowd transport models~\cite{benamou2000computational,maury2010macroscopic}, we group nearby co-directed vehicles into constant-mass deformable ellipsoids to resolve corridor allocation and compression timing at coarse scale, then lift the resulting group motion to individual trajectories for sparse joint refinement and full-resolution verification.

\smallhead{Overview and contributions}
We unify conflict-graph screening, deformable-group initialization, individual refinement and post-merge verification in the planner \Praeludium{}:
\begin{enumerate}[label=\textbf{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item \textbf{Attitude-coupled hard geometry and smooth Nash bargaining.} \Section{sec:operators} and~\Section{sec:model} develop closed-form derivatives for oriented ellipsoids, corridor walls and directed downwash, establish narrow-passage attitude thresholds (Theorem~\ref{thm:main_se3_feas}), show why fixed smooth geometric penalties admit residual penetration under normal loads (Theorem~\ref{thm:main_obstruction_conv}), and introduce a globally smooth log--quadratic bargaining potential with explicit yielding-force ratios and effort-margin bounds (Theorem~\ref{thm:main_nbs}).
  \item \textbf{Conflict-cluster decomposition and augmented Lagrangian optimization.} Built on communication neighborhoods, \Section{sec:solver} partitions active risk pairs into independent clusters solved by a blockwise augmented Lagrangian method with diagonal preconditioning and safeguarded Newton screening. Merging and rechecking omitted pairs restores full discrete stationarity in finitely many restarts (Proposition~\ref{prop:disc_invariance}, Theorem~\ref{thm:phr_alm_conv}), complemented by continuous-time intersample separation bounds in~\App{app:trust_cert}.
  \item \textbf{Directed maneuverability, deformable groups and large-scale lifting.} \Section{sec:mobility} measures residual maneuverability under directed blocking (reverting to communication degree when blocking perception is absent) to set both individual bargaining weights and effective inertia. \Section{sec:fluid_mode4b} coordinates large conflict clusters through nine-DOF deformable ellipsoids using symmetric cofactor gradients, harmonic potential-flow guides, primal--dual partition pruning and exact Verlet neighbor lists before refining all vehicles individually.
\end{enumerate}

The remainder of the paper develops the trajectory representation and separation operators (\Section{sec:operators}), the cooperative bargaining formulation (\Section{sec:model}), the conflict-graph solver (\Section{sec:solver}), the deformable-group layer (\Section{sec:fluid_mode4b}), closed-loop simulations from two to~$10\,000$ vehicles (\Section{sec:gc_benchmarks}) and conclusions (\Section{sec:conclusion}), with notation tables, proofs and extensions gathered in Appendices~\ref{sec:notation}--\ref{app:extensions}.
\section{Individual trajectories and geometric separation}
\label{sec:operators}

We represent each vehicle by a spline with its own segment durations. To compare two vehicles we evaluate both splines at the same physical time and recover the two attitudes from the flat outputs. This section gives the maps needed to differentiate that comparison with respect to the waypoints and durations.

\subsection{Interaction graph and flat outputs}
\label{sec:flat_minco}

Let~$\cV=\{1,\dots,N\}$ index a fleet of differentially flat multirotors. Their dimensions and dynamics may differ. In the directed graph~$\cG^{\mathrm{comm}}(t)=(\cV,\cE^{\mathrm{comm}}(t))$, an edge points from the source of information to its recipient~\cite{shorinwa_part1,shorinwa_part2}. We write
\begin{equation}
  \cN_i^+(t) := \set{j \in \cV \setminus \{i\}}{(j, i) \in \cE^{\mathrm{comm}}(t)},
  \qquad
  \cN_i^-(t) := \set{k \in \cV \setminus \{i\}}{(i, k) \in \cE^{\mathrm{comm}}(t)}\,,
  \label{eq:neighbors}
\end{equation}
for the incoming and outgoing neighbors of~$i$, respectively. For undirected links we use~$\cN_i=\cN_i^+=\cN_i^-$. Vehicle~$i$ receives~$\cI_i(t)=\{\cI_{j\to i}(t)\}_{j\in\cN_i^+}$. We assume that planning data reach the recipients without delay.

We distinguish the pairs that we can check from those that we optimize together. The candidate set~$\cE^{\mathrm{col}}$ consists of unordered pairs~$\{i,j\}$ drawn from~$j\in\cN_i^+\cup\cN_i^-$. Centralized planning can use all pairs. An initial geometric test on the shared trajectories selects a subset~$\cE_{\mathrm{act}}$ of active pairs. The connected components of~$(\cV,\cE_{\mathrm{act}})$ form a partition~$\cV=\bigsqcup_{q=1}^Q\cC_q$. We call each component a \emph{conflict cluster}. We repeat the test after updating the trajectories (\Section{sec:mode_decomp}).

When local sensing cannot resolve which maneuvers a neighbor blocks, we use the degree of the communication graph as a proxy for mobility. With~$\beta_\pm\ge0$ and~$\beta_++\beta_->0$, set
\begin{equation*}
  \deg_{\mathrm{eff}}(i)=\beta_+|\cN_i^+|+\beta_-|\cN_i^-|\,,
  \qquad \mathrm{DoF}_i^{\mathrm{deg}}=(1+\deg_{\mathrm{eff}}(i))^{-1}\,.
\end{equation*}
The geometric measure in~\Section{sec:mobility} distinguishes neighbors that block different portions of the same maneuver set.

\smallhead{Flatness map}
Consider~$\dot{\bx}_r=\bfunc_r(\bx_r)+\bgfunc_r(\bx_r)\bu_r$. On a regular flatness chart, a flat output~$\bz_r\colon[0,T_r]\to\Real^{m_r}$ determines the state and control through finitely many derivatives~\cite{fliess1995flatness,mellinger2011minimum,richter2016polynomial,faessler2018flatness,wang2022gcopter}. Write~$\bz_r^{[k]}=(\bz_r^\top,\dot{\bz}_r^\top,\ldots,(\bz_r^{(k)})^\top)^\top$. The reconstruction orders~$k_{x,r}$ and~$k_{u,r}$ depend on the vehicle model. We use the maps
\begin{equation}
  \bx_r(t) = \Psi_{\bx,r}\big(\bz_r^{[k_{x,r}]}(t)\big), \qquad
  \bu_r(t) = \Psi_{\bu,r}\big(\bz_r^{[k_{u,r}]}(t)\big).
  \label{eq:flat_map}
\end{equation}
The pose~$\mathbf g_r=(\bR_r,\bp_r)\in\SE$ consists of the center of mass~$\bp_r\in\Real^3$ and the rotation~$\bR_r\in\SO$ from body to world coordinates. If~$[\bu]_\times\bv=\bu\times\bv$, then the body angular velocity satisfies~$\dot{\bR}_r=\bR_r[\bomega_r]_\times$~\cite{murray1994mathematical}. For the models considered here, the map~$\Psi_r^{\mathrm{SE}}$ sends~$\bz_r^{[3]}$ to~$(\bp_r,\dot{\bp}_r,\bR_r,\bomega_r)$. We denote its differential in reverse mode by~$\Psi_r^*$. After arrival we extend the flat output and pose by their final values, with zero translational and angular velocities. We require terminal derivatives compatible with this hover extension to the order used by each constraint.

\smallhead{Spline representation}
Fix~$s_r\ge3$ and~$\W_r\in\PosSym(m_r)$. We use the squared derivative integral as a measure of control effort. The choices~$s_r=3$ and~$4$ penalize jerk and snap, respectively. The quantity
\begin{equation}
  E_r(\bz_r,T_r):=\int_0^{T_r}\big(\bz_r^{(s_r)}(t)\big)^\top\W_r\,\bz_r^{(s_r)}(t)\dd t
  \label{eq:energy_def}
\end{equation}
measures smoothness in the chosen flat coordinates.

Prescribe endpoint derivatives~$(\bar{\bz}_{r,o},\bar{\bz}_{r,f})$ through order~$s_r-1$, interior waypoints~$\bq_r\in\Real^{m_r(M_r-1)}$ and durations~$\bT_r\in(T_{\min},\infty)^{M_r}$ with~$T_{\min}\ge0$. Write~$T_r=\sum_{p=1}^{M_r}T_{r,p}$. For these data the unique minimizer of~\eqref{eq:energy_def} is a piecewise polynomial of degree at most~$2s_r-1$ with~$C^{2s_r-2}$ continuity at the knots. This is the position-interpolation case of the MINCO optimality conditions~\cite[Theorem~2]{wang2022gcopter}, applied to~$\W_r^{1/2}\bz_r$. The coefficients solve a nonsingular banded system~$\bM_r(\bT_r)\bc_r=\mathbf b_r(\bq_r)$. Varying the prescribed waypoints and durations gives the family~$\mathfrak T_{\mathrm{MINCO}}$.

\begin{definition}[MINCO map and adjoint~\cite{wang2022gcopter}]
\label{def:minco_op}
For vehicle~$r$ take the coordinates~$\btheta_r=(\bq_r,\btau_r)\in\Real^{d_r}$ with~$d_r=m_r(M_r-1)+M_r$.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=1.9em, itemsep=2pt]
  \item The componentwise map~$\Phi_T$ from~$\Real^{M_r}$ onto~$(T_{\min},\infty)^{M_r}$ is given by
  \begin{equation}
    T_{r,p} = T_{\min} + \phi(\tau_{r,p}), \qquad
    \phi(\tau) :=
    \begin{cases}
      \frac{1}{2}\tau^2 + \tau + 1, & \tau \ge 0, \\[2pt]
      \dfrac{2}{\tau^2-2\tau+2}, & \tau<0\,.
    \end{cases}
    \label{eq:time_diffeo}
  \end{equation}
  At zero the two branches agree in value, first derivative and second derivative, all equal to one. Each branch has positive derivative, and the endpoint limits are zero and infinity. Hence~$\Phi_T$ is a~$C^2$ diffeomorphism.

  \item Solving the banded system by a permuted LU factorization defines the map
  \begin{equation}
    \cM_r: \btheta_r = (\bq_r, \btau_r) \longmapsto \big(\bc_r(\bq_r, \bT_r),\, \bT_r\big),
    \qquad \bT_r = \Phi_T(\btau_r),
    \label{eq:minco_fwd}
  \end{equation}
  which imposes the endpoint, interpolation and continuity conditions exactly. We abbreviate the resulting effort by~$E_r(\btheta_r)$. At fixed order and output dimension the solve costs~$O(M_r)$ operations.

  \item For a differentiable scalar function~$\mathcal F(\bc_r,\bT_r)$, reuse the factors to solve~$\bM_r^\top\mathbf G_r=\partial\mathcal F/\partial\bc_r$. The pullback is
  \begin{equation}
    \begin{aligned}
      \nabla_{\bq_r}\mathcal F
        &=\cM_{r,\bq}^*\!\left(\frac{\partial\mathcal F}{\partial\bc_r}\right)\,,\\
      \nabla_{\btau_r}\mathcal F
        &=\diag\!\big(\phi'(\btau_r)\big)
          \left[\cM_{r,\bT}^*\!\left(\frac{\partial\mathcal F}{\partial\bc_r}\right)
                +\frac{\partial\mathcal F}{\partial\bT_r}\right]\,.
    \end{aligned}
    \label{eq:minco_pullback}
  \end{equation}
  Here~$\cM_{r,\bq}^*$ extracts the waypoint rows of~$\mathbf G_r$. The duration term is
  \begin{equation*}
    [\cM_{r,\bT}^*(\partial\mathcal F/\partial\bc_r)]_p
      =-\Tr\!\left(\mathbf G_r^\top\frac{\partial\bM_r}{\partial T_{r,p}}\bc_r\right)\,.
  \end{equation*}
  Indeed, differentiating the system gives~$\bM_r\,\delta\bc_r=\delta\mathbf b_r-(\delta\bM_r)\bc_r$. Pairing with~$\mathbf G_r$ yields both terms. The adjoint solve and contractions also take~$O(M_r)$ operations.
\end{enumerate}
\end{definition}

\subsection{Oriented ellipsoids}
\label{sec:ellipsoid}

A sphere gives a convenient clearance test for swarm planning~\cite{honig2018trajectory,zhou2021egoswarm,zhou2022swarm}. Its projected width is independent of attitude. To account for roll in a confined passage~\cite{liu2018se3}, we use the space~$\fE=\Real^3\times\overline{\PosSym(3)}$. The pair~$\cE=(\bp,\bQ)$ represents the set~$\{\bp+\bQ^{1/2}\bxi:\|\bxi\|_2\le1\}$. We write~$\fE^\circ$ for the positive definite case and identify~$(\bp,\bZero)$ with the point~$\{\bp\}$. A pose~$\mathbf g=(\bR,\bp)\in\SE$ acts on a body-fixed ellipsoid by
\begin{equation}
  \mathbf g\cdot\cE_0=\big(\bR\bp_0+\bp,\bR\bQ_0\bR^\top\big)\,.
  \label{eq:se3_ellipsoid_action}
\end{equation}
With~$\langle\bu,\bv\rangle=\bu^\top\bv$, the support function is
\begin{equation*}
 s_{\cE}(\bv)=\sup_{\bx\in\cE}\langle\bv,\bx\rangle
   =\langle\bv,\bp\rangle+\sqrt{\langle\bv,\bQ\bv\rangle}\,.
\end{equation*}
The last equality follows by maximizing a linear form on the unit ball~\cite{boyd2004convex}.

For a box~$\cB_r^{\mathrm{box}}=\prod_{\iota=x,y,z}[-l_{\iota,r}/2,l_{\iota,r}/2]$, the minimum-volume enclosing ellipsoid is~$\cE_r^0=(\bZero,\E_r^2)$ with
\begin{equation*}
 \E_r=\diag(a_r,b_r,c_r)
   =\tfrac{\sqrt3}{2}\diag(l_{x,r},l_{y,r},l_{z,r})\,.
\end{equation*}
Indeed, after diagonal rescaling to the unit cube, uniqueness and symmetry force the minimizer to be the ball through its vertices~\cite{john1948extremum,boyd2004convex}. Rescaling back gives the displayed matrix. We order the axes so that~$a_r\ge b_r\ge c_r$. At time~$t$ the envelope is~$\cE_r(t)=(\bp_r(t),\bR_r(t)\E_r^2\bR_r(t)^\top)$. Compare it with the ball of radius~$R_r=\tfrac12\sqrt{l_{x,r}^2+l_{y,r}^2+l_{z,r}^2}$ in Figure~\ref{fig:ellipsoid_se3}.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=1.9em, itemsep=2pt]
  \item The ellipsoid has volume~$V_{\cE,r}=\tfrac{\sqrt3\pi}{2}l_{x,r}l_{y,r}l_{z,r}$. The arithmetic--geometric mean inequality for the squared side lengths gives~$V_{\cE,r}\le V_{\cS,r}=\tfrac{4\pi}{3}R_r^3$, with equality only for a cube. For~$l_x=l_y=5l_z$ the ellipsoid occupies about~$35.7\%$ of the ball's volume and~$c_r\simeq0.243R_r$.
  \item Let~$\Pi=(\bn,d)$ denote the half-space~$\langle\bn,\bx\rangle\le d$, with~$\|\bn\|_2=1$. The support function characterization of inclusion~\cite{schneider2014convex} gives~$\cE_r(t)\subseteq\Pi$ precisely when
  \begin{equation}
    \langle \bn, \bp_r(t) \rangle + \big\|\E_r \bR_r(t)^\top \bn\big\|_2 \le d,
    \label{eq:se3_support}
  \end{equation}
  Thus, between parallel walls of separation~$2c_r<W<2R_r$, a centered ellipsoid fits with its short axis normal to the walls. We add the thrust and attitude constraints in the next section.
\end{enumerate}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig01_ellipsoid_se3.pdf}
  \caption{Minimum-volume L\"owner--John ellipsoid~$\cE_r^0$ versus enclosing sphere~$\cS_r^0$ for an oblate airframe ($l_x=l_y=5l_z$): (a)~three-dimensional geometry ($V_{\cE}/V_{\cS}\approx35.7\%$, $c_r\approx0.243R_r$); (b)~narrow-passage roll transit ($2c_r<W<2R_r$), where the rolled ellipsoid clears the walls while the enclosing sphere intersects both sides.}
  \label{fig:ellipsoid_se3}
\end{figure}

Throughout, a residual is feasible when it is nonpositive. A tilde denotes a prescribed enlargement of a body envelope, with semiaxes~$\tilde a_r\ge\tilde b_r\ge\tilde c_r>0$. We distinguish the instantaneous clearance test from a bound on the rate at which clearance is lost.

\begin{definition}[Separation and approach rate]
\label{def:sep_ops}
\leavevmode
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item For~$\cE_i=(\bp_i,\bQ_i)\in\fE$ with~$\bQ_1+\bQ_2\in\PosSym(3)$, let~$\Delta\bp=\bp_1-\bp_2$. We use the ellipsoid contact function~\cite{perram1985hard,rimon1997obstacle} and the dimensionless residual
  \begin{equation}
    \begin{gathered}
      \bM(\sigma) := \frac{1}{1 - \sigma}\bQ_1 + \frac{1}{\sigma}\bQ_2 \in \PosSym(3), \qquad
      K(\sigma; \cE_1, \cE_2) := \Delta\bp^\top \big(\bM(\sigma)\big)^{-1}\Delta\bp, \\[2pt]
      \cK(\cE_1, \cE_2) := \sup_{\sigma \in (0, 1)} K(\sigma; \cE_1, \cE_2), \qquad
      h(\cE_1, \cE_2) := 1 - \cK(\cE_1, \cE_2).
    \end{gathered}
    \label{eq:sep_ops}
  \end{equation}

  \item The residual at a stationary wall, measured in meters, is
  \begin{equation}
    h_{\mathrm{wall}}(\cE, \Pi) := s_{\cE}(\bn) - d = \langle \bn, \bp \rangle + \sqrt{\langle \bn, \bQ\bn \rangle} - d \in \Real.
    \label{eq:wall_margin_op}
  \end{equation}
  For a ball~$\cB(\mathbf o,R)$, the center test is~$h_{\mathrm{sph}}(\{\bp\},\cB(\mathbf o,R))=\|\bp-\mathbf o\|_2^2/R^2-1$. Replacing~$R$ by~$R-\tilde a_r>0$ suffices for containment of the entire body.

  \item Along a trajectory let~$h(t)$ be the pair or wall residual. For~$\gamma>0$, $h_0>0$ and~$\gamma_2\ge0$, define the first-order control barrier function (CBF) residual~\cite{ames2017cbf,ames2019cbf,wang2017safety} and its far-field modification by
  \begin{equation}
    \cD_\gamma[h](t) := \dot{h}(t) + \gamma\,h(t),
    \qquad
    \widetilde{\cD}_\gamma[h](t) := \dot{h}(t) + \gamma\,h(t) - \gamma_2\,\big|-h(t) - h_0\big|_+^2.
    \label{eq:cbf_op}
  \end{equation}
\end{enumerate}
\end{definition}

Here~$|x|_+=\max\{x,0\}$. The modification vanishes for~$h\ge-h_0$. For fixed positive semiaxes and bounded angular velocities, the rotational terms in~$\dot h$ grow at most quadratically in the distance between centers. When~$\gamma_2>0$, the negative term in~\eqref{eq:cbf_op} grows in magnitude as the fourth power. This permits a distance test for remote pairs (Proposition~\ref{prop:newton_accel}).

For distinct centers the maximizing parameter~$\sigma^\star$ is unique. The first variation of~$\cK$ at fixed~$\sigma^\star$ is exact because~$K_\sigma(\sigma^\star)=0$~\cite{bonnans2000perturbation}. The derivative of the rate residual requires one additional scalar calculation.

\begin{proposition}[Pose derivatives and the rate adjoint]
\label{thm:ellipsoid_calc}
Set~$\bnu(\sigma)=\bM(\sigma)^{-1}\Delta\bp$ and~$\bM_\sigma=\bQ_1/(1-\sigma)^2-\bQ_2/\sigma^2$.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item For two positive definite ellipsoids, disjointness, external tangency and intersection of the interiors correspond to~$h<0$, $h=0$ and~$h>0$, respectively~\cite{perram1985hard,wang2001algebraic}. A common rigid motion leaves~$h$ unchanged. For~$\Delta\bp\ne\bZero$,
  \begin{equation}
    K_\sigma(\sigma) = -\langle \bnu, \bM_\sigma\bnu \rangle,
    \qquad
    K_{\sigma\sigma}(\sigma) = -\frac{2}{\sigma^3(1-\sigma)^3}\,\big\langle \bnu,\, \bQ_2\,\bM(\sigma)^{-1}\bQ_1\bnu \big\rangle < 0,
    \label{eq:K_concavity}
  \end{equation}
  so~$K$ has a unique maximizer~$\sigma^\star\in(0,1)$. In the separate case~$\bQ_2=\bZero$, the supremum occurs as~$\sigma\downarrow0$ and gives
  \begin{equation}
    h\big(\cE_1, \{\bp_2\}\big) = 1 - (\bp_1 - \bp_2)^\top \bQ_1^{-1}(\bp_1 - \bp_2).
    \label{eq:point_limit}
  \end{equation}

  \item Let~$\tilde{\cE}_k=(\bp_k,\bR_k\tilde{\E}_k^2\bR_k^\top)$ for~$k=1,2$. At distinct centers write~$\bnu=\bnu(\sigma^\star)$, $\tilde{\bnu}_k=\bR_k^\top\bnu$, $w_1(\sigma^\star)=1-\sigma^\star$ and~$w_2(\sigma^\star)=\sigma^\star$. The Euclidean and Frobenius gradients and the time derivative are
  \begin{equation}
    \begin{aligned}
       \nabla_{\bp_1}h&=-\nabla_{\bp_2}h=-2\bnu\,,\qquad
       \frac{\partial h}{\partial\bR_k}=
         \frac{2}{w_k(\sigma^\star)}\,\bnu\tilde{\bnu}_k^\top\tilde{\E}_k^2\,,\\
       \dot h&=-2\langle\bnu,\dot{\bp}_1-\dot{\bp}_2\rangle
       +\sum_{k=1}^2\frac{2}{w_k(\sigma^\star)}
         \big\langle\bomega_k,(\tilde{\E}_k^2\tilde{\bnu}_k)\times\tilde{\bnu}_k\big\rangle\,.
    \end{aligned}
    \label{eq:h_pose_grad}
  \end{equation}
  For a fixed wall define~$\tilde{\bn}_r=\bR_r^\top\bn$ and~$s_{\bn}=\|\tilde{\E}_r\tilde{\bn}_r\|_2\ge\tilde c_r>0$. The wall residual is smooth in the pose, with
  \begin{equation}
    \begin{aligned}
       \nabla_{\bp_r}h_{\mathrm{wall}}&=\bn\,,\qquad
       \frac{\partial h_{\mathrm{wall}}}{\partial\bR_r}
         =s_{\bn}^{-1}\bn\tilde{\bn}_r^\top\tilde{\E}_r^2\,,\\
       \dot h_{\mathrm{wall}}&=\langle\bn,\dot{\bp}_r\rangle+
        s_{\bn}^{-1}\big\langle\bomega_r,(\tilde{\E}_r^2\tilde{\bn}_r)\times\tilde{\bn}_r\big\rangle\,.
    \end{aligned}
    \label{eq:h_wall_grad_dot}
  \end{equation}

  \item For~$\mathbf g_{12}=(\mathbf g_1,\mathbf g_2)$ write the rate residual as the following function evaluated at~$\sigma=\sigma^\star(\mathbf g_{12})$,
  \begin{equation*}
    \widehat D(\mathbf g_{12},\dot{\bp}_1,\dot{\bp}_2,\bomega_1,\bomega_2;\sigma)
    =\dot h(\cdot;\sigma)+\gamma(1-K(\sigma))-\gamma_2|K(\sigma)-1-h_0|_+^2\,.
  \end{equation*}
  Introduce the scalar adjoint and the auxiliary vector
  \begin{equation}
    \eta^\star := \frac{1}{K_{\sigma\sigma}(\sigma^\star)}\left.\frac{\partial\widehat{D}}{\partial\sigma}\right|_{\sigma^\star} \in \Real,
    \qquad
    \bzeta := \big(\bM(\sigma^\star)\big)^{-1}\bM_\sigma(\sigma^\star)\bnu \in \Real^3,
    \label{eq:implicit_adj}
  \end{equation}
  For distinct centers the variation in the pose is
  \begin{equation}
    \begin{aligned}
      \delta_{\mathbf g_{12}}\widetilde{\cD}_\gamma[h]&=
        \left.\delta_{\mathbf g_{12}}\widehat D\right|_{\sigma^\star}
        -\eta^\star\left.\delta_{\mathbf g_{12}} K_\sigma\right|_{\sigma^\star}\,,\\
      \delta K_\sigma&=-2\langle\bzeta,\delta\Delta\bp\rangle
       +2\langle\bnu,(\delta\bM)\bzeta\rangle-\langle\bnu,(\delta\bM_\sigma)\bnu\rangle\,.
    \end{aligned}
    \label{eq:cbf_implicit_grad}
  \end{equation}
  Velocity derivatives follow from~\eqref{eq:h_pose_grad} at fixed~$\sigma^\star$. The terms depending on~$\sigma$ only through~$K$ have zero~$\sigma$-derivative there. Their derivative with respect to~$h$ is~$\gamma_{\mathrm{eff}}(h)=\gamma+2\gamma_2|-h-h_0|_+$.
\end{enumerate}
\end{proposition}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig02_separation_contact.pdf}
  \caption{The normal and the contact function. At tangency the normal is parallel to~$\bnu$. For equal spheres of radius~$a$ at distance~$d$ the graph is~$K(\sigma)=(d/a)^2\sigma(1-\sigma)$.}
  \label{fig:separation_calc}
\end{figure}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\FloatBarrier

The proof appears in~\App{app:proofs}; Figure~\ref{fig:separation_calc} illustrates the separating plane, contact normal and concave contact profile~$K(\sigma)$. The point limit will let us test directed downwash, and the same support and contact functions apply to deformable groups in~\Section{sec:fluid_mode4b}. \App{app:extensions} relates a plane to the limit of a large sphere.

\section{Feasible maneuvers and the cost of yielding}
\label{sec:model}

We use geometry to specify which maneuvers are compatible and bargaining to allocate the additional effort of avoidance. We first specify the feasible set independently of the weights assigned to the vehicles.

\subsection{Continuous constraints and passage dimensions}
\label{sec:master_model}

We retain the flatness and spline construction of GCOPTER~\cite{wang2022gcopter}. In extending it to several vehicles we distinguish four types of constraint by where they act and how we enforce them (Table~\ref{tab:constraint_hierarchy}).
\begin{itemize}[leftmargin=1.6em, itemsep=2pt, topsep=3pt]
  \item \textbf{Level 0.} The map~$\Phi_T$ imposes~$T_{r,p}>T_{\min}$. The map~$\cM_r$ enforces endpoint data and continuity, and the regular flatness map reconstructs trajectories satisfying the vehicle dynamics.
  \item \textbf{Level 1.} Let~$\cF_r^{\mathrm{pos}}=\bigcup_{m=1}^{M_{P,r}}\cP_{r,m}$ be a corridor of convex cells~\cite{liu2017planning}. The waypoint between segments~$p$ and~$p+1$ must lie in~$\cP_{r,m(p)}\cap\cP_{r,m(p+1)}$. For polyhedral intersections we write~$\cC_r^{\mathrm{cor}}(\bq_r)=\bA_r^{\mathrm{cor}}\bq_r-\mathbf b_r^{\mathrm{cor}}\le\bZero$. Ball constraints require quadratic or second-order cone inequalities. A surjection~$\bq_r=\Phi_{\mathrm{cor},r}(\bxi_r)$ can eliminate the waypoint constraints~\cite{wang2022gcopter}. For narrow intersections we keep the inequalities explicit to avoid a loss of rank in the parametrization.
\end{itemize}

\smallhead{Level 2. Constraints on one vehicle}
On the local interval~$[0,T_r]$ we split~$\cG_r$ into a geometric part~$\cG_r^{\mathrm{geo}}$ and a part~$\cG_r^{\mathrm{kd}}=[\cG_r^{\mathrm{kin}};\cG_r^{\mathrm{dyn}}]$ for kinematic and dynamic limits.
\begin{enumerate}[label=\textbf{(G\arabic*)}, leftmargin=2.4em, itemsep=2.5pt]
  \item Write the polyhedral cell assigned to segment~$p$ as~$\cP_{r,m(p)}^{\mathrm H}=\bigcap_{i=1}^{F_{r,m(p)}}\Pi_{r,m(p),i}$, or~$\bA_{r,m(p)}\bq\le\mathbf b_{r,m(p)}$, with unit outward normals. Applying~\eqref{eq:wall_margin_op} to each face gives
  \begin{equation}
    \begin{aligned}
      \cG_r^{\mathrm{geo}}\big(\bz_r^{[2]}(t)\big)
      &:= \Big[h_{\mathrm{wall}}\big(\tilde{\cE}_r(t),\, \Pi_{r,m(p),i}\big)\Big]_{i=1}^{F_{r,m(p)}} \\
      &\phantom{:}= \Big[\big(\bA_{r,m(p)}\bR_r(t)\tilde{\E}_r\big)^{\circ 2}\mathbf{1}\Big]^{\circ\frac{1}{2}}
        + \bA_{r,m(p)}\bp_r(t) - \mathbf{b}_{r,m(p)} \le \bZero,
    \end{aligned}
    \label{eq:unified_G_geo}
  \end{equation}
  where the superscript~$\circ$ denotes elementwise powers. Keeping one inequality per face avoids differentiating the maximum where two faces tie. We use~$h_{\mathrm{sph}}$ for a spherical cell.
  \item The kinematic limits are~$\|\dot{\bp}_r\|_2\le v_{\max,r}$, $\|\ddot{\bp}_r\|_2\le a_{\max,r}$ and~$\|\bp_r^{(3)}\|_2\le j_{\max,r}$, with an optional yaw-rate limit. In the implementation we square both sides of the norm bounds.
  \item The flatness map~\eqref{eq:flat_map} gives the collective thrust, angular velocity and angular acceleration~\cite{faessler2018flatness,wang2022gcopter}. We impose
  \begin{equation*}
    \begin{aligned}
    f_{\min,r}\le\tilde f_r\le f_{\max,r}\,,\qquad&
    \|\bomega_r\|_2\le\omega_{\max,r}\,,\\
    \|\dot{\bomega}_r\|_2\le\dot\omega_{\max,r}\,,\qquad&
    \langle\be_3,\bR_r\be_3\rangle\ge\cos\theta_{\max,r}\,.
    \end{aligned}
  \end{equation*}
\end{enumerate}

\smallhead{Level 3. Interactions in physical time}
Segment indices have no common meaning across vehicles. We evaluate interactions on~$[0,T^{\max}]$, where~$T^{\max}=\max_{r\in\cV}T_r$, extending earlier arrivals by hover. We attach three sets to each vehicle in body coordinates.
\begin{enumerate}[label=\textbf{(\arabic*)}, leftmargin=1.9em, itemsep=1.5pt]
  \item The enlarged body~$\tilde{\cE}_r^0=(\bZero,\tilde{\E}_r^2)$ has semiaxis matrix~$\tilde{\E}_r=\kappa_{\mathrm{safe}}\E_r+(\delta_{\mathrm{safe}}/2)\bI_3$, with~$\kappa_{\mathrm{safe}}\ge1$ and~$\delta_{\mathrm{safe}}\ge0$.
  \item The downwash ellipsoid~$\cE_r^{\mathrm{dw},0}=(-d_{\mathrm{dw},r}\be_3,(\E_r^{\mathrm{dw}})^2)$ extends along the negative thrust axis. Here~$\E_r^{\mathrm{dw}}=\diag(r_{xy,r},r_{xy,r},r_{z,r})$, typically with~$r_{z,r}\gg r_{xy,r}$ and~$d_{\mathrm{dw},r}\simeq r_{z,r}$. Its chosen radii include an allowance for the receiving vehicle.
  \item The center is the degenerate ellipsoid~$(\bZero,\bZero)$.
\end{enumerate}
Applying~\eqref{eq:se3_ellipsoid_action} gives the three world-frame sets
\begin{equation}
  \begin{aligned}
    \tilde{\cE}_r(t) &= \big(\bp_r(t),\; \bR_r(t)\tilde{\E}_r^2\bR_r(t)^\top\big), \\
    \cE_r^{\mathrm{dw}}(t) &= \big(\bp_r(t)-d_{\mathrm{dw},r}\bR_r(t)\be_3,\;
      \bR_r(t)(\E_r^{\mathrm{dw}})^2\bR_r(t)^\top\big)\,,\\
    \{\bp_r(t)\} &= (\bp_r(t),\bZero)\,.
  \end{aligned}
  \label{eq:se3_body_envelopes}
\end{equation}

For tracking errors bounded by~$\varepsilon_p$ in position and~$\varepsilon_R\in[0,\pi]$ in rotation angle, a sufficient condition for containment is
\begin{equation}\label{eq:tracking_support}
 \|\tilde{\E}_r\bu\|_2\ \ge\
 \|\E_r\bu\|_2+\varepsilon_p+2a_r\sin(\varepsilon_R/2)
 \qquad (\|\bu\|_2=1)\,.
\end{equation}
Indeed, a rotation through angle at most~$\varepsilon_R$ moves every point of the original ellipsoid by at most~$2a_r\sin(\varepsilon_R/2)$. Translation adds at most~$\varepsilon_p$ to each directional support.

Let~$(\hat{\bp}_e(t),\bQ_e(t))$ enclose a predicted moving obstacle~$e\in\cO_r^{\mathrm{ext}}$ and let~$\bSigma_e$ describe a centered ellipsoid of position errors. For any~$\eta>0$, the Minkowski sum lies in~$\tilde{\cE}_e=(\hat{\bp}_e,\bQ_e^{\mathrm{out}})$, where
\begin{equation*}
 \bQ_e^{\mathrm{out}}=(1+\eta)\bQ_e+(1+\eta^{-1})\bSigma_e\,.
\end{equation*}
This follows from~$2ab\le\eta a^2+\eta^{-1}b^2$ applied to the two support radii in each direction. For~$\{r,l\}\in\cE^{\mathrm{col}}$ and~$e\in\cO_r^{\mathrm{ext}}$ the interaction constraints are
\begin{equation}
  \begin{aligned}
    \cH_{rl}^{\mathrm{body}}(t)&:=h\big(\tilde{\cE}_r(t),\tilde{\cE}_l(t)\big)\le0\,,\\
    \cH_{rl}^{\mathrm{cbf}}(t)&:=\widetilde{\cD}_{\gamma_{\mathrm{cbf}}}[\cH_{rl}^{\mathrm{body}}](t)\le0\,,\\
    \cH_{r\to l}^{\mathrm{dw}}(t)&:=h\big(\cE_r^{\mathrm{dw}}(t),\{\bp_l(t)\}\big)\le0\,,\\
    \cH_{r,e}^{\mathrm{ext}}(t)&:=h\big(\tilde{\cE}_r(t),\tilde{\cE}_e(t)\big)\le0\,.
  \end{aligned}
  \label{eq:unified_H}
\end{equation}
Applying the third inequality in both directions gives the vector of pair residuals
\begin{equation*}
 \cH_{rl}=[\cH_{rl}^{\mathrm{body}};\cH_{rl}^{\mathrm{cbf}};\cH_{r\to l}^{\mathrm{dw}};\cH_{l\to r}^{\mathrm{dw}}]\in\Real^4\,.
\end{equation*}
Figure~\ref{fig:cbf_closing} illustrates the rate constraint.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig03_cbf_closing_rate.pdf}
  \caption{The admissible approach rate. Near contact~$\dot h$ must stay below~$-\gamma h$. The additional term permits faster approach at large separation. Both translation and rotation enter~\eqref{eq:h_pose_grad}.}
  \label{fig:cbf_closing}
\end{figure}

\smallhead{Continuous problem}
On a regular chart take~$\bz_r\in W^{s_r,2}([0,T_r];\Real^{m_r})$. In addition, assume that the derivatives used by each constraint exist to the required order and admit continuous or piecewise evaluable representatives. Fix~$w_r>0$, let~$\rho(\bT_{\cV})=\sum_{r\in\cV}\rho_r(T_r)$ penalize duration and let~$\mu=\mathcal L^1$ denote Lebesgue measure in time. The fixed-weight problem~$\Prob_{\mathrm{cont}}$ is
\bse\label{eq:master_model}
\begin{alignat}{2}
  \min_{\{\bz_r,\, T_r > 0\}_{r \in \cV}} \;\;
  & \mathrlap{\sum_{r \in \cV} w_r\,E_r(\bz_r, T_r) + \rho(\bT_{\cV})} && \label{eq:master_obj} \\*[4pt]
  \text{s.t.} \;\;
  & \bz_r^{[s_r-1]}(0) = \bar{\bz}_{r,o},\;\; \bz_r^{[s_r-1]}(T_r) = \bar{\bz}_{r,f},
    &\;\;& \forall r \in \cV, \label{eq:master_bc} \\*[3pt]
  & \cG_r^{\mathrm{geo}}\big(\bz_r^{[2]}(t)\big) \le \bZero,\;\; \cG_r^{\mathrm{kd}}\big(\bz_r^{[k_{\mathrm{kd},r}]}(t)\big) \le \bZero,
    && \substack{\mu\text{-a.e. } t \in [0, T_r], \\ \forall r \in \cV,} \label{eq:master_G} \\*[3pt]
  & \cH_{rl}(t) \le \bZero,
    && \substack{\mu\text{-a.e. } t \in [0, T^{\max}], \\ \forall \{r,l\} \in \cE^{\mathrm{col}},} \nonumber \\*[2pt]
  & \cH_{r,e}^{\mathrm{ext}}(t) \le 0,
    && \substack{\mu\text{-a.e. } t \in [0, T^{\max}], \\ \forall r \in \cV,\; e \in \cO_r^{\mathrm{ext}}.} \label{eq:master_H}
\end{alignat}
\ese
Write~$\Omega$ for the feasible set of~\eqref{eq:master_model}. The integer~$k_{\mathrm{kd},r}$ is the highest derivative order used by a kinematic or dynamic bound. A continuous residual that is nonpositive almost everywhere is nonpositive everywhere, since a strict violation persists on a relative open interval. For one vehicle without interactions we recover the single-vehicle structure in~\cite{wang2022gcopter}. Figure~\ref{fig:architecture} shows where the vehicles become coupled.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/fig04_interaction_architecture.pdf}
  \caption{Unified interaction geometry and distributed local problem structure: (a)~rigid-body separation, first-order CBF rate bound, thrust-aligned downwash and inflated obstacle hulls inside a static corridor cell; (b)~information and operator flow of the local subproblem~$\mathcal P_i$ over incoming neighbors~$\cN_i^+\cup\{i\}$.}
  \label{fig:architecture}
\end{figure}

\begin{table}[htbp]
  \centering
  \caption{Constraints in the continuous model and in the finite problem.}
  \label{tab:constraint_hierarchy}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \renewcommand{\arraystretch}{1.08}
  \begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{2.25cm} >{\raggedright\arraybackslash}p{3.05cm} >{\raggedright\arraybackslash}p{2.65cm} >{\raggedright\arraybackslash}X @{}}
    \toprule
    \textbf{Level} & \textbf{Quantities} & \textbf{Domain} & \textbf{Numerical treatment} \\
    \midrule
    0. Structure & Durations, dynamics, endpoints, continuity & Whole trajectory & Impose by~$\Phi_T$, $\cM_r$ and the flatness map.\\[2pt]
    1. Waypoints & Cell intersections~$\cC_r^{\mathrm{cor}}$ & Knot set~$\mathsf I_r^{\mathrm{cor}}$ with counting measure & Retain inequalities or use~$\Phi_{\mathrm{cor},r}$ where appropriate.\\[2pt]
    2a. Geometry & Wall and cell residuals~$\cG_r^{\mathrm{geo}}$ & Local nodes, $\tilde\mu_r^{\mathrm{seg}}$ & Impose at the nodes. Recheck omitted faces and bound motion between nodes.\\[2pt]
    2b. Limits & Kinematic and dynamic bounds~$\cG_r^{\mathrm{kd}}$ & Local nodes, $\tilde\mu_r^{\mathrm{seg}}$ & Include a quadrature penalty in~$\widetilde\rho_r$ or retain selected actuator limits as inequalities.\\[2pt]
    3. Interactions & $\cH_{rl}$, $\cH_{r,e}^{\mathrm{ext}}$ and~$T_r\le T_{\mathrm{hor}}$ & Common times, $\mu_{rl}^{\mathrm{wc}}$ & Select pairs, solve, then check the merged trajectories. \App{app:trust_cert} gives interval tests.\\
    \bottomrule
  \end{tabularx}
\end{table}

\begin{remark}[Regularity at arrival]
\label{rem:wellposed}
The angular velocity in~$\cH_{rl}^{\mathrm{cbf}}$ depends on the third derivative of the flat output. Minimum jerk with the usual endpoint conditions fixes derivatives only through order two. The third derivative can jump at arrival. With minimum snap and the hover derivatives prescribed through order three, the extended output is~$C^3$ at the join and the pose is piecewise~$W^{2,\infty}$ on regular compact portions of the chart.
\end{remark}

The next theorem derives closed-form geometric thresholds showing how roll and tilt reshape lateral clearance and vertical downwash separation; its proof appears in~\App{app:proofs}.

\begin{theorem}[Lateral clearance and vertical downwash]
\label{thm:main_se3_feas}
Consider identical oblate body ellipsoids with~$a=b>c>0$ and corresponding box circumradius~$R=\sqrt{(2a^2+c^2)/3}$. For downwash assume~$d_{\mathrm{dw}}=r_z>r_{xy}>0$.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item Suppose the vehicles roll by~$\pm\theta$ about the corridor axis, with~$0\le\theta\le\pi/2$, and their centers lie on a common line normal to the side walls. The bodies can fit between the walls without overlapping interiors if and only if
  \begin{equation}
    W \;\ge\; W_{\mathrm{crit}}^{\mathrm{SE(3)}}(\theta) := 4\sqrt{a^2\cos^2\theta + c^2\sin^2\theta}.
    \label{eq:W_crit_se3}
  \end{equation}
  The threshold equals the two-ball width~$W_{\mathrm{crit}}^{\mathrm{sph}}=4R$ at~$\theta_{\mathrm{eq}}=\arccos\sqrt{2/3}\simeq35.3^\circ$ for every~$a>c$. It is smaller at larger angles.

  \item Suppose vehicle~$2$ is directly below vehicle~$1$ at vertical distance~$H>0$, and the thrust axis of vehicle~$1$ makes angle~$\theta\in[0,\pi/2]$ with the vertical. The test~$h(\cE_1^{\mathrm{dw}},\{\bp_2\})\le0$ holds if and only if
  \begin{equation}
    H \;\ge\; H_{\mathrm{crit}}^{\mathrm{dw}}(\theta)
    := \frac{2 r_z \cos\theta}{\cos^2\theta + \left(\frac{r_z}{r_{xy}}\right)^2 \sin^2\theta}.
    \label{eq:H_crit_dw}
  \end{equation}
  For~$\theta>0$ this value is strictly less than the vertical reference~$H_{\mathrm{crit}}^{\mathrm{vert}}=2r_z$ used for comparison with fixed vertical envelopes~\cite{preiss2017downwash,honig2018trajectory}.
\end{enumerate}
\end{theorem}

For~$l_x=l_y=5l_z$ the width ratios at~$60^\circ$ and~$90^\circ$ are approximately~$0.642$ and~$0.243$. With~$r_z/r_{xy}=4$, the vertical threshold at~$30^\circ$ is about~$0.182$ times the vertical reference (Figure~\ref{fig:phase_diagrams}). Tilting also displaces the wake laterally: in the opposite-direction trials of~\Section{sec:gc_theory_figs}, rolling the tops of the two vehicles toward each other directs their downwash wakes outward.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.94\textwidth]{figures/fig05_narrow_passage_thresholds.pdf}
  \caption{Analytic feasibility thresholds and three-dimensional configurations from Theorem~\ref{thm:main_se3_feas}: (a)~lateral passage width~$W_{\mathrm{crit}}^{\SE}/(4R)$ across aspect ratios, intersecting at~$\theta_{\mathrm{eq}}\approx35.3^\circ$; (b)~vertical downwash clearance~$H_{\mathrm{crit}}^{\mathrm{dw}}/(2r_z)$ across slenderness ratios; (c)~symmetric~$\pm68^\circ$ inward-roll transit in a narrow corridor ($W=0.52\cdot4R$) where enclosing spheres intersect the walls; (d)~tilted~$32^\circ$ thrust wake clearing a lower vehicle at~$H\ll2r_z$.}
  \label{fig:phase_diagrams}
\end{figure}

\subsection{Directed blocking and residual mobility}
\label{sec:mobility}

Two vehicles with the same number of neighbors can have very different ways of yielding. We measure the value of the maneuvers that remain available over a short prediction interval. If neither sensing nor shared predictions resolve the blocked directions, we use~$\mathrm{DoF}_i^{\mathrm{deg}}$ from~\Section{sec:flat_minco}.

\smallhead{Value of a maneuver}
Path-prospect prioritization~\cite{wu2020} describes global route alternatives. Here we consider perturbations of a reference motion on~$I=[t_k,t_k+H]$, with~$H>0$. Let~$a\in\mathcal A_i$ specify a direction, speed or waiting time and let~$\Gamma_i(a)$ be the associated short trajectory. Fix a base measure~$\nu_i$ and a nonnegative measurable preference~$\omega_i$ on~$\mathcal A_i$. We normalize before checking feasibility,
\begin{equation*}
  \pi_i(E)=Z_i^{-1}\int_E\omega_i(a)\dd\nu_i(a),\qquad
  Z_i=\int_{\mathcal A_i}\omega_i(a)\dd\nu_i(a)\in(0,\infty).
\end{equation*}
For a finite action set, $\nu_i$ is counting measure. Keeping~$Z_i$ fixed after removing infeasible actions makes~$\pi_i(E)$ the fraction of the original value retained in~$E$. Renormalizing over the surviving actions would assign total value one to every nonempty feasible set.

Let~$\mathscr F_i^0$ contain the actions satisfying the individual dynamics, walls and external obstacle constraints. The set~$S_i$ of potential blockers combines incoming neighbors, onboard observations and short-term predictions. Hold the prediction~$\bar{\bz}_j$ fixed and discard an action of~$i$ if it violates any pair constraint in~\eqref{eq:unified_H}. For measurable action sets define
\begin{equation}
  \begin{aligned}
    \mathscr B_{i\leftarrow j}
      &:=\{a\in\mathcal A_i:\exists\,t\in I,\ \exists\,b\in\{1,2,3,4\},\
      [\cH_{ij}(\Gamma_i(a),\bar{\bz}_j;t)]_b>0\},\\
    \mathscr F_i(S_i)&:=\mathscr F_i^0\setminus\bigcup_{j\in S_i}\mathscr B_{i\leftarrow j},
    \qquad \mathscr M_i(E):=\pi_i\big(E\cap\mathscr F_i(S_i)\big).
  \end{aligned}
  \label{eq:directed_action_set}
\end{equation}
The reverse test varies the actions of~$j$ with~$i$ held fixed. These two tests can disagree even when the pair constraints themselves are symmetric~\cite{george2023fear}. Taking the union counts each lost action once. For fixed blockers the map~$E\mapsto\mathscr M_i(E)$ is a measure. As a function of the set of blockers, the \emph{lost} value is nondecreasing and submodular, and the \emph{remaining} value is nonincreasing and supermodular (\App{app:proofs}).

With partial visibility let~$\mathscr F_i^-$ contain the actions known to be feasible and~$\mathscr F_i^+$ also include the undecided ones. Provided that the classifications are sound, inclusion gives
\begin{equation*}
 \mu_i^-:=\pi_i(E\cap\mathscr F_i^-)
 \ \le\ \mathscr M_i(E)\ \le\
 \pi_i(E\cap\mathscr F_i^+)=:\mu_i^+\,.
\end{equation*}

\smallhead{Passing and yielding}
Three choices of~$E$ measure the ability to move, to advance and to make room for~$j$, respectively,
\begin{equation}
  \mu_i^{\mathrm{mob}}=\mathscr M_i(\mathcal A_i),\qquad
  \mu_i^{\mathrm{pass}}=\mathscr M_i(\mathcal P_i),\qquad
  \mu_{i\mid j}^{\mathrm{yield}}=\mathscr M_i(\mathcal Y_{i\mid j}).
  \label{eq:mobility_queries}
\end{equation}
Let~$\widehat{\mathbf d}_i$ be the current unit direction of travel and~$\mathbf s_i(a)$ the net displacement over~$I$. We use the reference direction initially and update it from the individual trajectory between planning rounds. For a half-angle~$0\le\beta<\pi/2$ define
\begin{equation*}
 \mathcal P_i=\{a\in\mathcal A_i:\mathbf s_i(a)\ne\bZero,\quad
  \widehat{\mathbf d}_i^\top\mathbf s_i(a)\ge\cos\beta\,\|\mathbf s_i(a)\|\}\,.
\end{equation*}
The set~$\mathcal Y_{i\mid j}$ consists of actions that clear the conflict region for~$j$ during the prescribed interval. A diagonal displacement may both advance and yield. A stop inside the conflict region may do neither.

\smallhead{Discrete actions}
Partition~$\mathcal A_i$ into cells~$C_{uv}$ of mass~$[\mathsf P_i]_{uv}=\pi_i(C_{uv})$. Let the binary masks~$\mathsf D_i$, $\mathsf B_{i\leftarrow j}$ and~$\mathsf Q_i(E)$ indicate individual feasibility, blocking by~$j$ and membership in~$E$. If each mask is constant on each cell, then
\begin{equation}
  \mathsf R_i(E)=\mathsf P_i\odot\mathsf D_i\odot
    \Big(\mathbf 1-\bigvee_{j\in S_i}\mathsf B_{i\leftarrow j}\Big)\odot\mathsf Q_i(E),
  \qquad \mathscr M_i(E)=\sum_{u,v}[\mathsf R_i(E)]_{uv},
  \label{eq:directional_mask}
\end{equation}
where~$\bigvee$ and~$\odot$ denote entrywise logical union and multiplication. For a cell containing several speeds or durations with different outcomes, use~$[\mathsf R_i(E)]_{uv}=\mathscr M_i(C_{uv}\cap E)$.

\begin{figure}[htbp]
  \centering
  \begin{minipage}[c]{0.49\linewidth}
    \centering
    $\displaystyle
    \mathsf P_i=\frac{1}{Z_i}
    \begin{bmatrix}
      q_{\rm FD}&q_{\rm F}&q_{\rm FD}\\
      q_{\rm S}&q_{\rm H}&q_{\rm S}\\
      q_{\rm BD}&q_{\rm B}&q_{\rm BD}
    \end{bmatrix}$
  \end{minipage}\hfill
  \begin{minipage}[c]{0.49\linewidth}
    \centering
    \includegraphics[width=0.92\linewidth]{figures/fig06_mobility_blocking.pdf}
  \end{minipage}

  \smallskip
  \begin{tabular}{@{}lcc@{}}
    \toprule
    Query & A. Neighbors abreast & B. Neighbors diagonally ahead\\
    \midrule
    Forward~$\mu_i^{\mathrm{pass}}$ & $(q_{\rm F}+2q_{\rm FD})/Z_i$ & $q_{\rm F}/Z_i$\\
    Lateral yield~$\mu_{i\mid j}^{\mathrm{yield}}$ & $0$ & $2q_{\rm S}/Z_i$\\
    Total~$\mu_i^{\mathrm{mob}}$ & $1-2q_{\rm S}/Z_i$ & $1-2q_{\rm FD}/Z_i$\\
    \bottomrule
  \end{tabular}
  \caption{Two configurations with the same degree. The triangle points forward and the dots mark the two blocked cells. The example counts all three forward cells as passing and both side cells as yielding.}
  \label{fig:mobility_examples}
\end{figure}

In Figure~\ref{fig:mobility_examples} take~$q_{\rm F}>q_{\rm FD}>q_{\rm S}>q_{\rm BD}>q_{\rm B}>0$, with a separate value~$q_{\rm H}$ for holding position. Configuration~A retains more total value and all three forward actions, whereas only configuration~B permits lateral yielding; a degree-based rule assigns the same value to both (Figure~\ref{fig:three_drone_blocking}).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.92\textwidth]{figures/fig07_three_drone_blocking.pdf}
  \caption{Three-vehicle complete-graph blocking geometry at conflict degree two: (a)~symmetric triangular arrangement; (b)~collinear arrangement with a bilaterally constrained center.}
  \label{fig:three_drone_blocking}
\end{figure}

\smallhead{Effect on the neighbors}
A maneuver open to~$i$ may remove a neighbor's only way around an obstacle. To account for this effect, let~$a_i^0$ keep the current reference trajectory. Write~$\mathscr F_{j\mid i}(a)$ for the feasible actions of~$j$ when only the intent of~$i$ changes to~$\Gamma_i(a)$. Sum the lost values over the affected neighbors~$\mathcal O_i$. For a nonincreasing function~$\chi\colon[0,\infty)\to[0,1]$ with~$\chi(0)=1$, set
\begin{equation}
  L_{j\leftarrow i}(a)=\pi_j\!\left(\mathscr F_{j\mid i}(a_i^0)
       \setminus\mathscr F_{j\mid i}(a)\right),\qquad
  L_i(a)=\sum_{j\in\mathcal O_i} L_{j\leftarrow i}(a),
  \label{eq:neighbor_loss}
\end{equation}
\begin{equation}
  \mu_i=\int_{\mathscr F_i(S_i)}\chi\big(L_i(a)\big)\dd\pi_i(a),
  \qquad 0\le\mu_i\le\mu_i^{\mathrm{mob}}\le1 .
  \label{eq:directed_dof}
\end{equation}
Setting~$\chi\equiv1$ recovers~$\mu_i^{\mathrm{mob}}$, whereas a strictly decreasing~$\chi$ discounts each feasible maneuver by the neighbor value loss it induces, reducing~$\mu_i$ whenever altering course restricts surrounding vehicles.

\subsection{Asymmetric Nash bargaining}
\label{sec:nbs_equiv}
We assign a high cost to displacing a vehicle that has few alternatives. Two quantities enter this cost. The first is the bargaining weight~$\alpha_r$, fixed when the planning round begins. The second is the marginal cost~$w_r$ of adding one unit of effort to its current trajectory. The latter changes as the trajectories change.

For a task priority~$\alpha_r^0>0$, define the relative restriction~$r_r$ and the bargaining weight by
\begin{equation}
  r_r := \frac{1+\varepsilon}{\mu_r+\varepsilon}\in\left[1,\frac{1+\varepsilon}{\varepsilon}\right],
  \qquad
  \alpha_r := \alpha_r^0\,r_r^p = \alpha_r^0\left(\frac{1+\varepsilon}{\mu_r+\varepsilon}\right)^{\!p}
  \qquad (\varepsilon>0,\; p\ge 0).
  \label{eq:dof_nbs_alpha}
\end{equation}
We take~$\alpha_r^0=1$ for identical tasks. The choice~$p=1$ makes the weight proportional to~$r_r$, which also determines the inertial density in~\Section{sec:inertial_fluid}. Taking~$p=0$ or~$\mu_r=1$ recovers~$\alpha_r^0$. For equal task priorities the ratio of any two weights lies between~$(\varepsilon/(1+\varepsilon))^p$ and its reciprocal. We do not renormalize within a cluster. Thus merging clusters leaves the relative scale of effort and time penalties unchanged.

\smallhead{From a Nash product to a smooth cost}
Choose a reference effort~$D_r>0$ and regard the fraction~$\tilde u_r=1-E_r/D_r$ still available to vehicle~$r$ as its gain over disagreement. For positive gains the asymmetric Nash product is~$\prod_r\tilde u_r^{\alpha_r}$~\cite{nash1950bargaining,kalai1977nonsymmetric}. Taking the negative logarithm makes the terms additive. A line search, however, can evaluate a trajectory with~$E_r\ge D_r$. For~$0<\tilde\delta<1$ we continue the negative logarithm below~$\tilde\delta$ by its second-order Taylor polynomial,
\begin{equation}
  \begin{aligned}
    \ell_{\tilde\delta}(\tilde u)&=
    \begin{cases}
     -\ln\tilde u,&\tilde u>\tilde\delta\,,\\
     -\ln\tilde\delta+\dfrac{\tilde\delta-\tilde u}{\tilde\delta}
       +\dfrac{(\tilde\delta-\tilde u)^2}{2\tilde\delta^2},&\tilde u\le\tilde\delta\,,
    \end{cases}\\[3pt]
    \ell_{\tilde\delta}'(\tilde u)&=
    \begin{cases}
     -1/\tilde u,&\tilde u>\tilde\delta\,,\\
     -(2\tilde\delta-\tilde u)/\tilde\delta^2,&\tilde u\le\tilde\delta\,,
    \end{cases}\\
    \ell_{\tilde\delta}''(\tilde u)&=\max\{\tilde u,\tilde\delta\}^{-2}\le\tilde\delta^{-2}\,,\\
    \ell_{\tilde\delta}^{-1}(y)&=
    \begin{cases}
     \ee^{-y},&y\le-\ln\tilde\delta\,,\\
     \tilde\delta\big(2-\sqrt{1+2(y+\ln\tilde\delta)}\big),&y>-\ln\tilde\delta\,.
    \end{cases}
  \end{aligned}
  \label{eq:nbs_logquad}
\end{equation}
The two branches match through second order, giving a strictly decreasing, strictly convex function on~$\Real$ (Figure~\ref{fig:nbs_splice}). We keep the time cost outside the bargaining terms and solve
\begin{equation}
  \min_{(\bz, \bT_{\cV}) \in \Omega} \;\;
  \J_{\mathrm{NBS}}(\bz, \bT_{\cV})
  := \sum_{r \in \cV} \alpha_r\,\ell_{\tilde{\delta}_r}\!\left(1 - \frac{E_r(\bz_r, T_r)}{D_r}\right)
     + \rho(\bT_{\cV}).
  \label{eq:cont_nbs_model}
\end{equation}
We use NBS to denote the objective derived from the Nash bargaining solution. On the logarithmic branch, minimizing~\eqref{eq:cont_nbs_model} is equivalent to maximizing the time-penalized Nash product~$\ee^{-\rho}\prod_r\tilde u_r^{\alpha_r}$.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig08_nbs_log_quadratic_splice.pdf}
  \caption{Pure logarithmic bargaining potential versus the globally~$C^2$ quadratic splice~\eqref{eq:nbs_logquad} ($\tilde\delta=0.20$): (a)~potential~$\ell_{\tilde\delta}(\tilde u)$ remaining smooth across~$\tilde u=\tilde\delta$, $\tilde u=0$ and into the excursion region~$\tilde u<0$; (b)~marginal price factor~$-\ell_{\tilde\delta}'(\tilde u)$ continuing linearly below~$\tilde\delta$ to the finite value~$2/\tilde\delta$ at~$\tilde u=0$.}
  \label{fig:nbs_splice}
\end{figure}

The next theorem establishes the local equivalence between bargaining and weighted effort minimization, derives the resulting contact force ratio, and bounds the residual effort on the reference sublevel set (\App{app:proofs}; isolated contacts are treated in~\App{app:extensions}).

\begin{theorem}[Marginal prices, yielding and residual effort]
\label{thm:main_nbs}
Fix the data~$\alpha_j,D_j,\tilde\delta_j$ for a planning round. In parts~\textup{(i)} and~\textup{(iii)}, use either the continuous feasible set~$\Omega$ with regularizer~$R=\rho$ or the feasible set of~\eqref{eq:H_only_nbs_model} with its own regularizer~$R=\sum_r\widetilde\rho_r$.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item At any regular feasible point, denoted by a star, put~$\tilde u_j^\star=1-E_j^\star/D_j$. The marginal price of effort is
  \begin{equation}
    w_j^\star := -\frac{\alpha_j}{D_j}\,\ell_{\tilde{\delta}_j}'(\tilde{u}_j^\star)
    =
    \begin{cases}
      \dfrac{\alpha_j}{D_j - E_j^\star}, & \tilde{u}_j^\star > \tilde{\delta}_j, \\[5pt]
      \dfrac{\alpha_j}{\tilde{\delta}_j D_j}\!\left(2 - \dfrac{\tilde{u}_j^\star}{\tilde{\delta}_j}\right), & \tilde{u}_j^\star \le \tilde{\delta}_j
    \end{cases}
    \;>\; 0,
    \qquad \forall j \in \cV.
    \label{eq:nbs_weight}
  \end{equation}
  At this point, replacing the bargaining sum by~$\sum_j w_j^\star E_j$ gives the same first variation and the same Karush--Kuhn--Tucker (KKT) equations, with the constraints and~$R$ held fixed. The price satisfies
  \begin{equation*}
    w_j(D_j)=\frac{2\alpha_j}{\tilde\delta_jD_j}\,,\qquad
    0<\frac{\mathrm d w_j}{\mathrm d E_j}\le
       \frac{\alpha_j}{(\tilde\delta_jD_j)^2}\,.
  \end{equation*}

  \item At a continuous stationary point, fix an open interval~$I_{\mathrm{act}}\subset(0,\min(T_r,T_l))$. Assume that the only active constraint involving~$r,l$ is their body contact, with multiplier density~$\mu_{rl,1}^\star>0$. Assume stationarity of the Lagrangian against arbitrary smooth compactly supported translational variations, block separation of translation and yaw in~$\W_j$, and sufficient regularity for the following expressions to be densities. Put
  \begin{equation*}
    \mathbf f_j^{\mathrm{ctrl}}=(-1)^{s_j}2\W_{j,\bp}\bp_j^{(2s_j)}\,,
    \qquad \mathbf a=2\mu_{rl,1}^\star\bnu_{rl}^\star\,.
  \end{equation*}
  Let~$\mathbf f_j^{\mathrm{flat}}$ denote the indirect attitude contribution to the translational variation. Then, almost everywhere on the interval,
  \begin{equation*}
   w_r^\star\mathbf f_r^{\mathrm{ctrl}}+\mathbf f_r^{\mathrm{flat}}=\mathbf a\,,\qquad
   w_l^\star\mathbf f_l^{\mathrm{ctrl}}+\mathbf f_l^{\mathrm{flat}}=-\mathbf a\,.
  \end{equation*}
  If~$\|\mathbf f_j^{\mathrm{flat}}\|_2\le\eta_j\|\mathbf a\|_2$ with~$0\le\eta_j<1$, then
  \begin{equation}
    \frac{w_l^\star}{w_r^\star}\frac{1-\eta_r}{1+\eta_l}
    \ \le\
    \frac{\|\mathbf f_r^{\mathrm{ctrl}}\|_2}{\|\mathbf f_l^{\mathrm{ctrl}}\|_2}
    \ \le\
    \frac{w_l^\star}{w_r^\star}\frac{1+\eta_r}{1-\eta_l}\,.
    \label{eq:yielding_law}
  \end{equation}
  The price ratio factors as
  \begin{equation*}
   \frac{w_l^\star}{w_r^\star}
   =\frac{\alpha_l^0}{\alpha_r^0}
      \left(\frac{\mu_r+\varepsilon}{\mu_l+\varepsilon}\right)^p
      \frac{D_r\,\ell_{\tilde\delta_l}'(\tilde u_l^\star)}
           {D_l\,\ell_{\tilde\delta_r}'(\tilde u_r^\star)}\,.
  \end{equation*}
  In particular, $w_l^\star>w_r^\star$ holds exactly when
  \begin{equation}
    \frac{D_l\,\ell_{\tilde{\delta}_r}'(\tilde{u}_r^\star)}{D_r\,\ell_{\tilde{\delta}_l}'(\tilde{u}_l^\star)} < \frac{\alpha_l}{\alpha_r}
    \qquad\left(\frac{D_l-E_l^\star}{D_r-E_r^\star}<\frac{\alpha_l}{\alpha_r}
      \ \text{on the logarithmic branches}\right)\,.
    \label{eq:inversion_thresh}
  \end{equation}
  A strict ordering~$\|\mathbf f_r^{\mathrm{ctrl}}\|_2>\|\mathbf f_l^{\mathrm{ctrl}}\|_2$ follows if the left side of~\eqref{eq:yielding_law} exceeds one.

  \item Suppose~$E_r^{\mathrm{solo}}$ is a lower bound on~$E_r$ throughout the chosen feasible set. Let a feasible reference satisfy~$\tilde\delta_r\le\tilde u_r^{\mathrm{ref}}\le\tilde u_r^{\mathrm{solo}}:=1-E_r^{\mathrm{solo}}/D_r$ for every~$r$. Write~$\Delta\rho=R^{\mathrm{ref}}-\inf R<\infty$, taking the infimum on that same set. Define
  \begin{equation}
    \tilde{\delta}_j^{\mathrm{surv}}
    := \tilde{u}_j^{\mathrm{ref}}\,e^{-\frac{\Delta\rho}{\alpha_j}}
       \prod_{r \neq j}\left(\frac{\tilde{u}_r^{\mathrm{ref}}}{\tilde{u}_r^{\mathrm{solo}}}\right)^{\!\frac{\alpha_r}{\alpha_j}} > 0,
    \qquad \forall j \in \cV.
    \label{eq:redline_survival}
  \end{equation}
  Every feasible point whose objective is at most the reference objective satisfies
  \begin{equation}
    \tilde{u}_j^\star = 1 - \frac{E_j^\star}{D_j}
    \;\ge\; \ell_{\tilde{\delta}_j}^{-1}\!\big(-\ln\tilde{\delta}_j^{\mathrm{surv}}\big)
    =
    \begin{cases}
      \tilde{\delta}_j^{\mathrm{surv}} \ge \tilde{\delta}_j > 0,
        & \tilde{\delta}_j \le \tilde{\delta}_j^{\mathrm{surv}}, \\[4pt]
      \tilde{\delta}_j\!\left(2 - \sqrt{1 + 2\ln\dfrac{\tilde{\delta}_j}{\tilde{\delta}_j^{\mathrm{surv}}}}\right),
        & \tilde{\delta}_j > \tilde{\delta}_j^{\mathrm{surv}}.
    \end{cases}
    \label{eq:redline_survival_c2}
  \end{equation}
  If~$\tilde\delta_j\le\tilde\delta_j^{\mathrm{surv}}$ for all~$j$, every trajectory in this reference sublevel set stays on the logarithmic branches, including their endpoints, so the spliced and unspliced logarithmic objectives coincide identically there. The weaker condition~$\tilde\delta_j<\ee^{3/2}\tilde\delta_j^{\mathrm{surv}}$ still guarantees~$E_j^\star<D_j$ for vehicle~$j$.
\end{enumerate}
\end{theorem}

\smallhead{Two ways to reverse the price ordering}
First, between planning rounds the available actions can change. With equal base priorities and equal remaining effort on the logarithmic branches, the vehicle with less mobility has the higher price when~$p>0$. An outer vehicle approaching a wall can therefore acquire a higher price than an interior neighbor. Second, within a round the weights remain fixed, but spending effort changes the denominators in~\eqref{eq:nbs_weight}. A vehicle with a smaller bargaining weight can acquire the larger price as its remaining effort decreases (Figure~\ref{fig:nbs_mechanism}).

\begin{remark}[Choosing the reference effort]
\label{rem:nbs_c2_splice}
The effort term contributes~$w_r\nabla E_r$ to the gradient. In a rolling solve we can use a single-vehicle estimate~$\widehat E_r^{\mathrm{solo}}$ and the shifted initial effort~$E_r^{\mathrm{warm}}$ to set
\begin{equation*}
  D_r=\max\{\kappa_D\widehat E_r^{\mathrm{solo}}+\Delta E_{r,0},\,
    \kappa_{\mathrm{ref}}E_r^{\mathrm{warm}}\}\,.
\end{equation*}
Here~$\kappa_D\in[2.5,4.0]$, $\Delta E_{r,0}>0$ and~$\kappa_{\mathrm{ref}}\ge(1-\tilde\delta_r)^{-1}$, placing the initial trajectory directly on the logarithmic branch.
\end{remark}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/fig09_nbs_marginal_prices.pdf}
  \caption{Asymmetric~$C^2$-NBS equilibrium and marginal-price reversal: (a)~effort-space contours~$(E_1,E_2)$ along a convex Pareto frontier~$\partial\Omega$ ($D_1=4.2$, $D_2=2.4$, $\alpha_1=3$, $\alpha_2=1$, $\tilde\delta=0.12$), contrasting fixed-weight redline breach with~$C^2$-NBS equilibrium in the logarithmic interior; (b)~marginal-price ratio~$w_2/w_1$ against normalized load~$E_2/D_2$ for~$\alpha_1/\alpha_2\in\{2,3,5\}$, showing pure logarithmic divergence, the bounded~$C^2$ splice and the reversal thresholds~$w_2/w_1=1$.}
  \label{fig:nbs_mechanism}
\end{figure}

\subsection{Spline restriction and the limits of a fixed penalty}
\label{sec:reduction}

\smallhead{Durations}
Fix the corridor assignment and use the MINCO coordinates~$\btheta_r=(\bq_r,\btau_r)$ from Definition~\ref{def:minco_op}. Choose~$M_r$ from the number of corridor cells or a nominal segment duration~$\Delta T_{\mathrm{seg}}$. For endpoint distance~$L_r=\|\bp_{r,f}-\bp_{r,o}\|_2$, initialize
\begin{equation*}
 T_r^{(0)}=\max\left\{M_r(T_{\min}+\delta_t),\
     \frac{c_v L_r}{v_{\max,r}},\
     \sqrt{\frac{c_a L_r}{a_{\max,r}}}\right\}
\end{equation*}
with positive~$\delta_t,c_v,c_a$. Round~$\kappa_{\mathrm{hor}}\max_r T_r^{(0)}$ upward to a multiple of the coarse step~$\Delta t_0$ to obtain~$T_{\mathrm{hor}}$, with~$\kappa_{\mathrm{hor}}>1$. This common horizon accommodates detours and the hover extension. The solver varies each~$T_r=\sum_p(T_{\min}+\phi(\tau_{r,p}))$ subject to~$T_r\le T_{\mathrm{hor}}$.

\smallhead{Local penalties}
For kinematic and dynamic limits on~$[0,T_r]$ we penalize positive residuals to a power~$\gamma>1$, usually~$\gamma=3$~\cite{wang2022gcopter}. Let~$\mathsf I_r^{\mathrm{seg}}=\{(p,j):1\le p\le M_r,\ 0\le j\le K_{r,p}\}$ index segment samples. The composite trapezoidal weights are~$w_r^{\mathrm{seg}}(p,j)=T_{r,p}\bar\omega_{p,j}/K_{r,p}$, with~$\bar\omega_{p,j}=1/2$ at the endpoints and one in the interior. The measure~$\tilde\mu_r^{\mathrm{seg}}=\sum_{p,j}w_r^{\mathrm{seg}}(p,j)\delta_{(p,j)}$ is equivalent to counting measure~$\#$ on this finite set. In normalized segment time we obtain, componentwise (Theorem~\ref{thm:radon_nikodym}),
\begin{equation}
  \begin{aligned}
    I_\gamma^{\cG_r^{\mathrm{kd}}}(\btheta_r; \tilde{\mu}_r^{\mathrm{seg}})
    &:= \int_{\mathsf{I}_r^{\mathrm{seg}}} \Big|\cG_{\tau,r}^{\mathrm{kd}}\Big(\bc_{r,p}, T_{r,p}, \frac{j}{K_{r,p}}\Big)\Big|_+^\gamma \dd\tilde{\mu}_r^{\mathrm{seg}}(p, j) \\
    &= \int_{\mathsf{I}_r^{\mathrm{seg}}} \frac{T_{r,p}}{K_{r,p}}\,\bar{\omega}_{p,j}\,
      \Big|\cG_{\tau,r}^{\mathrm{kd}}\Big(\bc_{r,p}, T_{r,p}, \frac{j}{K_{r,p}}\Big)\Big|_+^\gamma \dd\#(p, j),
  \end{aligned}
  \label{eq:I_G_gamma_counting}
\end{equation}
where~$(|\bu|_+)_a=\max\{u_a,0\}$. Abbreviate~$\rho_r(\bT_r)=\rho_r(\sum_pT_{r,p})$. With nonnegative weights~$\bchi_r^{\mathrm{kd}}$ define
\begin{equation}
  \begin{aligned}
   \widetilde\rho_r(\btheta_r)&=\rho_r(\Phi_T(\btau_r))
     +(\bchi_r^{\mathrm{kd}})^\top I_\gamma^{\cG_r^{\mathrm{kd}}}(\btheta_r;\tilde\mu_r^{\mathrm{seg}})\,,\\
   J_r(\btheta_r)&=\alpha_r\ell_{\tilde\delta_r}\!\left(1-\frac{E_r(\btheta_r)}{D_r}\right)
                       +\widetilde\rho_r(\btheta_r)\,.
  \end{aligned}
  \label{eq:single_agent_reg}
\end{equation}
When refining an initial trajectory from group~$m(r)$, we may weight each integrand at time~$t$ by
\begin{equation*}
  \bchi_{r,m(r)}^{\mathrm{kd}}(t)
  := \mathcal{R}_{\rho}\!\big(\varphi_{m(r)}(t)\big)\,\bchi_r^{\mathrm{kd}},
\end{equation*}
using the resistance factor of~\eqref{eq:p2_density_escape_cost}. For an individual solve without groups we set~$\mathcal R_\rho=1$. A time-dependent weight belongs inside the quadrature sum. \Section{sec:phralm} specifies when its time derivative enters the gradient.

\smallhead{Geometric constraints}
We retain explicit inequalities for waypoints, walls, body separation, approach rates, directed downwash and external obstacles. Theorem~\ref{thm:main_obstruction_conv} below quantifies the penetration forced by a fixed smooth penalty, whereas Figure~\ref{fig:phr_measure}(a) illustrates how an explicit multiplier balances a nonzero boundary load without violation.

Let~$\Prob_{\mathrm{NBS}}^{\mathrm{geo},\cH}$ denote the following problem, with feasible set~$\Omega_{\mathrm{geo},\cH}\subseteq\prod_r\Real^{d_r}$ and objective~$\J_{\mathrm{NBS}}^{\mathrm{geo},\cH}=\sum_r J_r$,
\begin{equation}
  \begin{aligned}
    \min_{\{\btheta_r \in \Real^{d_r}\}_{r \in \cV}} \;
    & \mathrlap{\sum_{r\in\cV}J_r(\btheta_r)} && \\
    \text{s.t.} \;
    & \cC_r^{\mathrm{cor}}(\bq_r) \le \bZero, \qquad T_r \le T_{\mathrm{hor}},
      && \forall r \in \cV, \\
    & \cG_r^{\mathrm{geo}}(\btheta_r; t) \le \bZero,
      && \forall r \in \cV,\; \mu\text{-a.e. } t \in [0, T_r], \\
    & \cH_{r,e}^{\mathrm{ext}}(\btheta_r; t) \le 0,
      && \forall r \in \cV,\; e \in \cO_r^{\mathrm{ext}},\; t \in [0,T_{\mathrm{hor}}], \\
    & \cH_{rl}(\btheta_r, \btheta_l; t) \le \bZero,
      && \forall \{r,l\} \in \cE^{\mathrm{col}},\; t \in [0,T_{\mathrm{hor}}].
  \end{aligned}
  \label{eq:H_only_nbs_model}
\end{equation}
This is still a semi-infinite problem. We replace local time intervals by the segment nodes and shared physical time by a grid indexed by~$\mathsf I^{\mathrm{wc}}=\{0,1,\ldots,K_h\}$. Denote the shared weights by~$w_\kappa^{\mathrm{wc}}>0$ and the waypoint constraint indices by~$\mathsf I_r^{\mathrm{cor}}$. \Section{sec:phralm} allows each pair its own refinement. On a fixed grid the sampled feasible set has the equivalent description
\begin{equation}
  \begin{aligned}
    \min_{\{\btheta_r \in \Real^{d_r}\}_{r \in \cV}} \;
    & \mathrlap{\int_{\cV} J_r(\btheta_r)\dd\#(r)} && \\
    \text{s.t.} \;
    & \int_{\mathsf{I}_r^{\mathrm{cor}}} \big|\cC_{r,c}^{\mathrm{cor}}(\bq_r)\big|_+^\gamma \dd\#(c) = 0,
      \qquad T_r \le T_{\mathrm{hor}},
      && \forall r \in \cV, \\
    & \int_{\mathsf{I}_r^{\mathrm{seg}}} w_r^{\mathrm{seg}}(p,j)\,
      \big|\cG_{\tau,r}^{\mathrm{geo}}(\btheta_r; p, j)\big|_+^\gamma \dd\#(p, j) = \bZero,
      && \forall r \in \cV, \\
    & \int_{\mathsf{I}^{\mathrm{wc}}} w_\kappa^{\mathrm{wc}}\,
      \big|\cH_{r,e}^{\mathrm{ext}}(\btheta_r; t_\kappa)\big|_+^\gamma \dd\#(\kappa) = 0,
      && \forall r \in \cV,\; e \in \cO_r^{\mathrm{ext}}, \\
    & \int_{\mathsf{I}^{\mathrm{wc}}} w_\kappa^{\mathrm{wc}}\,
      \big|\cH_{rl}(\btheta_r, \btheta_l; t_\kappa)\big|_+^\gamma \dd\#(\kappa) = \bZero,
      && \forall \{r, l\} \in \cE^{\mathrm{col}}.
  \end{aligned}
  \label{eq:H_only_nbs_counting}
\end{equation}
The equivalence follows because a finite sum of nonnegative terms with strictly positive weights vanishes exactly when every term vanishes. For~$\gamma>1$ the derivative of~$|u|_+^\gamma$ vanishes at~$u=0$, so we retain the individual inequalities in the KKT equations and multiplier updates. For the topology of the configuration space see~\App{app:extensions} and~\cite{fadell1962configuration,fadell2001geometry}.

This vanishing slope at zero violation explains why fixed-weight smooth geometric penalties inevitably admit residual penetration under a nonzero normal load.

\begin{theorem}[Normal load and penetration under a fixed penalty]
\label{thm:main_obstruction_conv}
Replace a scalar inequality~$u\le0$ by~$\chi\int|u(t)|_+^\gamma\dd t$, with~$\chi>0$ and~$\gamma>1$.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item For a wall residual~$g$, suppose the pointwise stationarity equation balances~$w_r\mathbf f_r^{\mathrm{ctrl}}\ne\bZero$ solely against the direct positional penalty gradient and~$\nabla_{\bp_r}g\ne\bZero$. The penetration is then
  \begin{equation}
    g(t) \;=\; \left(\frac{w_r\,\|\mathbf{f}_r^{\mathrm{ctrl}}(t)\|_2}{\gamma\chi\,\|\nabla_{\bp_r} g(t)\|_2}\right)^{\!\frac{1}{\gamma - 1}} > 0.
    \label{eq:wall_soft_blowup}
  \end{equation}
  \item For the pair residual~$h=1-\cK$, equation~\eqref{eq:nu_exact_norm} implies~$\|\nabla_{\bp_r}h\|_2\le2\sqrt{1-h}/(\tilde c_1+\tilde c_2)$. Consequently,
  \begin{equation}
    \big\|\gamma\chi\,|h|_+^{\gamma-1}\nabla_{\bp_r}h\big\|_2
    \;\le\; C_{\max}(\chi, \gamma)
    := \frac{2\gamma\chi}{\tilde{c}_1 + \tilde{c}_2}\,\max_{h \in [0, 1]} h^{\gamma-1}\sqrt{1 - h}
    < +\infty
    \label{eq:soft_ceiling}
  \end{equation}
  and~$C_{\max}(\chi,3)=96\chi/[25\sqrt5(\tilde c_1+\tilde c_2)]$.
\end{enumerate}
\end{theorem}

At a wall a smooth penalty supplies a nonzero normal force only after violation, and for a pair the direct repulsion decays to zero as the centers coincide and~$h\to1$ (\App{app:proofs}). In the next section, augmented Lagrangian multipliers supply a nonzero normal force directly at the boundary.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\FloatBarrier
\section{Joint optimization on the conflict graph}
\label{sec:solver}

A local trajectory constraint follows the duration of its own segment. A pair constraint compares two trajectories at a fixed physical time. This distinction determines both the quadrature weights and the derivative with respect to duration. We derive these derivatives before describing how the solver selects and updates the conflict clusters.

\subsection{Quadrature and the augmented Lagrangian}
\label{sec:phralm}

\smallhead{Two time grids}
Choose~$T_{\mathrm{hor}}=K_0\Delta t_0$ and a maximum bisection depth~$L_{\max}$. The finest allowed grid is~$\mathsf T_{\mathrm{fine}}=\Delta t_{\min}\IntSet\cap[0,T_{\mathrm{hor}}]$ with~$\Delta t_{\min}=2^{-L_{\max}}\Delta t_0$. Each active edge has a grid~$\mathsf T_{rl}=\{0=t_0<\cdots<t_{K_{rl}}=T_{\mathrm{hor}}\}\subseteq\mathsf T_{\mathrm{fine}}$. External obstacles use analogous grids~$\mathsf T_{r,e}^{\mathrm{ext}}$. Within segment~$p$ the normalized nodes are~$0=\tau_{r,p,0}<\cdots<\tau_{r,p,K_{r,p}}=1$. We refine by bisection~\cite{betts2010practical}. Denote successive differences by~$\Delta t_{rl,\kappa}$ and~$\Delta\tau_{r,p,j}$, setting missing differences at an endpoint to zero. The quadrature measures are
\begin{equation}
  \begin{gathered}
    \mu_r^{\mathrm{cor}} := \sum_{c \in \mathsf{I}_r^{\mathrm{cor}}} \delta_c, \qquad
    \tilde{\mu}_r^{\mathrm{seg}} := \sum_{p=1}^{M_r} T_{r,p}\sum_{j=0}^{K_{r,p}} \bar{\omega}_{p,j}^{\mathrm{a}}\,\delta_{(p,j)}, \qquad
    \mu_{rl}^{\mathrm{wc}} := \sum_{\kappa=0}^{K_{rl}} w_{rl,\kappa}^{\mathrm{a}}\,\delta_{t_\kappa}, \\[2pt]
    \bar{\omega}_{p,j}^{\mathrm{a}} := \frac{\Delta\tau_{r,p,j-1} + \Delta\tau_{r,p,j}}{2} > 0, \qquad
    w_{rl,\kappa}^{\mathrm{a}} := \frac{\Delta t_{rl,\kappa-1} + \Delta t_{rl,\kappa}}{2} > 0,
  \end{gathered}
  \label{eq:quad_measures}
\end{equation}
The node indices and any fixed offsets used in the interval tests remain unchanged in an inner solve. The local quadrature weights~$T_{r,p}\bar\omega_{p,j}^{\mathrm a}$ vary with duration. For a new midpoint we initialize the multiplier density by the mean of the two adjacent densities.

\begin{definition}[Weighted augmented Lagrangian]
\label{def:phr_contraction}
We divide the hard residuals into blocks~$\mathcal B=\{\mathrm{cor},\mathrm{geo},\mathrm{hor},\mathrm{ext},\mathrm{body},\mathrm{cbf},\mathrm{dw}\}$ and assign a positive penalty~$\rho_b$ to each block. For~$h\le0$ and multiplier density~$\lambda\ge0$, the Powell--Hestenes--Rockafellar (PHR) function~\cite{powell1969method,hestenes1969multiplier,rockafellar1973dual,birgin2014practical} is continuously differentiable and satisfies
\begin{equation}
  \psi_{\rho_b}(h, \lambda) := \frac{1}{2\rho_b}\Big(\big|\lambda + \rho_b\,h\big|_+^2 - \lambda^2\Big),
  \qquad \frac{\partial \psi_{\rho_b}(h, \lambda)}{\partial h} = \big|\lambda + \rho_b\,h\big|_+ \ge 0.
  \label{eq:phr_kernel}
\end{equation}
For an index set~$\mathsf I$ with positive weights~$w_\mu=\dd\tilde\mu/\dd\#$, residuals~$\bh$ and densities~$\blambda\ge\bZero$, write
\begin{equation}
   \begin{aligned}
   \langle\bh,\blambda\rangle_{\boldsymbol\rho,\mu}
     &:=\int_{\mathsf I}\sum_a\psi_{\rho_{b(a)}}(h_a(\omega),\lambda_a(\omega))\dd\tilde\mu(\omega)\\
     &=\int_{\mathsf I} w_\mu(\omega)\sum_a
       \psi_{\rho_{b(a)}}(h_a(\omega),\lambda_a(\omega))\dd\#(\omega)\,.
   \end{aligned}
  \label{eq:phr_contraction}
\end{equation}
\end{definition}

At~$h=0$ the derivative in~\eqref{eq:phr_kernel} equals~$\lambda$. It can therefore balance a nonzero normal load at contact, as illustrated in Figure~\ref{fig:phr_measure}(a). Separate penalties allow different scalings for wall distances, dimensionless contact residuals and rates.

Let~$\cC$ be one component of the active graph with edges~$\cE_{\cC}$. The sets~$\cV_{\mathrm{geo}}$ and~$\cV_{\mathrm{hor}}$ index vehicles whose geometric and horizon constraints are retained, respectively. Let~$\cO_{r,\mathrm{act}}^{\mathrm{ext}}$ be the active external obstacles. For~$\btheta_{\cC}=\{\btheta_r\}_{r\in\cC}$ and multiplier fields~$\bLambda_{\cC}$, the augmented Lagrangian is
\begin{equation}
  \begin{aligned}
    &\cL_{\boldsymbol\rho}(\btheta_{\cC},\bLambda_{\cC})
      :=\sum_{r\in\cC}J_r(\btheta_r)
       +\sum_{r\in\cV_{\mathrm{hor}}\cap\cC}
         \psi_{\rho_{\mathrm{hor}}}(T_r-T_{\mathrm{hor}},\lambda_r^{\mathrm{hor}})\\
    &\quad+\sum_{r\in\cV_{\mathrm{geo}}\cap\cC}\!
       \left(\langle\cC_r^{\mathrm{cor}},\blambda_r^{\mathrm{cor}}\rangle_{\boldsymbol\rho,\mu_r^{\mathrm{cor}}}
       +\langle\cG_r^{\mathrm{geo}},\blambda_r^{\mathrm{geo}}\rangle_{\boldsymbol\rho,\tilde\mu_r^{\mathrm{seg}}}\right)\\
    &\quad+\sum_{r\in\cC}\sum_{e\in\cO_{r,\mathrm{act}}^{\mathrm{ext}}}
      \langle\cH_{r,e}^{\mathrm{ext}},\lambda_{r,e}^{\mathrm{ext}}\rangle_{\boldsymbol\rho,\mu_{r,e}^{\mathrm{wc}}}
      +\sum_{\{r,l\}\in\cE_{\cC}}
      \langle\cH_{rl},\bmu_{rl}\rangle_{\boldsymbol\rho,\mu_{rl}^{\mathrm{wc}}}\,.
  \end{aligned}
  \label{eq:cluster_alm}
\end{equation}
Each residual includes the selected fixed offset from~\App{app:trust_cert}. When a waypoint map eliminates the corridor inequalities we omit their term. Selected actuator limits can instead be enforced by moving them from~$\widetilde\rho_r$ to a local PHR block with appropriate units.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig10_phr_quadrature_measure.pdf}
  \caption{Boundary slopes and physical time. The vertical lines in~(b) mark shared evaluation times. A change in an early duration moves the local evaluation points in all subsequent segments.}
  \label{fig:phr_measure}
\end{figure}

\smallhead{Duration derivatives}
A shared node~$t_\kappa$ stays fixed when a preceding segment changes length. Its local polynomial argument therefore shifts in the opposite direction. Conversely, a node fixed in normalized segment time moves with the segment (Figure~\ref{fig:phr_measure}(b)).

\begin{proposition}[Gradient on a fixed grid]
\label{prop:pullback_accel}
Assume regular flatness charts, distinct centers for the pair rate tests and differentiability of all sampled terms on the current segment branches. Write~$t_{r,p}=\sum_{q\le p}T_{r,q}$ for the end of segment~$p$. Use physical local time for the polynomial coefficients. Let~$w_r$ be given by~\eqref{eq:nbs_weight} and~$\tilde\lambda_i=|\lambda_i+\rho_{b(i)}h_i|_+$. Define
\begin{equation*}
 \begin{aligned}
 \mathbf g_{r,e}^{\bz,\mathrm{ext}}(t)
 &=\frac{\partial}{\partial\bz_r^{[3]}(t)}
   \psi_{\rho_{\mathrm{ext}}}(\cH_{r,e}^{\mathrm{ext}},\lambda_{r,e}^{\mathrm{ext}})\,,\\
 \mathbf g_{r,l}^{\bz,\mathrm{pair}}(t)
 &=\frac{\partial}{\partial\bz_r^{[3]}(t)}\sum_{a=1}^4
       \psi_{\rho_{b(a)}}(\cH_{rl,a},\mu_{rl,a})\,.
 \end{aligned}
\end{equation*}
Proposition~\ref{thm:ellipsoid_calc} and~$\Psi_r^*$ give these derivatives. Collect coefficient derivatives in~$\mathbf G_{\bc,r}=\partial\cL_{\boldsymbol\rho}/\partial\bc_r$. With the coefficients held fixed the direct duration terms are
\begin{equation}
  \begin{aligned}
    \big[\mathbf{g}_{\bT,r}^{\mathrm{dir}}\big]_p
    &= w_r\!\left[\frac{\partial E_r}{\partial T_{r,p}}\right]_{\mathrm{dir}}
       +\left[\frac{\partial\widetilde\rho_r}{\partial T_{r,p}}\right]_{\mathrm{dir}}
       +\mathbb I_{r\in\cV_{\mathrm{hor}}}\tilde\lambda_r^{\mathrm{hor}}\\
    &\quad +\mathbb I_{r\in\cV_{\mathrm{geo}}}
    \left[\frac{\partial}{\partial T_{r,p}}
       \langle\cG_r^{\mathrm{geo}},\blambda_r^{\mathrm{geo}}\rangle_{\boldsymbol\rho,\tilde\mu_r^{\mathrm{seg}}}\right]_{\mathrm{dir}}
       \\
    &\quad - \sum_{e \in \cO_{r,\mathrm{act}}^{\mathrm{ext}}} \int_{(t_{r,p},\, T_{\mathrm{hor}}]} \big(\mathbf{g}_{r,e}^{\bz,\mathrm{ext}}(t)\big)^\top \frac{\dd\bz_r^{[3]}(t)}{\dd t}\dd\mu_{r,e}^{\mathrm{wc}}(t) \\
    &\quad - \sum_{l:\,\{r,l\} \in \cE_{\cC}} \int_{(t_{r,p},\, T_{\mathrm{hor}}]} \big(\mathbf{g}_{r,l}^{\bz,\mathrm{pair}}(t)\big)^\top \frac{\dd\bz_r^{[3]}(t)}{\dd t}\dd\mu_{rl}^{\mathrm{wc}}(t)
  \end{aligned}
  \label{eq:dir_T_grad}
\end{equation}
Here~$\mathbb I$ denotes an indicator. For linear waypoint inequalities a single adjoint solve gives
\begin{equation}
 \begin{aligned}
  \nabla_{\bq_r}\cL_{\boldsymbol\rho}
    &=\cM_{r,\bq}^*(\mathbf G_{\bc,r})
       +\mathbb I_{r\in\cV_{\mathrm{geo}}}(\bA_r^{\mathrm{cor}})^\top\tilde{\blambda}_r^{\mathrm{cor}}\,,\\
  \nabla_{\btau_r}\cL_{\boldsymbol\rho}
    &=\diag(\phi'(\btau_r))
       \big(\cM_{r,\bT}^*(\mathbf G_{\bc,r})+\mathbf g_{\bT,r}^{\mathrm{dir}}\big)\,.
 \end{aligned}
  \label{eq:exact_alm_grad}
\end{equation}
If~$S_r$ counts all visited waypoints, local nodes, obstacle nodes and pair nodes, the assembly and pullback take~$O(S_r+M_r)$ operations at fixed order and a bounded number of constraints per node, given the segment indices. The cost of scalar root finding is additional.
\end{proposition}

For a nonlinear waypoint map, replace the linear term by the corresponding Jacobian transpose. If the group factor in~\eqref{eq:p2_density_escape_cost} is frozen at each normalized node during a solve, it contributes no additional derivative. If we evaluate a differentiable time profile~$\bchi(t)$ at~$t_{qj}=t_{r,q-1}+\tau_{r,q,j}T_{r,q}$ with~$t_{r,0}=0$, the direct derivative of~$\widetilde\rho_r$ also contains
\begin{equation}\label{eq:density_chain}
 \sum_{q,j}T_{r,q}\bar\omega_{q,j}^{\mathrm a}
 \dot{\bchi}(t_{qj})^\top|\cG_{\tau,r}^{\mathrm{kd}}(q,j)|_+^\gamma
 \big(\mathbb I_{p<q}+\tau_{r,q,j}\mathbb I_{p=q}\big)\,.
\end{equation}
This follows by differentiating~$t_{qj}$ with respect to~$T_{r,p}$.

\begin{proposition}[Distance tests and a safeguarded scalar solve]
\label{prop:newton_accel}
Let~$\gamma_2>0$ and~$u_{\mathrm{far}}=\sqrt{1+h_0}\ge u_{\mathrm{far}}(\Delta t_{\min})$ as in~\eqref{eq:zero_tunnel_consts}. With local speed bounds~$V_{\mathrm{tr}},V_{\mathrm{rot}}$ satisfying~\eqref{eq:h_dot_bound} at the evaluated node, set~$M_{\mathrm{cbf}}=|V_{\mathrm{tr}}/u_{\mathrm{far}}+V_{\mathrm{rot}}-\gamma|_+$ and let~$r_z$ denote the largest downwash semiaxis. For a body offset~$\varepsilon_0$ and unshifted rate and downwash tests, define
\begin{equation}
  \begin{gathered}
    z_{\mathrm{skip}}=\frac{M_{\mathrm{cbf}}+
     \sqrt{M_{\mathrm{cbf}}^2+4\gamma_2(M_{\mathrm{cbf}}u_{\mathrm{far}}^2+\gamma)}}{2\gamma_2}\,,\qquad
    u_{\mathrm{skip}}=\max\!\left\{\sqrt{1+\varepsilon_0},
        \sqrt{u_{\mathrm{far}}^2+z_{\mathrm{skip}}}\right\}\,,\\
    R_{rl}^{\mathrm{skip}}=\max\!\left\{(\tilde a_r+\tilde a_l)u_{\mathrm{skip}},
          d_{\mathrm{dw},r}+r_{z,r},d_{\mathrm{dw},l}+r_{z,l}\right\}\,.
  \end{gathered}
  \label{eq:outer_skip_radius}
\end{equation}
The following tests apply to a node with safeguarded pair density~$\bar{\bmu}_{rl,\kappa}$.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item If~$\bar{\bmu}_{rl,\kappa}=\bZero$ and~$\|\Delta\bp_{rl}(t_\kappa)\|_2\ge R_{rl}^{\mathrm{skip}}$, all four pair residuals are nonpositive, including~$\cH_{rl}^{\mathrm{body}}+\varepsilon_0$. The node contributes zero to both the PHR value and its gradient.
  \item At distinct centers take an initial value~$\sigma_0\in(0,1)$. In order of preference we use the previous iterate's value at the same node, a continuation estimate~\cite{allgower2003continuation}
  \begin{equation*}
    \Proj_{[\epsilon_\sigma,1-\epsilon_\sigma]}
     \big(\sigma^\star(t_{\kappa-1})+\Delta t_{\kappa-1}\dot\sigma^\star(t_{\kappa-1})\big)\,,
  \end{equation*}
  or the explicit value
  \begin{equation}
    \sigma_{\mathrm{init}} := \frac{\sqrt{\Delta\bp^\top \bQ_l \Delta\bp}}{\sqrt{\Delta\bp^\top \bQ_r \Delta\bp} + \sqrt{\Delta\bp^\top \bQ_l \Delta\bp}} \in (0, 1)
    \label{eq:sigma_analytic_init}
  \end{equation}
  which is the exact maximizer for proportional shapes. If~$\bar{\bmu}_{rl,\kappa}=\bZero$ and~$K(\sigma_0)\ge u_{\mathrm{skip}}^2$, the node can again be omitted provided both directed downwash tests pass.
  \item Otherwise bracket the unique zero of~$K_\sigma$ by interior points with opposite signs. Newton iteration with bisection whenever a trial fails to reduce the bracket sufficiently converges to~$\sigma^\star$. Once full Newton steps are accepted locally, convergence is quadratic.
\end{enumerate}
\end{proposition}

Coincident centers ($h=1$, $\nabla_{\bp}h=\bZero$) are detected before calling~\eqref{eq:sigma_analytic_init} and handled as an infeasible trial; when additional positive offsets are imposed on the rate or downwash residuals, $R_{rl}^{\mathrm{skip}}$ is enlarged accordingly.

\FloatBarrier
\subsection{Choosing the vehicles to optimize together}
\label{sec:mode_decomp}

The initial trajectories~$\btheta^{(0)}$ determine which constraints we include in the first solve. Small values of the following indicators~$\Gamma$ signal little clearance. We recheck the omitted constraints after every merge.
\begin{itemize}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt]
  \item For polyhedral cells, $\Gamma_r^{\mathrm{geo}}$ is the minimum of the body clearances~$-h_{\mathrm{wall}}(\tilde{\cE}_r^{(0)}(p,j),\Pi_{r,m(p),i})$ at local nodes and the waypoint clearances~$-h_{\mathrm{wall}}(\{\bq_r^{(0)}\},\Pi_{r,c}^{\mathrm{cor}})$ at cell intersections. For a bent corridor we can include the endpoint chord in the initial test.
  \item The horizon indicator is~$\Gamma_r^{\mathrm{hor}}=T_{\mathrm{hor}}-T_r^{(0)}$. For a moving obstacle with enclosing radius~$\tilde a_e(t)$, use
  \begin{equation*}
   \Gamma_{r,e}^{\mathrm{ext}}=\min_\kappa
    \big(\|\bp_r^{(0)}(t_\kappa)-\hat{\bp}_e(t_\kappa)\|_2-\tilde a_r-\tilde a_e(t_\kappa)\big)\,.
  \end{equation*}
  \item For a pair, we can use a distance indicator or the ellipsoid residuals. For the first choice define
  \begin{equation*}
    \begin{aligned}
     R_{rl}^{\mathrm{safe}}&=\max\{\tilde a_r+\tilde a_l,d_{\mathrm{dw},r}+r_{z,r},d_{\mathrm{dw},l}+r_{z,l}\}\,,\\
     v_{rl}^{\mathrm{cls}}&=\left|-\left\langle
        \frac{\bp_r-\bp_l}{\|\bp_r-\bp_l\|_2},\dot{\bp}_r-\dot{\bp}_l
            \right\rangle\right|_+\,,\\
     d_{rl}^{\mathrm{cor}}&=\dist(\cF_r^{\mathrm{pos}},\cF_l^{\mathrm{pos}})
        -R_{rl}^{\mathrm{safe}}-\tau_{\mathrm{cls}}(v_{\max,r}+v_{\max,l})\,.
    \end{aligned}
  \end{equation*}
  Always activate a pair with coincident centers. Otherwise we may omit a pair initially if~$d_{rl}^{\mathrm{cor}}>\tau_{\cH}$. For the remaining pairs use
  \begin{equation}
    \begin{aligned}
      \Gamma_{rl}^{\cH,\mathrm{cpl}}
       &=\min_\kappa\big(\|\bp_r^{(0)}(t_\kappa)-\bp_l^{(0)}(t_\kappa)\|_2
             -R_{rl}^{\mathrm{safe}}-\tau_{\mathrm{cls}}v_{rl}^{\mathrm{cls},(0)}(t_\kappa)\big)\\
       &\quad-\eta_{\mathrm{cor}}\big|\tau_{\mathrm{geo}}^{\mathrm{ref}}
                   -\min(\Gamma_r^{\mathrm{geo}},\Gamma_l^{\mathrm{geo}})\big|_+\,.
    \end{aligned}
    \label{eq:gamma_H_example}
  \end{equation}
  The final term favors early activation near walls. We may instead use~$-\max_{\kappa,a}\cH_{rl,a}^{\mathrm{sc}}(\btheta_r^{(0)},\btheta_l^{(0)};t_\kappa)$ with each component divided by its own positive scale. Use thresholds in the corresponding units.
\end{itemize}
We include a constraint when its indicator falls below or equals its threshold. In particular,
\begin{equation*}
 \begin{aligned}
 \cE_{\mathrm{act}}&=\{\{r,l\}\in\cE^{\mathrm{col}}:\Gamma_{rl}^{\cH}\le\tau_{\cH}\}\,,&
 \cV_{\cH}&=\{r:\exists\,l,\ \{r,l\}\in\cE_{\mathrm{act}}\}\,,\\
 \cV_{\mathrm{geo}}&=\{r:\Gamma_r^{\mathrm{geo}}\le\tau_{\mathrm{geo}}\}\cup\cV_{\cH}\,,&
 \cV_{\mathrm{hor}}&=\{r:\Gamma_r^{\mathrm{hor}}\le\tau_{\mathrm{hor}}\}\,,\\
 \cO_{r,\mathrm{act}}^{\mathrm{ext}}&=\{e:\Gamma_{r,e}^{\mathrm{ext}}\le\tau_{\mathrm{ext}}\}\,.
 \end{aligned}
\end{equation*}
Let~$\cV_{\mathrm{loc}}$ be the union of~$\cV_{\mathrm{geo}}$, $\cV_{\mathrm{hor}}$ and the vehicles with active external obstacles. Multipliers of omitted constraints are reset to zero. While the indicators~$\Gamma$ select the initial active set, skipping pair evaluations within an inner solve relies on the exact screening radius in Proposition~\ref{prop:newton_accel}.

The components~$\cC_q$ determine the variables to optimize jointly. We compare the size of each component with a threshold~$C_{\mathrm{loc}}$, typically five or six, with six as the default,
\begin{equation}
  \cV = \cV_{\mathrm{mic}} \sqcup \cV_{\mathrm{mac}}, \qquad
  \cV_{\mathrm{mic}} := \!\!\bigsqcup_{|\cC_q| \le C_{\mathrm{loc}}}\!\! \cC_q, \qquad
  \cV_{\mathrm{mac}} := \!\!\bigsqcup_{|\cC_q| > C_{\mathrm{loc}}}\!\! \cC_q.
  \label{eq:four_mode_partition}
\end{equation}
\begin{table}[htbp]
 \centering
 \caption{Choice of variables within one conflict cluster.}
 \label{tab:p2_lift_map}
 \small
 \begin{tabularx}{\linewidth}{@{}l l >{\raggedright\arraybackslash}X@{}}
  \toprule
  Method & Cluster size & Optimization and checks\\
  \midrule
  Direct & $|\cC_q|\le C_{\mathrm{loc}}$ & Optimize the individual waypoints and durations jointly, then recheck omitted constraints.\\[3pt]
  Group initialization & $|\cC_q|>C_{\mathrm{loc}}$ & Coordinate the motion and deformation of groups, recover individual initial trajectories, refine them jointly and repeat the same checks.\\
  \bottomrule
 \end{tabularx}
\end{table}

Table~\ref{tab:p2_lift_map} summarizes the two branches. A singleton~$\{r\}$ with~$r\notin\cV_{\mathrm{loc}}$ requires only the unconstrained minimization of~$J_r$~\cite{wang2022gcopter}, which is skipped if its gradient already meets the tolerance. For a larger cluster, \Section{sec:fluid_mode4b} constructs a group-level initialization for the joint individual solve. Stationarity is verified across all coordinates upon convergence.

For example, vehicles~3 and~4 in Figure~\ref{fig:solver_flow} initially form a pair independent of vehicles~5 through~9. After both clusters move around an obstacle, vehicles~4 and~5 may enter the same narrow region. Adding the edge~$\{4,5\}$ gives a seven-vehicle component and changes the initialization method. Vehicles~1 and~2 remain independent.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig11_conflict_graph_solver.pdf}
\caption{A change of solver at~$C_{\mathrm{loc}}=6$. The short bar denotes a wall constraint on vehicle~2. The dashed edge connects two previously independent components. Node positions indicate connectivity.}
\label{fig:solver_flow}
\end{figure}

After the parallel solves we merge the trajectories, test all candidate constraints and bisect intervals for which a separation bound is inconclusive. A new edge joins the corresponding components. We then select the method using the new component size.

\begin{proposition}[Finite additions and extension of the KKT equations]
\label{prop:disc_invariance}
Fix a finite candidate set, a maximum grid depth and an individual objective independent of the partition. In each solve keep the active set, offsets and grid fixed. Retain all previously activated constraints and nodes and require each restart to add at least one constraint or midpoint. Then there are finitely many restarts. If the final individual solution satisfies the KKT equations of the retained problem in \emph{all} individual variables and all omitted inequalities on the same grid are feasible, assigning zero multipliers to the omitted inequalities gives a KKT point of the full discrete problem.
\end{proposition}

The indicators are fixed for each solve and require no derivatives. The proof in~\App{app:proofs} extends one multiplier vector.

\FloatBarrier
\subsection{Inner iterations and limit points}
\label{sec:cluster_conv}

We minimize~\eqref{eq:cluster_alm} by limited-memory BFGS (L-BFGS), with the multiplier densities and penalties fixed during each inner solve. The outer iteration updates these quantities separately for each block.
\begin{enumerate}[label=\textbf{(\alph*)}, leftmargin=2.0em, itemsep=2pt]
  \item \textbf{Diagonal scaling.} Rescaling a segment of fixed normalized shape to length~$T$ multiplies its effort by~$T^{1-2s_r}$. For snap the exponent is~$-7$. To account for this scaling and the differences in~$w_r$, we use a diagonal matrix~$\mathbf P_r^{(k)}=\diag(\mathbf p_{\bq,r}^{(k)},\mathbf p_{\btau,r}^{(k)})$ and initial inverse Hessian~$H_0^{(k)}=(\mathbf P_{\cC}^{(k)})^2$~\cite{gilbert1989variable,liu1989lbfgs}. With~$\Pi=\Proj_{[p_{\min},p_{\max}]}$ and~$0<p_{\min}\le p_{\max}<\infty$, set
  \begin{equation}
    \begin{aligned}
     d_{q,r,p}^{(k)}&=w_r^{(k)}c_{s_r}\big(T_{r,p}^{1-2s_r}+T_{r,p+1}^{1-2s_r}\big)
                  +\bar d_{q,r,p}^{\mathrm{PHR},(k)}\,,\\
     d_{\tau,r,p}^{(k)}&=\phi'(\tau_{r,p})^2\left[
       w_r^{(k)}(2s_r-1)2s_r E_{r,p}T_{r,p}^{-2}+\bar d_{\tau,r,p}^{\mathrm{PHR},(k)}\right]\,,\\
     p_{\xi,r,p}^{(k)}&=\Pi\big((d_{\xi,r,p}^{(k)}+\epsilon_{\mathrm{reg}})^{-1/2}\big)\,,
       \qquad \xi\in\{q,\tau\}\,.
    \end{aligned}
    \label{eq:diag_precond}
  \end{equation}

  Here~$E_{r,p}$ denotes segment effort, $c_{s_r}>0$ a scaling constant, $\bar d^{\mathrm{PHR}}$ nonnegative curvature estimates and~$\epsilon_{\mathrm{reg}}>0$ a regularizer.

  \item \textbf{Reusing curvature pairs.} Let~$\eta_\rho=\max_b(\rho_b^{(k)}/\rho_b^{(k-1)})$ and let~$\eta_{\cA}$ measure the fraction of changed active constraints. When~$\eta_\rho\le\bar\eta_\rho$ and~$\eta_{\cA}\le\bar\eta_{\cA}$, test a truncated step~$\mathbf s_0=-\alpha_{\mathrm{tr}}H_{\mathrm{old}}\mathbf g_0$ with~$0<\alpha_{\mathrm{tr}}\le1$, using the previous positive definite inverse approximation~\cite{conn2000trust}. For a nonzero initial gradient~$\mathbf g_0$ let~$\mathbf g_1$ be the gradient at the trial point. The tests are
  \begin{equation}
    \begin{aligned}
      \varrho_{\mathrm{val}}&=\frac{\cL_{\boldsymbol\rho^{(k)}}(\btheta_0)
             -\cL_{\boldsymbol\rho^{(k)}}(\btheta_0+\mathbf s_0)}
        {(1-\alpha_{\mathrm{tr}}/2)(-\mathbf g_0^\top\mathbf s_0)}
          \in[c_{\mathrm{lo}},c_{\mathrm{hi}}]\,,\\
      \varrho_{\mathrm{curv}}&=\frac{\mathbf s_0^\top(\mathbf g_1-\mathbf g_0)}
       {-\alpha_{\mathrm{tr}}\mathbf g_0^\top\mathbf s_0}
          \in[\kappa_{\mathrm{lo}},\kappa_{\mathrm{hi}}]\,.
    \end{aligned}
    \label{eq:lbfgs_conf_interval}
  \end{equation}
  If both tests pass, accept the step and retain the curvature pairs. Typical intervals are~$[0.25,4]$ and~$[0.2,5]$. Otherwise discard the history and use~$H_0^{(k)}$ to start a cautious L-BFGS iteration with a weak Wolfe line search~\cite{li2001cautious,nocedal2006numerical,lewis2013nonsmooth,wang2022gcopter}.

  \item \textbf{Safeguarded multiplier update.} Let~$\btheta^{(k+1)}=\btheta_{\cC}^{(k+1)}$ be an inner iterate satisfying~$\|\nabla\cL_{\boldsymbol\rho^{(k)}}\|_\infty\le\varepsilon_{\mathrm{grad}}^{(k)}$. For~$\kappa_{\mathrm{disp}}\ge1$, $\beta_\rho>1$ and~$0<\gamma_{\mathrm{tol}}<1$, the block update follows the safeguarded augmented Lagrangian method~\cite{conn1991globally,birgin2014practical},
  \begin{equation}
    \begin{aligned}
      \bLambda_{b}^{(k+1)} &= \Big|\bar{\bLambda}_{b}^{(k)} + \rho_b^{(k)}\bh_b\big(\btheta_{\cC}^{(k+1)}\big)\Big|_+,
       \\
      \bar{\bLambda}_{b}^{(k+1)} &= \Pi_{[0,\, \mu_{\max}]}\!\big(\bLambda_{b}^{(k+1)}\big), \\[2pt]
      V_b^{(k+1)} &:= \left\|\max\!\left(\bh_b\big(\btheta_{\cC}^{(k+1)}\big),\; -\frac{\bar{\bLambda}_{b}^{(k)}}{\rho_b^{(k)}}\right)\right\|_\infty, \\[2pt]
      \tilde{\rho}_b^{(k+1)} &=
      \begin{cases}
        \min(\rho_{\mathrm{PHR}}^{\max},\, \beta_\rho \rho_b^{(k)}), & V_b^{(k+1)} > \gamma_{\mathrm{tol}}\,V_b^{(k)}, \\
        \rho_b^{(k)}, & \text{otherwise}\,,
      \end{cases}
       \\
       \rho_b^{(k+1)} &= \max\!\left\{\tilde\rho_b^{(k+1)},
               \kappa_{\mathrm{disp}}^{-1}\max_{b'\in\mathcal B}\tilde\rho_{b'}^{(k+1)}\right\}\,.
    \end{aligned}
    \label{eq:alm_update}
  \end{equation}
  In addition to the gradient we test the unscaled residuals
  \begin{equation*}
   v_{\max}=\max_b\|\,|\bh_b|_+\,\|_\infty\,,\qquad
   c_{\max}=\max_b\|\min(|-\bh_b|_+,\bLambda_b)\|_\infty\,.
  \end{equation*}
\end{enumerate}

The next theorem establishes the convergence properties of the outer augmented Lagrangian iteration (\App{app:proofs}), retaining the derivatives of duration-dependent quadrature weights.

\begin{theorem}[Limit points of the blockwise augmented Lagrangian]
\label{thm:phr_alm_conv}
Fix the discrete problem and offsets. Suppose~\eqref{eq:alm_update} is used with~$\rho_{\mathrm{PHR}}^{\max}=+\infty$, a finite safeguard~$\mu_{\max}$ and~$\varepsilon_{\mathrm{grad}}^{(k)}\to0$. Assume the objective, residuals~$h_i$ and strictly positive node weights~$w_i(\btheta_{\cC})$ are~$C^1$ near a cluster point~$\btheta_{\cC}^\star$. Here~$w_i$ indexes quadrature weights, distinct from the effort prices~$w_r$.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item An infeasible cluster point is stationary for
  \begin{equation*}
    \frac12\sum_b\omega_b^\star\sum_{i\in b}
     w_i(\btheta_{\cC})\,|h_i(\btheta_{\cC})|_+^2
     \quad\text{for some } \omega_b^\star\in[\kappa_{\mathrm{disp}}^{-1},1]\,.
  \end{equation*}
  \item A feasible cluster point is a KKT point under the Mangasarian--Fromovitz constraint qualification (MFCQ). The same holds under constant positive linear dependence (CPLD)~\cite{qi2000cpld} if the term involving derivatives of the weights in~\eqref{eq:weighted_alm_stat} tends to zero. Along the convergent subsequence, $v_{\max},c_{\max}\to0$. Freezing the effort prices there gives the same stationarity equation as in Theorem~\ref{thm:main_nbs}.
\end{enumerate}
\end{theorem}

In online execution, each converged candidate is verified against the continuous-time interval bounds of Theorem~\ref{thm:main_zero_tunnel}, with the shifted prior trajectory retained as a fallback under Proposition~\ref{prop:receding_feas}.

\FloatBarrier
\subsection{Planning and rechecking}
\label{sec:algorithms}

Algorithm~\ref{alg:main} uses the same individual optimization and acceptance tests after either initialization. Algorithm~\ref{alg:grad} evaluates a fixed-grid objective. Algorithm~\ref{alg:p2_blob_grad} in~\Section{sec:fluid_mode4b} gives the separate group calculation. The implementation uses the \texttt{minco}, \texttt{flatness} and \texttt{lbfgs} interfaces of GCOPTER~\cite{wang2022gcopter}. The reconstructed states and controls can be passed to a geometric controller~\cite{lee2010geometric}.

The initial all-pairs test takes~$O(N)$ pair comparisons per vehicle and~$O(N^2)$ across the fleet at fixed sample count. Restricting the candidate set or using spatial searches changes this cost.

\begin{algorithm}[p]
\caption{Joint planning with conflict clusters and a common final check}
\label{alg:main}
\linespread{1.0}\fontsize{8.2pt}{9.1pt}\selectfont
\begin{algorithmic}[1]
  \setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
  \Require Candidate pairs, individual constraints and predictions, thresholds~$\Gamma$,
     bargaining and density parameters, time grids, offsets, $C_{\mathrm{loc}}$, PHR settings,
     tolerances and computation limit~$T_{\mathrm{bud}}$.
  \Ensure Verified trajectories~$\{\bz_r^\star\}_{r\in\cV}$ (or a validated fallback / failure status).
  \ParFor{$r\in\cV$}
    \State Shift the previous trajectory and multipliers, or initialize individually with zero multipliers.
  \EndParFor
  \State Validate and store the shifted trajectories as a fallback (Proposition~\ref{prop:receding_feas}).
  \State Share the reference trajectories. Compute and freeze~$\mu_r,\alpha_r,D_r,\tilde\delta_r$.
  \State Apply the indicators, reset omitted multipliers and initialize the grids~\eqref{eq:quad_measures}.
  \Repeat
    \State Compute connected components of the accumulated graph~$(\cV,\cE_{\mathrm{act}})$.
    \ParFor{each component~$\cC_q$}
      \If{$|\cC_q|>C_{\mathrm{loc}}$}
        \State Form partitions by~\eqref{eq:p2_three_metrics}--\eqref{eq:p2_part_obj} and initialize group motion.
        \State Evaluate candidate groups by Algorithm~\ref{alg:p2_blob_grad} and prune dominated partitions via~\eqref{eq:p2_prune_cond}.
        \State Lift the chosen~$\widehat Y$ to individual initial trajectories and build neighbor lists.
      \EndIf
      \If{$\cC_q=\{r\}$ and~$r\notin\cV_{\mathrm{loc}}$}
        \State Minimize~$J_r$ by L-BFGS if~$\|\nabla J_r\|_\infty>\varepsilon_{\mathrm{grad}}^\star$. Save the result.
      \Else
        \State Initialize the safeguarded densities, penalties, $V_b^{(0)}=\infty$ and empty history.
        \For{$k=0,\ldots,K_{\mathrm{alm}}-1$}
          \State Set~$\varepsilon_k=\max\{\varepsilon_{\mathrm{grad}}^\star,0.3^k\varepsilon_{\mathrm{grad}}^{(0)}\}$. Form~\eqref{eq:diag_precond}.
          \State Evaluate by Algorithm~\ref{alg:grad}. Reuse curvature pairs only if~\eqref{eq:lbfgs_conf_interval} passes.
          \State Enlarge the trial radius on acceptance. Otherwise shrink it and reset the history.
          \For{$j=0,\ldots,J_{\mathrm{lb}}-1$}
            \If{$\|\mathbf g_{\mathrm{in}}\|_\infty\le\varepsilon_k$ or the time limit is reached} \textbf{break} \EndIf
            \State Compute the two-loop direction. Apply~\eqref{eq:p2_nonuniform_update} when appropriate.
            \State Use a weak Wolfe search with Algorithm~\ref{alg:grad} and update the curvature pairs.
          \EndFor
          \State Compute~$v_{\max},c_{\max},V_b$ and update the multipliers and penalties by~\eqref{eq:alm_update}.
          \If{all three stopping tolerances hold or time is exhausted} \textbf{break} \EndIf
        \EndFor
        \State Store the individual candidate, residuals and solver status.
      \EndIf
    \EndParFor
    \State Merge candidates. Check the original constraints, derivative bounds and interval tests.
    \State Activate violated omissions. Bisect unresolved intervals if allowed and interpolate densities.
  \Until{the checks pass, nothing can be added, or the time limit is reached}
  \State Accept the candidate if all checks pass; otherwise revert to the validated fallback (or report failure).
  \State Recover states and controls by~\eqref{eq:flat_map} and retain the corresponding coefficients.
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[p]
\caption{Fixed-grid evaluation of the individual objective and gradient}
\label{alg:grad}
\linespread{1.0}\fontsize{8.2pt}{9.1pt}\selectfont
\begin{algorithmic}[1]
  \setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
  \Require Component~$(\cC,\cE_{\cC})$, active constraints, $\btheta_{\cC}$, $\bar{\bLambda}_{\cC}$, $\boldsymbol\rho$,
   bargaining data, distance bounds, cached splits and weights~\eqref{eq:quad_measures}.
  \Ensure Augmented Lagrangian value~$\cL_{\boldsymbol\rho}$ and gradient~$\{\nabla_{\btheta_r}\cL_{\boldsymbol\rho}\}_{r\in\cC}$.
  \ParFor{$r\in\cC$}
    \State Recover~$(\bc_r,\bT_r)$ by~$\cM_r$. Initialize local value and derivative accumulators.
    \State Evaluate~$E_r,\tilde u_r,w_r$ and~$J_r$ by~\eqref{eq:nbs_logquad}, \eqref{eq:nbs_weight} and~\eqref{eq:single_agent_reg}.
    \State Include local weight derivatives, including~\eqref{eq:density_chain} if needed.
    \State Accumulate active waypoint, wall and horizon terms with their prescribed offsets.
    \State Evaluate active external obstacles. Include the physical time shifts in~\eqref{eq:dir_T_grad}.
  \EndParFor
  \ParFor{each active edge~$\{r,l\}\in\cE_{\cC}$}
    \For{each~$t_\kappa\in\mathsf T_{rl}$}
      \State Recover poses and rates, using hover after arrival. Check the assumed speed bounds.
      \If{the centers coincide} record violation and return a failure flag. \EndIf
      \If{the first test in Proposition~\ref{prop:newton_accel} applies} \textbf{continue} \EndIf
      \State Select~$\sigma_0$ from the cache, the time prediction or~\eqref{eq:sigma_analytic_init}.
      \If{the second test in Proposition~\ref{prop:newton_accel} applies} \textbf{continue} \EndIf
      \State Solve~$K_\sigma=0$ by safeguarded Newton iteration. Store~$\sigma^\star$ and the prediction rate.
      \State Evaluate the four residuals with the specified offsets and add their weighted PHR values.
      \If{all effective multipliers vanish} \textbf{continue} \EndIf
      \State Apply Proposition~\ref{thm:ellipsoid_calc} and the two flatness adjoints to both vehicles.
      \State Accumulate coefficient derivatives and the time terms in~\eqref{eq:dir_T_grad}.
    \EndFor
  \EndParFor
  \State Sum local contributions by vehicle and form suffix sums of time shifts.
  \ParFor{$r\in\cC$}
    \State Reuse the banded factors to compute the two gradients in~\eqref{eq:exact_alm_grad}.
  \EndParFor
  \State \Return $\cL_{\boldsymbol\rho}$ and~$\{\nabla_{\btheta_r}\cL_{\boldsymbol\rho}\}_{r\in\cC}$.
\end{algorithmic}
\end{algorithm}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\FloatBarrier

\section{Group planning and individual refinement}
\label{sec:fluid_mode4b}

\subsection{From individual vehicles to deformable groups and back}
\label{sec:p2_sequential}

In a large conflict cluster, several vehicles often enter a corridor from the same direction. We first decide where these vehicles should pass an obstacle and where their formation should contract. We then let each vehicle choose its own trajectory. The group calculation supplies an initial condition for this second problem.

Choose a partition of~$\cC$ using position and heading. Membership in the same part defines an equivalence relation~$\sim$ with~$\cC/{\sim}=\{\cU_1,\ldots,\cU_M\}$. Represent part~$\cU_i$ by a center~$\bmu_i$ and a symmetric positive definite semiaxis matrix~$\bS_i$. Each group has nine coordinates. The reduced configuration manifold is~$\cM_{\sim}=\fF^M$ with~$\fF=\Real^3\times\PosSym(3)$. The reference direction used in~\Section{sec:mobility} can come from the endpoints, corridor or a transport field before individual trajectories have been timed.

For member~$j$ of~$\cU_i$ write~$\omega_{ij}$ for its individual bargaining weight~$\alpha_r$ in~\eqref{eq:dof_nbs_alpha}. Assign the group weight~$\Omega_i=\sum_{j\in\cU_i}\omega_{ij}$, written as~$\alpha_m$ when we use~$m$ as the group index. The center and the six shape coordinates share segment durations and a common group arrival time~$T_i=\sum_{p=1}^{M_i}T_{i,p}$. Other groups may arrive at different times. We hold each completed group fixed until~$\max_iT_i$ for the interaction tests.

The group trajectories~$\widehat Y$ determine initial waypoints for the members, using the prescribed endpoints and relative positions. We then restore the individual weights, release the common durations and optimize all~$\btheta_r=(\bq_r,\btau_r)$ under the individual constraints. The sequence is
\begin{equation}
  Y^{(0)}\xrightarrow[\Omega_i,\,T_i]{\text{group solve}}\widehat Y
   \xrightarrow{\text{lift}}\btheta_{\cC}^{(0)}
   \xrightarrow[\omega_{ij},\,T_{ij}]{\text{joint refinement}}\btheta_{\cC}^{\mathrm{out}}
   \xrightarrow{\text{recheck}}\{\bz_{ij}^{\mathrm{out}}\}\,.
  \label{eq:p2_sequential_pair}
\end{equation}
The final optimization uses~\eqref{eq:single_agent_reg} and the pair constraints on the shared physical clock (Figure~\ref{fig:two_stage_flow}). Subsequent events may trigger asynchronous replanning for a single vehicle or a local conflict cluster over its remaining duration~$T_r^{\mathrm{rem}}$ under Proposition~\ref{prop:receding_feas}, leaving unaffected trajectories unchanged and synchronizing concurrent updates via atomic version checks.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/fig12_two_stage_pipeline.pdf}
  \caption{Two-stage quotient-manifold planning and refinement pipeline: macroscopic optimization on~$\cM_{\sim}=\fF^M$ lifts to an individual warm start~$\btheta_{\cC}^{(0)}$, followed by joint PHR-ALM/L-BFGS refinement with~$O(KN)$ Verlet screening, verification, and event-driven asynchronous local replanning on~$T_r^{\mathrm{rem}}$.}
  \label{fig:two_stage_flow}
\end{figure}

\begin{remark}[Dependence on the partition]
\label{rem:recursive_stacking}
A low-weight vehicle can inherit the route selected for a high-weight group. Refinement can then depend on this initial allocation, even after each member recovers its individual weight. The same construction can in principle be repeated on a coarser partition if the number of groups is large. We study a single group level followed by an individual solve.

\end{remark}

\subsection{Mobility and effective inertia}
\label{sec:inertial_fluid}

The average number density~$\bar\rho_m(t)=n_m/V_m(t)$ limits the compression of a group through~$\bar\rho_m\le\rho_{\max}$~\cite{maury2010macroscopic}. This average cannot distinguish the effects of displacing two members of the same group. For example, a maneuver that saves one member~$\delta_c>0$ but costs its neighbors~$\delta_{\mathrm{nbr}}>\delta_c$ increases total effort by~$\delta_{\mathrm{nbr}}-\delta_c$.

We use \emph{effective inertia} to quantify the reluctance to change a planned trajectory~\cite{li2019}. For a reference scale~$\rho_\star>0$, define the inertial density by the same regularized reciprocal as in~\eqref{eq:dof_nbs_alpha},
\begin{equation}
  \rho_i^{\mathrm I}=R_\varepsilon(\mu_i)=\rho_\star r_i\,,\quad
  R_\varepsilon(s)=\rho_\star\frac{1+\varepsilon}{s+\varepsilon}\,,\quad
  R_\varepsilon'(s)=-\rho_\star\frac{1+\varepsilon}{(s+\varepsilon)^2}<0\,.
  \label{eq:inertial_density}
\end{equation}
For~$\mu_i>0$, $\rho_i^{\mathrm I}\mu_i\to\rho_\star$ as~$\varepsilon\downarrow0$, while at fixed~$\varepsilon>0$ the density stays bounded even at zero mobility. Monotonicity of~$R_\varepsilon$ carries mobility bounds~$\mu_i^-\le\mu_i\le\mu_i^+$ directly to~$R_\varepsilon(\mu_i^+)\le\rho_i^{\mathrm I}\le R_\varepsilon(\mu_i^-)$. On the occupied domain~$\cD_m$, choose a nonnegative continuous partition of unity~$\sum_{i\in\cU_m}\eta_i(\bx)=1$ and interpolate
\begin{equation}
  \mu_m(\bx)=\sum_{i\in\cU_m}\eta_i(\bx)\mu_i,\qquad
  \rho_m^{\mathrm I}(\bx)=R_\varepsilon\big(\mu_m(\bx)\big).
  \label{eq:p2_nonuniform_inertia}
\end{equation}
For~$U\subseteq\cD_m$ with~$0<|U|<\infty$ write~$G_U(s)=|\{\bx\in U:\mu_m(\bx)\le s\}|/|U|$. Integrating~$R_\varepsilon(x)=R_\varepsilon(1)+\int_x^1(-R_\varepsilon'(s))\dd s$ over~$U$ and exchanging the nonnegative integrals gives
\begin{equation*}
 \langle\rho_m^{\mathrm I}\rangle_U=\rho_\star+
  \rho_\star(1+\varepsilon)\int_0^1\frac{G_U(s)}{(s+\varepsilon)^2}\dd s\,.
\end{equation*}
Thus~$G_U\ge G_V$ pointwise implies a larger or equal mean density on~$U$, with strict inequality when the distribution functions differ on a set of positive measure (Figure~\ref{fig:ellipse_density}).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.76\textwidth]{figures/fig13_inertial_density.pdf}
\caption{Inertial density on the same formation geometry. Darker shading marks lower residual mobility, higher effective inertial density and larger bargaining weight.}
\label{fig:ellipse_density}
\end{figure}

\smallhead{Weighting a trial step}
The density enters twice. The factor~$r_i^p$ modifies the bargaining weight. We can also scale the change~$\Delta\bp_i^{(\ell)}(t)=\bp_i^{(\ell+1)}(t)-\bp_i^{(\ell)}(t)$ between iterations, without imposing a speed limit in physical time. Let~$\mathbf g_i=\nabla_{\btheta_i}\cL_{\boldsymbol\rho}$, $\mathbf G_i\succ0$ and~$s_\ell>0$. For diagonal scaling, $\mathbf G_i^{-1}=(\mathbf P_i^{(k)})^2$. Differentiating a local positive definite quadratic gives
\begin{equation}
  \delta\btheta_i
    =\arg\min_{\mathbf h}\left\{\mathbf g_i^\top\mathbf h+
      \frac{r_i}{2s_\ell}\mathbf h^\top\mathbf G_i\mathbf h\right\}
    =-s_\ell\frac{\mu_i+\varepsilon}{1+\varepsilon}\,\mathbf G_i^{-1}\mathbf g_i .
  \label{eq:p2_nonuniform_update}
\end{equation}
For the same preconditioned gradient, decreasing mobility shortens the step. As a simple example, minimize~$(r_cx_c^2+r_ex_e^2)/2$ subject to~$x_c+x_e=b>0$. The stationarity condition~$r_cx_c=r_ex_e$ gives~$x_c/x_e=(\mu_c+\varepsilon)/(\mu_e+\varepsilon)$. To assess the effect of a step on the entire affected set~$\mathcal I$ we record
\begin{equation}
  \Delta E_{\mathrm{tot}}=\sum_{i\in\mathcal I}
   \left[E_i(\btheta_i^{(\ell+1)})-E_i(\btheta_i^{(\ell)})\right].
  \label{eq:team_energy_change}
\end{equation}
For~$\mu_i\equiv1$ and~$p=0$ the weights and step scales reduce to their baseline values.

\subsection{Geometry and deformation of a group}
\label{sec:p2_geom}

\phantomsection\label{sec:p2_bw_manifold}
Each group carries a fixed number of vehicles. As the group enters a narrow passage, its ellipsoid can contract in one direction and expand in another. We prescribe the volume and semiaxis bounds separately.

\begin{definition}[Deformable group]
\label{def:p2_blob}
Let~$\cP=\{\cU_1,\ldots,\cU_M\}$ partition~$\cV$ and write~$n_m=|\cU_m|$, so that~$\sum_m n_m=N$. The count~$n_m$ is the conserved mass of group~$m$. Its center~$\bmu_m(t)\in\Real^3$ and symmetric matrix~$\bS_m(t)\in\PosSym(3)$ determine the shape~$\bSigma_m=\bS_m^2$ and the occupied ellipsoid
\begin{equation}
   \cE_m(t)=\{\bx:(\bx-\bmu_m)^\top\bSigma_m^{-1}(\bx-\bmu_m)\le1\}
           =\bmu_m(t)+\bS_m(t)\mathbb B_3\,,
  \label{eq:p2_blob_def}
\end{equation}
where~$\mathbb B_3$ is the closed unit ball. A change of variables gives the volume and mean number density
\begin{equation}
  V_m(t) := \Vol\big(\cE_m(t)\big) = \frac{4\pi}{3}\det\bS_m(t),
  \qquad
  \bar{\rho}_m(t) := \frac{n_m}{V_m(t)}.
  \label{eq:p2_volume_density}
\end{equation}
Choose an exclusion volume~$v_{r,\mathrm{excl}}>0$ from the body dimensions and the nominal downwash height~$H_{\mathrm{crit}}^{\mathrm{dw}}(\theta_{\mathrm{nom}})$ in Theorem~\ref{thm:main_se3_feas}. A packing fraction~$\eta_{\mathrm{pack}}\in(0,1]$ gives the effective volume~$v_{r,\mathrm{eff}}=v_{r,\mathrm{excl}}/\eta_{\mathrm{pack}}$. For identical vehicles write this as~$v_{\mathrm{eff}}$ and set
\begin{equation}
  V_{\min,m} := \sum_{r\in\cU_m} v_{r,\mathrm{eff}} = n_m\,v_{\mathrm{eff}},
  \qquad
  V_{\max,m} := \max\!\big(V_m(0),\; \kappa_{\mathrm{exp}}\,V_{\min,m}\big)
  \quad (\kappa_{\mathrm{exp}} \ge 1),
  \label{eq:p2_vol_bounds_def}
\end{equation}
where~$V_m(0)$ is the initial volume. The ratio~$\bar r_{v,m}=V_{\max,m}/V_{\min,m}$ determines the range of mean density, from~$\rho_{\min,m}=n_m/V_{\max,m}$ to~$\rho_{\max}=1/v_{\mathrm{eff}}$. We use the occupied fraction and its associated resistance
\begin{equation}
  \varphi_m(t) := \frac{\bar{\rho}_m(t)}{\rho_{\max}}
  = \frac{V_{\min,m}}{V_m(t)}\in(0,1],
  \qquad
  \mathcal{R}_{\rho}(\varphi)
  :=1+\kappa_{\rho}\frac{\varphi}{1-\varphi+\varepsilon_{\rho}},
  \quad \kappa_{\rho}\ge0,\ \varepsilon_{\rho}>0 .
  \label{eq:p2_density_resistance}
\end{equation}
As a group contracts, the factor~$\mathcal R_\rho$ increases the cost of violating a soft limit. For nonnegative weights~$\omega_{m,a}$ and~$\gamma_{\mathrm{soft}}>1$ define
\begin{equation}
  \mathcal{C}_m^{\mathrm{esc}}
  := \int_0^{T_m}\mathcal{R}_{\rho}\!\big(\varphi_m(t)\big)
  \sum_{a\in\mathcal{A}_m^{\mathrm{soft}}}
  \omega_{m,a}\big[g_{m,a}^{\mathrm{soft}}(t)\big]_+^{\gamma_{\mathrm{soft}}}\dd t .
  \label{eq:p2_density_escape_cost}
\end{equation}
In the individual refinement we use the same factor for the local penalties of members of group~$m$. The number density controls this penalty, while the inertial density of~\eqref{eq:inertial_density} weights the individual adjustments.

Let~$\sigma_{\mathrm{safe}}>0$ be the minimum semiaxis and~$R_{\mathrm{geo}}\ge\sigma_{\mathrm{safe}}$ the maximum semiaxis allowed by the corridor. Write~$\Pi_i=\{\bx:\bn_i^\top\bx\le d_i\}$, with~$\|\bn_i\|_2=1$. With~$\lambda=1-\sigma$ and~$\Delta\bmu=\bmu_m-\bmu_{m'}$, the contact function of Definition~\ref{def:sep_ops} becomes
\begin{equation}
  \cK(\cE_m,\cE_{m'})=
    \max_{0<\lambda<1}\lambda(1-\lambda)\Delta\bmu^\top
      \big((1-\lambda)\bSigma_m+\lambda\bSigma_{m'}\big)^{-1}\Delta\bmu\,.
  \label{eq:p2_k_sep}
\end{equation}
We impose the first four constraints below on~$[0,T_m]$ and the last on~$[0,T_{\max}^{\mathrm{blob}}]$, where~$T_{\max}^{\mathrm{blob}}=\max_m T_m$. After arrival the group keeps its terminal center and shape.
\begin{align}
  g_m^{\mathrm{vol,lo}}(t) &:= -\ln\det\bS_m(t) + \ln\!\left(\frac{3 V_{\min,m}}{4\pi}\right) \le 0
    \quad (V_m\ge V_{\min,m})\,,
    \label{eq:p2_vol_con_lo} \\
  g_m^{\mathrm{vol,hi}}(t) &:= \ln\det\bS_m(t) - \ln\!\left(\frac{3 V_{\max,m}}{4\pi}\right) \le 0
    \quad (V_m\le V_{\max,m})\,,
    \label{eq:p2_vol_con_hi} \\
  \sigma_{\mathrm{safe}}\bI_3 &\preceq \bS_m(t) \preceq R_{\mathrm{geo}}\bI_3
    \,,
    \label{eq:p2_thick_con} \\
  h_{\mathrm{wall}}\big(\cE_m(t), \Pi_i\big) &:= \|\bS_m(t)\bn_i\|_2 + \bn_i^\top \bmu_m(t) - d_i \le 0,
    \label{eq:p2_wall_socp} \\
  h\big(\cE_m(t), \cE_{m'}(t)\big) &:= 1 - \cK\big(\cE_m(t), \cE_{m'}(t)\big) \le 0 \qquad (m \neq m').
    \label{eq:p2_inter_sep}
\end{align}
\end{definition}

\begin{remark}[Volume and aspect ratio]
\label{rem:p2_barotropic_physics}
The lower volume bound limits compression and the upper bound keeps the group together in open space. Setting the two volumes equal gives an incompressible group. The spectral bounds control the thinnest direction and provide a common radius for the spatial search in~\Section{sec:p2_solver_theory}.
\end{remark}

\begin{proposition}[Convexity and shape derivatives]
\label{prop:p2_blob_grads}
Equip~$\fF$ with the inner product
\begin{equation*}
  \langle(\delta\bmu,\delta\bS),(\tilde{\bmu},\tilde{\bS})\rangle
  = \delta\bmu^\top\tilde{\bmu} + \Tr(\delta\bS\,\tilde{\bS})\,.
\end{equation*}
\begin{enumerate}[label=\textbf{(\roman*)}]
  \item The lower volume bound, semiaxis bounds and fixed wall constraints define convex sets in~$(\bmu_m,\bS_m)$. The upper volume bound is generally nonconvex, as is intergroup separation. The two volume residuals admit difference-of-convex representations.
  \item The gradients on the symmetric tangent space are
  \begin{equation}
    \begin{aligned}
      \nabla_{\bS} g_m^{\mathrm{vol,lo}} &= -\bS_m^{-1}, &\qquad
      \nabla_{\bS} g_m^{\mathrm{vol,hi}} &= +\bS_m^{-1}, \\[3pt]
      \nabla_{\bmu} h_{\mathrm{wall}} &= \bn_i, &\qquad
      \nabla_{\bS} h_{\mathrm{wall}}&=\frac{(\bS_m\bn_i)\bn_i^\top+\bn_i(\bS_m\bn_i)^\top}{2\|\bS_m\bn_i\|_2}\,.
    \end{aligned}
    \label{eq:p2_closed_grads}
  \end{equation}
  For every~$\bS\in\Sym(3)$, including singular matrices, $\nabla_{\bS}\det\bS=\adj(\bS)$. On~$\PosSym(3)$ the adjugate equals~$(\det\bS)\bS^{-1}$.
  \item For distinct group centers the derivative of~\eqref{eq:p2_inter_sep} follows from Proposition~\ref{thm:ellipsoid_calc} and the chain rule,
  \begin{equation*}
   \nabla_{\bS_m}h=\bS_m(\nabla_{\bSigma_m}h)+(\nabla_{\bSigma_m}h)\bS_m\,.
  \end{equation*}
\end{enumerate}
\end{proposition}
The shape derivative lets us reuse the one-dimensional solver in Proposition~\ref{prop:newton_accel}. The volume terms and the group bargaining objective use the same extension~$\ell_\delta$ as in~\eqref{eq:nbs_logquad}. We give the matrix calculations in~\App{app:p2_proofs}.

\medskip
\phantomsection\label{sec:p2_gelbrich}
\noindent\textbf{Cost of translation and deformation.}
We assign a velocity to every material point of a group by mapping a fixed reference point~$\bxi$ in the unit ball to~$\bmu_m(t)+\bS_m(t)\bxi$. For the uniform distribution on that ball, symmetry gives zero mean and covariance~$c_0\bI_3$ with~$3c_0=\int_0^1 3r^4\dd r=3/5$. Averaging the squared velocity therefore yields a translational term and a Frobenius norm of the shape derivative.

\begin{definition}[Group energy]
\label{def:p2_blob_energy}
Set~$c_0=1/5$ and~$\hat v_m=V_m/V_{\max,m}=\rho_{\min,m}/\bar\rho_m$. For a stiffness~$\kappa_p\ge0$, exponent~$\gamma>1$ and weights~$\varepsilon_{\mathrm{reg}},\lambda_{\mathrm{esc}}\ge0$, define
\begin{align}
  E_m^{(1)}&=\frac{n_m}{2}\int_0^{T_m}
      \big(\|\dot{\bmu}_m\|_2^2+c_0\Tr(\dot{\bS}_m^2)\big)\dd t\,,
    \label{eq:p2_bw_energy} \\
  E_m^{\mathrm{int}}&=\kappa_p n_m\int_0^{T_m}f_\gamma(\hat v_m(t))\dd t\,,\quad
  f_\gamma(v)=\frac{v^{1-\gamma}-1+(\gamma-1)(v-1)}{\gamma(\gamma-1)}\,,
    \label{eq:p2_barotropic_int} \\
  E_m^{\mathrm{blob}}&=E_m^{(1)}+E_m^{\mathrm{int}}+
       \varepsilon_{\mathrm{reg}}E_m^{(3)}+\lambda_{\mathrm{esc}}\mathcal C_m^{\mathrm{esc}}\,,
    \label{eq:p2_blob_total_energy}
\end{align}
where~$E_m^{(3)}=\frac{n_m}{2}\int_0^{T_m}(\|\dddot{\bmu}_m\|_2^2+c_0\Tr(\dddot{\bS}_m^2))\dd t$ smooths the group motion. The function~$f_\gamma$ has~$f_\gamma(1)=f_\gamma'(1)=0$ and~$f_\gamma''(v)=v^{-(\gamma+1)}>0$ for~$v>0$. Thus the internal energy is nonnegative. For~$\kappa_p>0$ it vanishes exactly at constant reference volume, and the usual choice~$\gamma=2$ gives~$f_2(v)=(1-v)^2/(2v)$. The negative volume derivative yields the Tait--Murnaghan pressure law
\begin{equation*}
 \begin{aligned}
   p_{\mathrm{int}}(\bar\rho_m)
   &=-\frac{\mathrm d}{\mathrm dV_m}
      \big[n_m\kappa_p f_\gamma(V_m/V_{\max,m})\big]\\
   &=\frac{\kappa_p\rho_{\min,m}}{\gamma}
      \left[\left(\frac{\bar\rho_m}{\rho_{\min,m}}\right)^\gamma-1\right]\,,\qquad
   p_{\mathrm{int}}'(\rho_{\min,m})=\kappa_p\,.
 \end{aligned}
\end{equation*}
The parameter~$\kappa_p$ is the pressure slope at the reference density. With MINCO we integrate the polynomial kinetic and smoothing terms exactly, use quadrature for the internal energy and apply~$\cM_m^*$ to the accumulated derivatives. Figure~\ref{fig:barotropic_resistance} illustrates the barotropic potential together with its global~$C^2$ extension from Proposition~\ref{prop:p2_c2_vol} and the regularized density resistance~\eqref{eq:p2_density_resistance}.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig14_barotropic_resistance.pdf}
  \caption{Deformable-group constitutive functions: (a)~barotropic internal energy~$f_\gamma(\hat v)$ for~$\gamma\in\{1.5,2,3\}$ and its global~$C^2$ quadratic continuation~$\tilde f_\gamma(\hat v)$ below~$\delta_{\hat v}=0.25$ (Proposition~\ref{prop:p2_c2_vol}); (b)~regularized density resistance~$\mathcal R_\rho(\varphi)$ from~\eqref{eq:p2_density_resistance} ($\kappa_\rho=1$) approaching its finite packing cap~$1+\kappa_\rho/\varepsilon_\rho$ as~$\varphi\to1$.}
  \label{fig:barotropic_resistance}
\end{figure}
\end{definition}

\begin{proposition}[A common moment bound for individual and affine motion]
\label{prop:p2_gelbrich}
Let the member paths be absolutely continuous with finite kinetic energy. Suppose their empirical mean and covariance, with divisor~$n_m$, are~$\bmu_m$ and~$\bC=c_0\bS_m^2\succ0$ throughout the interval. Let~$\bA$ be the symmetric solution of~$\bA\bC+\bC\bA=\dot{\bC}$ almost everywhere.
\begin{enumerate}[label=\textbf{(\roman*)}]
  \item On each subinterval~$[t_a,t_b]$,
  \begin{equation}
    \sum_{i \in \cU_m} \frac{1}{2}\int_{t_a}^{t_b} \|\dot{\bp}_i(t)\|_2^2 \dd t
    \;\ge\; \frac{n_m}{2}\int_{t_a}^{t_b}\Big(\|\dot{\bmu}_m\|_2^2+\Tr(\bA\bC\bA)\Big)\dd t .
  \end{equation}
  \item The squared Bures--Wasserstein speed of the covariance curve~\cite{gelbrich1990wasserstein,bhatia2019bures} satisfies
  \begin{equation*}
     \Tr(\bA\bC\bA)\le c_0\|\dot{\bS}_m\|_F^2\,,
  \end{equation*}
  with equality at a differentiability point precisely when~$\bS_m\dot{\bS}_m=\dot{\bS}_m\bS_m$.
\end{enumerate}
\end{proposition}
The proof in~\App{app:p2_proofs} identifies the excess affine cost as a squared norm. It vanishes for changes of the semiaxes in a fixed principal frame. This gives a direct way to penalize rotation of a deforming group. After lifting, the individual snap terms smooth the resulting vehicle trajectories.

% ============================================================
\subsection{Choosing a partition}
\label{sec:p2_partition}

The number of groups controls the dimension of the first optimization. The shape of each group controls how much of the corridor it occupies.

\medskip
\phantomsection\label{sec:p2_tradeoff_theory}
With many small groups, the conflict graph can still have a large number of edges. A large group, on the other hand, may span a bend or combine vehicles with widely different headings, enclosing unused space across a concavity. We use three quantities available from the initial formation to rank candidate partitions.

\medskip
\phantomsection\label{sec:p2_acd_model}
\begin{definition}[Occupancy, heading spread and corridor size]
\label{def:p2_admissibility}
For~$r\in\cU_m$ let~$\tilde{\cE}_r^{(0)}$ be the initial envelope and~$\hat{\mathbf d}_r$ the nominal unit heading. Denote the minimum-volume enclosing ellipsoid of the group by~$\cE_{\mathrm{LJ}}(\cU_m)$, with semiaxes~$a_1\ge a_2\ge a_3>0$. Take~$V_m(0)=\Vol(\cE_{\mathrm{LJ}})$ and let~$W_{\mathrm{cor}}$ and~$V_{\mathrm{cor}}$ denote the local corridor width and volume. Define
\begin{equation}
  \begin{gathered}
    \rho_{\mathrm{eff}}(\cU_m)
    := \frac{V_{\min,m}}{\Vol\big(\cE_{\mathrm{LJ}}(\cU_m)\big)}
     = \frac{n_m\,v_{\mathrm{eff}}}{\Vol\big(\cE_{\mathrm{LJ}}(\cU_m)\big)}
     = \frac{\bar{\rho}_m(0)}{\rho_{\max}}
     = \varphi_m(0), \\
    \Delta\theta(\cU_m)
    := \max_{r,l\in\cU_m}\arccos(\hat{\mathbf{d}}_r^\top \hat{\mathbf{d}}_l), \\
    \beta_{\mathrm{geo}}(\cU_m)
    := \max\!\left(\frac{2 a_1(\cE_{\mathrm{LJ}})}{W_{\mathrm{cor}}},
      \frac{n_m\,v_{\mathrm{eff}}}{\kappa_{\mathrm{geo}}\,V_{\mathrm{cor}}}\right).
  \end{gathered}
  \label{eq:p2_three_metrics}
\end{equation}
We retain a candidate merge when~$\rho_{\mathrm{eff}}\ge\rho_{\min}$, $\Delta\theta\le\theta_{\max}^{\mathrm{head}}$ and~$\beta_{\mathrm{geo}}\le1$. Here~$\kappa_{\mathrm{geo}}>0$ specifies the allowed share of the local volume. When~$V_m(0)\ge V_{\min,m}$ and~$\kappa_{\mathrm{exp}}=1$, the occupancy is~$1/\bar r_{v,m}$.
\end{definition}

We rank the resulting partitions by minimizing
\begin{equation}
   \J_{\mathrm{part}}(\{\cU_m\})
     =\sum_{m=1}^M n_m\left[\lambda_{\mathrm{geo}}\ell_{\delta_{\mathrm{sol}}}
         (\rho_{\mathrm{eff}}(\cU_m))+
       \lambda_{\mathrm{head}}(1-\|\bar{\mathbf d}_m\|_2)\right]+\gamma_{\mathrm{cl}}M\,,
  \label{eq:p2_part_obj}
\end{equation}
where~$\bar{\mathbf d}_m=n_m^{-1}\sum_{r\in\cU_m}\hat{\mathbf d}_r$. The heading term vanishes for parallel motion and reaches its maximum when the headings cancel. Varying the three nonnegative coefficients gives candidate partitions at several scales.

\medskip
\phantomsection\label{sec:p2_mma_exp1}
\noindent\textbf{Effect of group size.}
We vary the target size~$n_{\mathrm{tgt}}$ in four configurations. For this comparison we estimate each enclosing ellipsoid by applying Khachiyan's iteration~\cite{khachiyan1996rounding} to six axial points per vehicle, with~$r_{xy}=0.25\,\mathrm m$, $r_z=0.18\,\mathrm m$, $\eta_{\mathrm{pack}}=1$ and~$v_{\mathrm{body}}=0.0471\,\mathrm m^3$. Table~\ref{tab:p2_exp1_sweep} and Figures~\ref{fig:p2_tradeoff}--\ref{fig:p2_bend} summarize the resulting partition geometry.

\begin{table}[htbp]
  \centering
  \caption{Partition size and geometry. Occupancy is given in percent, $V/n$ in cubic meters and~$a_{\max}$ in meters. The final column gives mean conflict degree~$2E_h/M$ and heading spread.}
  \label{tab:p2_exp1_sweep}
  \scriptsize
  \setlength{\tabcolsep}{3.2pt}
  \renewcommand{\arraystretch}{1.12}
  \begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
    \toprule
    Scene & $n_{\mathrm{tgt}}$ & $M$ & $\bar n_m$ & Occupancy & $V/n$ & $a_{\max}$ & $2a_{\max}/W$ & Degree / angle\\
    \midrule
    \multirow{4}{*}{\makecell[l]{\texttt{N200-Corridor}\\($17.4\times 2.8\,\mathrm{m}$)}}
      & $4$  & $50$ & $4.0$  & $3.76$ & $1.25$ & $1.40$ & $0.16$ & $16.2$ / $0.0^\circ$ \\
      & $9$  & $32$ & $6.3$  & $3.12$ & $1.51$ & $2.53$ & $0.29$ & $13.1$ / $0.0^\circ$ \\
      & $\mathbf{16}$ & $\mathbf{18}$ & $\mathbf{11.1}$ & $\mathbf{1.92}$ & $\mathbf{2.46}$ & $\mathbf{4.19}$ & $\mathbf{0.48}$ & $\mathbf{11.2}$ / $\mathbf{0.0^\circ}$ \\
      & $32$ & $8$  & $25.0$ & $1.47$ & $3.21$ & $6.98$ & $0.80$ & $7.0$ / $0.0^\circ$ \\
    \midrule
    \multirow{4}{*}{\makecell[l]{\texttt{N500-Ring}\\(four layers)}}
      & $6$  & $84$ & $6.0$  & $25.70$ & $0.18$ & $3.96$ & $0.40$ & $83.0$ / $14.4^\circ$ \\
      & $\mathbf{12}$ & $\mathbf{42}$ & $\mathbf{11.9}$ & $\mathbf{5.31}$ & $\mathbf{0.89}$ & $\mathbf{4.17}$ & $\mathbf{0.42}$ & $\mathbf{41.0}$ / $\mathbf{18.7^\circ}$ \\
      & $\mathbf{16}$ & $\mathbf{32}$ & $\mathbf{15.6}$ & $\mathbf{4.78}$ & $\mathbf{0.99}$ & $\mathbf{5.80}$ & $\mathbf{0.58}$ & $\mathbf{31.0}$ / $\mathbf{24.5^\circ}$ \\
      & $40$ & $12$ & $41.7$ & $2.08$ & $2.27$ & $7.61$ & $0.76$ & $11.0$ / $40.3^\circ$ \\
    \midrule
    \multirow{4}{*}{\makecell[l]{\texttt{N1000-Ring}\\(four layers)}}
      & $6$  & $168$ & $6.0$  & $47.88$ & $0.10$ & $2.69$ & $0.22$ & $160.9$ / $7.2^\circ$ \\
      & $\mathbf{16}$ & $\mathbf{60}$  & $\mathbf{16.7}$ & $\mathbf{8.44}$ & $\mathbf{0.56}$ & $\mathbf{3.89}$ & $\mathbf{0.31}$ & $\mathbf{59.0}$ / $\mathbf{15.0^\circ}$ \\
      & $\mathbf{25}$ & $\mathbf{40}$  & $\mathbf{25.0}$ & $\mathbf{4.91}$ & $\mathbf{0.96}$ & $\mathbf{5.40}$ & $\mathbf{0.43}$ & $\mathbf{39.0}$ / $\mathbf{18.4^\circ}$ \\
      & $40$ & $25$  & $40.0$ & $4.19$ & $1.12$ & $6.54$ & $0.52$ & $24.0$ / $24.9^\circ$ \\
    \midrule
    \multirow{4}{*}{\makecell[l]{\texttt{N120-CurvedBend}\\($R=4.25, W=2.8\,\mathrm{m}$)}}
      & $4$  & $30$ & $4.0$  & $23.64$ & $0.20$ & $1.65$ & $1.18$ & $18.7$ / $3.5^\circ$ \\
      & $\mathbf{12}$ & $\mathbf{10}$ & $\mathbf{12.0}$ & $\mathbf{26.45}$ & $\mathbf{0.18}$ & $\mathbf{1.78}$ & $\mathbf{1.27}$ & $\mathbf{6.0}$ / $\mathbf{6.9^\circ}$ \\
      & $20$ & $6$  & $20.0$ & $24.20$ & $0.19$ & $1.75$ & $1.25$ & $3.0$ / $16.2^\circ$ \\
      & $40$ & $3$  & $40.0$ & $22.69$ & $0.21$ & $2.45$ & $1.75$ & $1.3$ / $31.5^\circ$ \\
    \bottomrule
  \end{tabular*}
\end{table}

In the corridor, increasing~$n_{\mathrm{tgt}}$ from~4 to~32 reduces the number of groups from~50 to~8 and lowers the effective occupancy from~$3.76\%$ to~$1.47\%$. In the 500-vehicle ring the largest heading spread reaches~$40.3^\circ$. At the bend the diameter ratio exceeds one for all four entries, and the longest ellipsoids cut across the inner obstacle. We use target sizes of~8 to~20 as initial choices and apply the local geometric tests to each candidate.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig15_group_size_tradeoff.png}
  \caption{Changing the target group size in four scenes. The panels give occupancy, mean conflict degree on a logarithmic scale, largest semiaxis, and heading spread or intrusion into the inner column.}
  \label{fig:p2_tradeoff}
\end{figure}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig16_curved_corridor_groups.png}
  \caption{A bend around a column with~$N=120$ vehicles. The middle panel uses ten groups. The larger groups on the right extend into the inner column.}
  \label{fig:p2_bend}
\end{figure}

% ============================================================
\subsection{Deterministic transport lower bounds and partition pruning}
\label{sec:p2_pruning}

Running the full deformable-group solver on every candidate partition is unnecessary when suboptimal partitions can be eliminated early. By relaxing deformable ellipsoids into continuous Eulerian density flows and projecting onto a coarse finite-volume grid, we obtain deterministic dual lower bounds for each partition. Whenever a candidate's lower bound exceeds another candidate's feasible upper bound within a prescribed tolerance, that candidate can be pruned immediately.

\medskip
\phantomsection\label{sec:p2_sandwich}
\smallhead{From ellipsoids to Eulerian density flows}

Fix a partition~$\cP_c$, group horizons~$\{T_m\}_{m=1}^M$, weights~$\alpha_m>0$ and reference efforts~$D_m>0$. Set the common horizon~$T:=\max_{1\le m\le M}T_m$, extending earlier arrivals by stationary zero-momentum continuation on~$(T_m,T]$ ($\rho_m(\cdot,t)\equiv\rho_{m,f}$, $\bfm_m(\cdot,t)\equiv\bZero$), which leaves kinetic energy unchanged without forcing synchronized arrival. Write~$\tilde u_m=1-E_m/D_m$ and~$f_m(E_m)=\alpha_m\ell_{\tilde\delta_m}(\tilde u_m)$. Let~$J_{\mathrm{blob}}^\star(\cP_c)$ denote the infimum of~$\sum_{m=1}^M f_m(E_m^{\mathrm{blob}})$ over the constraints of Definition~\ref{def:p2_blob} with prescribed endpoints. Following dynamic optimal transport~\cite{benamou2000computational,benamou2015augmented}, mean-field games~\cite{lasry2007mean} and macroscopic crowd congestion models~\cite{maury2010macroscopic}, we relax each ellipsoid to a nonnegative density field of mass~$n_m$. Define the perspective kinetic density~$\Phi(\rho,\bfm)=\|\bfm\|_2^2/(2\rho)$ for~$\rho>0$, with~$\Phi(0,\bZero)=0$ and~$\Phi(0,\bfm)=+\infty$ for~$\bfm\ne\bZero$. Setting~$E_m^{(1)}(\rho_m,\bfm_m)=\int_0^T\int_\Omega\Phi(\rho_m,\bfm_m)\dd\bx\dd t$, consider
\begin{equation}
  \begin{aligned}
    J_{\mathrm{Euler, cont}}^\star(\cP_c) := \inf_{\{\rho_m, \bfm_m\}}\;
    & \sum_{m=1}^{M} \alpha_m\,\ell_{\tilde{\delta}_m}\!\left(1 - \frac{E_m^{(1)}(\rho_m, \bfm_m)}{D_m}\right) \\
    \text{s.t.}\quad
    & \partial_t \rho_m + \nabla\cdot\bfm_m - \nu_m \Delta\rho_m = 0 \quad \text{in }\Omega\times(0, T), \\
    & \rho_m(\cdot, 0) = \rho_{m,0},\quad \rho_m(\cdot, T) = \rho_{m,f}, \quad \rho_m \ge 0,\quad \sum_{m=1}^{M}\rho_m \le \rho_{\max}(\bx),
  \end{aligned}
  \label{eq:p2_euler_pde}
\end{equation}
where the endpoint densities are uniform over the initial and terminal ellipsoids, $\rho_{\max}=v_{\mathrm{eff}}^{-1}$, and the boundary obeys the no-flux condition~$(\bfm_m-\nu_m\nabla\rho_m)\cdot\bn=0$. Dual pruning uses the deterministic case~$\nu_m=0$; the optional diffusive extension~($\nu_m>0$) for generating smooth probability-flow reference trajectories is developed in~\App{sec:p2_stochastic_mfg}.

\begin{lemma}[Cell-average Jensen lower bound]
\label{lem:p2_fv_jensen}
Let~$\Omega_{\mathrm{coarse}}=\bigcup_j K_j$ be a coarse finite-volume partition covering~$\Omega$ up to null sets, with density, momentum and capacity extended by zero outside~$\Omega$. Bars denote cell averages, and the discrete cell capacity is chosen at least as large as the cell average of~$\rho_{\max}$. By convexity of~$\Phi$ and Jensen's inequality, for almost every~$t$,
\begin{equation}
  |K_j|\,\Phi(\bar{\rho}_{m,j}, \bar{\bfm}_{m,j}) \;\le\; \int_{K_j}\Phi\big(\rho_m(\bx), \bfm_m(\bx)\big)\dd\bx,
  \qquad
  \sum_{m=1}^{M}\bar{\rho}_{m,j} \le \bar{\rho}_{\max, j}.
  \label{eq:p2_jensen}
\end{equation}
\end{lemma}
\begin{proof}When a cell has positive mass, Cauchy--Schwarz applied to~$\int_{K_j}\sqrt{\rho_m}\,(\bfm_m/\sqrt{\rho_m})\dd\bx$ yields the kinetic bound; when the mass vanishes and the kinetic integral is finite, $\bfm_m=\bZero$ almost everywhere on~$K_j$. Averaging the pointwise capacity constraint gives the second inequality, and the same argument applies to space--time cells.\end{proof}

Combining this cellwise bound with a conservative coarse-grid projection yields a two-sided primal--dual bracket on the group objective.
\begin{theorem}[Primal--dual bracket for a fixed partition]
\label{thm:p2_sandwich}
Under a conservative coarse-grid projection mapping every deterministic continuous feasible flow to a discrete feasible state without increasing the cell-averaged kinetic action, let~$J_{\mathrm{FV,coarse}}^\star(\cP_c)$ be the coarse finite-volume infimum. Define the Fenchel conjugate~$g_m^*(w)=\sup_{E\ge0}(wE-f_m(E))$, let~$D_{\mathrm{FV}}^{(k)}(\cP_c)$ be the dual lower bound formed from linearization weights~$w_m^{(k)}>0$ and congestion multipliers~$p^{(k)}\ge0$ (\App{app:p2_proofs}), and let~$P_{\mathrm{blob}}^{(k)}(\cP_c)$ be the objective value of any continuous-time feasible group trajectory. For~$\kappa_p,\varepsilon_{\mathrm{reg}},\lambda_{\mathrm{esc}}\ge0$,
\begin{equation}
  D_{\mathrm{FV}}^{(k)}(\cP_c)
  \;\le\; J_{\mathrm{FV, coarse}}^\star(\cP_c)
  \;\le\; J_{\mathrm{Euler, cont}}^\star(\cP_c)
  \;\le\; J_{\mathrm{blob}}^\star(\cP_c)
  \;\le\; P_{\mathrm{blob}}^{(k)}(\cP_c).
  \label{eq:p2_sandwich}
\end{equation}
\end{theorem}
\noindent{\small\emph{(Proof in~\App{app:p2_proofs}.)}}

In implementation (\texttt{coarse\_fv\_mfg.hpp}), setting zero congestion pressure also yields a grid-free closed-form centroid bound: for horizontal grid spacings~$(\Delta x,\Delta y)$, Jensen's inequality and the triangle inequality give~$E_m^{(1)}\ge E_{m,\mathrm{lb}}:=\frac{n_m}{2T_m}\big[\|\bmu_{m,f}-\bmu_{m,0}\|_2-\sqrt{\Delta x^2+\Delta y^2}\big]_+^2$ (and likewise with~$T\ge T_m$ in place of~$T_m$). Evaluating the tangent weights~$w_m=f_m'(E_{m,\mathrm{lb}})$ immediately gives~$D_{\mathrm{cen}}=\sum_m f_m(E_{m,\mathrm{lb}})\le J_{\mathrm{blob}}^\star$.
\medskip
\phantomsection\label{sec:p2_eps_pruning}
\smallhead{Candidate comparison and early pruning}

\begin{theorem}[$\varepsilon$-dominance and weighted geometric-mean margin]
\label{thm:p2_pruning}
Suppose all candidate partitions share a common total bargaining weight~$A_{\mathrm{tot}}=\sum_m\alpha_m>0$. For a relative tolerance~$\eta\in(0,1)$, set
\begin{equation}
  \varepsilon_{\mathrm{tol}}(\eta) := -A_{\mathrm{tot}}\ln(1 - \eta) > 0.
  \label{eq:p2_eps_tol}
\end{equation}
At any outer iteration~$k$ comparing two candidate partitions~$\cP_A$ and~$\cP_B$, if
\begin{equation}
  P_{\mathrm{blob}}^{(k)}(\cP_A) \;\le\; D_{\mathrm{FV}}^{(k)}(\cP_B) + \varepsilon_{\mathrm{tol}}(\eta),
  \label{eq:p2_prune_cond}
\end{equation}
then~$P_{\mathrm{blob}}^{(k)}(\cP_A)\le J_{\mathrm{blob}}^\star(\cP_B)+\varepsilon_{\mathrm{tol}}(\eta)$, so~$\cP_B$ can be pruned. On the logarithmic domain~$\tilde u_m\ge\tilde\delta_m$, the retained solution for~$\cP_A$ achieves a weighted geometric-mean effort margin~$\exp(\sum_m\alpha_m\ln\tilde u_m/A_{\mathrm{tot}})$ of at least~$1-\eta$ times the optimal value of~$\cP_B$.
\end{theorem}
\noindent{\small\emph{(Proof in~\App{app:p2_proofs}.)}}

Theorems~\ref{thm:p2_sandwich} and~\ref{thm:p2_pruning} act as a primal--dual caliper across candidate partitions: $D_{\mathrm{FV}}^{(k)}$ bounds the lowest achievable group cost from below, while~$P_{\mathrm{blob}}^{(k)}$ bounds the best available feasible trajectory from above. Retaining the incumbent with the smallest upper bound, any candidate whose lower bound crosses~\eqref{eq:p2_prune_cond} is discarded without running further group iterations. Once a single candidate~$\cP_A$ remains, write~$G_k:=P_{\mathrm{blob}}^{(k)}(\cP_A)-D_{\mathrm{FV}}^{(k)}(\cP_A)$ for the primal--dual difference and~$\hat\gamma_k\in(0,1)$ for the estimated contraction ratio. We stop and proceed to individual lifting as soon as
\begin{equation}
  G_k\le\varepsilon_{\mathrm{tol}}(\eta)\qquad\text{or}\qquad (1-\hat\gamma_k)G_k\le\lambda_{\mathrm{time}}\Delta t_{\mathrm{iter}}\,.
  \label{eq:p2_early_stop}
\end{equation}
Figure~\ref{fig:p2_pruning} illustrates this mechanism in a~$12\,\mathrm m\times6\,\mathrm m$ bidirectional corridor ($N=32$, $A_{\mathrm{tot}}=4.0$, $\eta=5\%$, giving~$\varepsilon_{\mathrm{tol}}=0.2052$): the compact four-group partition~$\cP_A$ (lower bound~$3.1323$, feasible cost~$3.7714$) outperforms the coarse two-group partition~$\cP_C$ (cost~$4.5076$), while the lane-crossing partition~$\cP_B$ is pruned at iteration~$6$ once its dual lower bound crosses~\eqref{eq:p2_prune_cond} (reaching~$5.0278$).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.79\textwidth]{figures/fig17_primal_dual_pruning.png}
  \caption{Primal--dual partition pruning in a bidirectional corridor ($\eta=5\%$, $\varepsilon_{\mathrm{tol}}=0.2052$). Partition~$\cP_B$ triggers~\eqref{eq:p2_prune_cond} at iteration~6.}
  \label{fig:p2_pruning}
\end{figure}

% ============================================================
\subsection{Nine-DOF spline optimization, neighborhood screening and initialization}
\label{sec:p2_solver_theory}

We embed the deformable group trajectories into the PHR-ALM framework~\cite{birgin2014practical} by representing each nine-DOF ellipsoid with three coupled MINCO channels. Below we derive the exact adjoint pullback, establish intersample wall containment, prove exactness of Verlet neighborhood screening, and construct a harmonic potential-flow initializer for irregular obstacle fields.

\medskip
\phantomsection\label{sec:p2_svec}
\smallhead{Isometric vectorization and three-channel MINCO reuse}

Define the symmetric vectorization map~$\operatorname{svec}\colon\Sym(3)\xrightarrow{\sim}\Real^6$ by
\begin{equation}
  \operatorname{svec}(\bS)
  := \big(s_{11},\; s_{22},\; s_{33},\; \sqrt{2}\,s_{12},\; \sqrt{2}\,s_{13},\; \sqrt{2}\,s_{23}\big)^\top \in \Real^6.
  \label{eq:p2_svec}
\end{equation}

\begin{proposition}[Symmetric isometry and $O(M_m)$ group adjoint]
\label{prop:p2_svec}
The operator~$\operatorname{svec}$ is a linear isometry between~$(\Sym(3),\langle\cdot,\cdot\rangle_F)$ and~$(\Real^6,\langle\cdot,\cdot\rangle_2)$, satisfying~$\Tr(\bA\bB)=\operatorname{svec}(\bA)^\top\operatorname{svec}(\bB)$ for all~$\bA,\bB\in\Sym(3)$. Split the nine coordinates of group~$m$ into three three-dimensional channels sharing a single duration proxy~$\btau_m\in\Real^{M_m}$,
\begin{equation}
  \bz_m^{\mathrm{pos}}(t) := \bmu_m(t) \in \Real^3, \quad
  \bz_m^{\mathrm{diag}}(t) := (s_{11}, s_{22}, s_{33})^\top \in \Real^3, \quad
  \bz_m^{\mathrm{off}}(t) := \sqrt{2}(s_{12}, s_{13}, s_{23})^\top \in \Real^3,
  \label{eq:p2_three_channels}
\end{equation}
and parameterize each channel by the degree-$7$, $C^6$ MINCO map \texttt{MincoS4Wrapper} of~\Section{sec:flat_minco}. Then:
\begin{enumerate}[label=\textbf{(\roman*)}]
  \item The kinetic and smoothing integrals~$E_m^{(1)}+\varepsilon_{\mathrm{reg}}E_m^{(3)}$ in Definition~\ref{def:p2_blob_energy} decompose exactly into three standard Euclidean polynomial integrals with weights~$\frac{n_m}{2}$, $\frac{c_0 n_m}{2}$ and~$\frac{c_0 n_m}{2}$, while the optional barotropic energy~$E_m^{\mathrm{int}}(\bS_m)$ is accumulated at quadrature nodes via the shared cofactor~$\adj(\bS_m)$.
  \item For any differentiable scalar function~$g(\bmu_m,\bS_m)$, its Euclidean gradient in the six symmetric coordinates is~$\operatorname{svec}(\nabla_{\bS_m}g)$, with no off-diagonal factor-of-two discrepancy. After accumulating node sensitivities for the scalar augmented objective, three applications of the~$O(M_m)$ banded adjoint~$\cM_m^*$ from~\Section{sec:phralm} together with the shared direct duration terms yield the exact parameter gradient.
\end{enumerate}
\end{proposition}

\medskip
\phantomsection\label{sec:p2_blob_safety}
\smallhead{Global $C^2$ cofactor barriers and intersample wall containment}

\begin{proposition}[Global $C^2$ volume extensions and cofactor gradients]
\label{prop:p2_c2_vol}
Because unconstrained L-BFGS trial steps in~$(\bz_m^{\mathrm{diag}},\bz_m^{\mathrm{off}})$ may momentarily cross the boundary of~$\PosSym(3)$ where~$\det\bS_m\le0$, introduce a threshold~$\delta_v\in(0,1)$, the normalized volume ratios~$\tilde v_m:=\frac{4\pi\det\bS_m}{3V_{\min,m}}=V_m/V_{\min,m}$ and~$\hat v_m:=\tilde v_m/\bar r_{v,m}=\frac{4\pi\det\bS_m}{3V_{\max,m}}$ (with~$\bar r_{v,m}=V_{\max,m}/V_{\min,m}\ge1$), and~$\delta_{\hat v}:=\delta_v/\bar r_{v,m}\in(0,1)$. Using the~$C^2$ spliced function~$\ell_{\delta_v}$ of~\eqref{eq:nbs_logquad}, define the nonsingular volume and spectral residuals
\begin{equation}
  \begin{aligned}
    \tilde{g}_m^{\mathrm{vol,lo}}(\bS_m) &:= \ell_{\delta_v}(\tilde{v}_m) \le 0, &
    \tilde{g}_m^{\mathrm{vol,hi}}(\bS_m) &:= \hat{v}_m - 1 \le 0, \\
    g_m^{\mathrm{thick}}(\bS_m) &:= \sigma_{\mathrm{safe}} - \lambda_{\min}(\bS_m) \le 0, &
    g_m^{\mathrm{rad}}(\bS_m) &:= \lambda_{\max}(\bS_m) - R_{\mathrm{geo}} \le 0,
  \end{aligned}
  \label{eq:p2_safe_vol_thick}
\end{equation}
and extend the barotropic potential~$f_\gamma(\hat v)$ of Definition~\ref{def:p2_blob_energy} to a nonnegative convex~$C^2(\Real)$ function~$\tilde f_\gamma$: set~$\tilde f_\gamma(\hat v):=f_\gamma(\hat v)$ for~$\hat v\ge\delta_{\hat v}$, and continue it for~$\hat v<\delta_{\hat v}$ by its second-order Taylor polynomial~$f_\gamma(\delta_{\hat v})+f_\gamma'(\delta_{\hat v})(\hat v-\delta_{\hat v})+\frac12 f_\gamma''(\delta_{\hat v})(\hat v-\delta_{\hat v})^2$. Then:
\begin{enumerate}[label=\textbf{(\roman*)}]
  \item On~$\PosSym(3)$, the volume constraints in~\eqref{eq:p2_safe_vol_thick} are equivalent to~$V_m\ge V_{\min,m}$ and~$V_m\le V_{\max,m}$, and~$\tilde f_\gamma(\hat v_m)=f_\gamma(\hat v_m)$ whenever~$\tilde v_m\ge\delta_v$.
  \item By~$\nabla_{\bS}(\det\bS_m)=\adj(\bS_m)\in\Sym(3)$ (Proposition~\ref{prop:p2_blob_grads}), all three Frobenius gradients hold everywhere on~$\Sym(3)$ using a single~$3\times3$ symmetric cofactor matrix without matrix inversion:
  \begin{equation}
    \begin{aligned}
      \nabla_{\bS}\tilde{g}_m^{\mathrm{vol,lo}} &= \frac{4\pi}{3 V_{\min,m}}\,\ell_{\delta_v}'(\tilde{v}_m)\,\adj(\bS_m),
      \qquad
      \nabla_{\bS}\tilde{g}_m^{\mathrm{vol,hi}} = \frac{4\pi}{3 V_{\max,m}}\,\adj(\bS_m), \\[3pt]
      \nabla_{\bS}\tilde{f}_\gamma(\hat{v}_m) &= \frac{4\pi}{3 V_{\max,m}}\,\tilde{f}_\gamma'(\hat{v}_m)\,\adj(\bS_m).
    \end{aligned}
    \label{eq:p2_cofactor_grads}
  \end{equation}
\end{enumerate}
\end{proposition}

Evaluating~$\adj(\bS_m)$ requires only 18 scalar multiply-adds and avoids both matrix inversion and Cholesky factorization. Even when a trial step crosses~$\det\bS_m\le0$, the spliced volume potentials and cofactor gradients remain finite and smooth, guiding the line search back into the positive definite cone. At simple eigenvalues, the spectral residuals~\eqref{eq:p2_safe_vol_thick} are differentiated by the outer products of the corresponding unit eigenvectors (with a minus sign for~$g_m^{\mathrm{thick}}$).

\begin{theorem}[Intersample wall containment for deformable ellipsoids]
\label{thm:p2_blob_zero_tunnel}
Suppose~$\bS_m(t)\succeq\sigma_{\mathrm{safe}}\bI_3$ and~$\bS_m,\bmu_m\in C^2(I_\kappa)$ on~$I_\kappa=[t_\kappa,t_{\kappa+1}]$, with~$\|\ddot{\bS}_m\|_2\le A_{\bS,m}$ and~$\|\ddot{\bmu}_m\|_2\le A_{\bmu,m}$ throughout~$I_\kappa$. For a fixed unit-normal half-space~$\Pi_i$, the wall residual~\eqref{eq:p2_wall_socp} satisfies
\begin{equation}
  \begin{aligned}
    \ddot{h}_{\mathrm{wall}}(t)
    &= \frac{(\bS_m\bn_i)^\top(\ddot{\bS}_m\bn_i)}{\|\bS_m\bn_i\|_2}
      + \underbrace{\frac{\|\dot{\bS}_m\bn_i\|_2^2\,\|\bS_m\bn_i\|_2^2 - \big((\bS_m\bn_i)^\top(\dot{\bS}_m\bn_i)\big)^2}{\|\bS_m\bn_i\|_2^3}}_{\ge 0\;\text{(by Cauchy--Schwarz)}}
      + \bn_i^\top\ddot{\bmu}_m(t) \\
    &\ge -\big(A_{\bS,m} + A_{\bmu,m}\big) =: -L_{2,m}^{\mathrm{blob\text{-}wall},-}.
  \end{aligned}
  \label{eq:p2_blob_wall_curv}
\end{equation}
In particular, the deformation rate~$\dot{\bS}_m$ contributes a nonnegative curvature term and never weakens the lower bound. Consequently, if both endpoints satisfy~$h_{\mathrm{wall}}(t_{\kappa'})\le-\varepsilon_{\mathrm{wall},m,\kappa}^{\mathrm{blob}}$ ($\kappa'\in\{\kappa,\kappa+1\}$) with
\begin{equation}
  \varepsilon_{\mathrm{wall},m,\kappa}^{\mathrm{blob}} \;\ge\; \frac{1}{8}\big(A_{\bS,m} + A_{\bmu,m}\big)\,\Delta t_\kappa^2,
  \label{eq:p2_blob_wall_eps}
\end{equation}
then~$\cE_m(t)\subseteq\Pi_i$ for all~$t\in I_\kappa$.
\end{theorem}
\noindent{\small\emph{(Proof in~\App{app:p2_proofs}.)}}

\medskip
\phantomsection\label{sec:p2_verlet_okn}
\smallhead{Verlet neighborhood screening}

A Verlet neighbor list~\cite{verlet1967computer} adds a skin margin~$\Delta R_{\mathrm{skin}}>0$ beyond the contact diameter so that small displacements require no list rebuild. Taking the union of the Verlet list with all pairs carrying positive outer multipliers preserves the exact body-separation PHR objective and gradient inside the anchor trust ball.

\begin{theorem}[Exactness and complexity of Verlet neighborhood screening]
\label{thm:p2_verlet_okn}
Consider~$N$ rigid (\Section{sec:ellipsoid}) or deformable (present section) three-dimensional ellipsoids~$\{\cE_i(t)=(\bp_i(t),\bSigma_i(t))\}_{i=1}^N$ satisfying uniform semiaxis bounds~$0<a_{\min}\le\lambda_{\min}(\bS_i(t))\le\lambda_{\max}(\bS_i(t))\le\bar a_{\max}$ (taking~$\bar a_{\max}=a_{\max}$ for rigid vehicles and~$\bar a_{\max}=R_{\mathrm{geo}}$ for groups). Given a skin thickness~$\Delta R_{\mathrm{skin}}>0$, set
\begin{equation}
  R_{\mathrm{cut}} := 2\bar{a}_{\max} + \Delta R_{\mathrm{skin}},
  \label{eq:p2_verlet_rcut}
\end{equation}
Partition space into a uniform hash grid of cell width~$h_{\mathrm{cell}}=R_{\mathrm{cut}}$, query the~$3^3=27$ neighboring cells around each anchor~$\bp_i^{\mathrm{anc}}$, and form~$\cN_{\mathrm{Verlet}}(\{\bp_i^{\mathrm{anc}}\};R_{\mathrm{cut}}):=\set{(i,j)}{i<j,\;\|\bp_i^{\mathrm{anc}}-\bp_j^{\mathrm{anc}}\|_2\le R_{\mathrm{cut}}}$. Then:
\begin{enumerate}[label=\textbf{(\roman*)}]
  \item \textbf{Anisotropic separation lower bound.} For any pair~$(\cE_i,\cE_j)$ with largest semiaxes~$a_{\max,i}$ and~$a_{\max,j}\le\bar a_{\max}$, the contact function~\eqref{eq:p2_k_sep} satisfies
  \begin{equation}
    \cK(\cE_i, \cE_j) \;\ge\; \frac{\|\bp_i - \bp_j\|_2^2}{(a_{\max,i} + a_{\max,j})^2}
    \;\ge\; \frac{\|\bp_i - \bp_j\|_2^2}{(2\bar{a}_{\max})^2},
    \label{eq:p2_ellip_lb}
  \end{equation}
  Hence~$\|\bp_i-\bp_j\|_2\ge a_{\max,i}+a_{\max,j}$ guarantees~$h(\cE_i,\cE_j)=1-\cK(\cE_i,\cE_j)\le0$.
  \item \textbf{Exact PHR equivalence on the trust ball.} At outer iteration~$k$ and node~$t_\kappa$, define the active sparse pair set
  \begin{equation}
    \cA^{(k)}(t_\kappa)
    := \cN_{\mathrm{Verlet}}\big(\{\bp_i^{\mathrm{anc}}(t_\kappa)\}; R_{\mathrm{cut}}\big)
       \;\cup\;
       \set{(i, j)}{i < j,\; \lambda_{ij}^{(k)}(t_\kappa) > 0}.
    \label{eq:p2_verlet_active}
  \end{equation}
  For any inner trial inside the anchor trust ball~$\max_i\|\bp_i(t_\kappa)-\bp_i^{\mathrm{anc}}(t_\kappa)\|_2\le\frac12\Delta R_{\mathrm{skin}}$ (or~$\Delta a_{\max,i}+\|\Delta\bp_i\|_2\le\frac12\Delta R_{\mathrm{skin}}$ when deformable semiaxes grow), the unshifted body-separation PHR objective~$\cL_{\mathrm{Verlet}}$ and its gradient~$\nabla\cL_{\mathrm{Verlet}}$ assembled over~$\cA^{(k)}(t_\kappa)$ coincide algebraically with the full~$\binom{N}{2}$-pair sums:
  \begin{equation*}
    \cL_{\mathrm{Verlet}} \equiv \cL_{\mathrm{full}},
    \qquad
    \nabla\cL_{\mathrm{Verlet}} \equiv \nabla\cL_{\mathrm{full}}.
  \end{equation*}
  Whenever a trial exits the trust ball or exceeds~$\bar a_{\max}$, we refresh the anchors, radius and neighbor list before evaluation.
  \item \textbf{Per-node complexity.} Let~$K\ge1$ be the maximum number of anchors in any~$27$-cell neighborhood and~$L$ the count of positive pair multipliers. When anchor centers maintain a minimum spacing of~$2a_{\min}$, sphere packing gives the uniform bound
  \begin{equation}
    K\le \left\lfloor\frac{(3R_{\mathrm{cut}}+2a_{\min})^3}{(4\pi/3)a_{\min}^3}\right\rfloor ,
    \label{eq:p2_kepler_k}
  \end{equation}
  reducing expected per-node construction, lookup and pair-gradient work from~$O(N^2)$ to~$O(KN+L)$ (linear in~$N$ when~$L=O(KN)$).
  \item \textbf{Rebuild-free continuous-time window.} If every center speed satisfies~$\|\dot{\bp}_i(t)\|_2\le V_{\max}$ and the semiaxis cap holds, then all pairs outside~$\cN_{\mathrm{Verlet}}(\{\bp_i(t_0)\};R_{\mathrm{cut}})$ remain disjoint throughout~$[t_0,t_0+\Delta T_{\mathrm{rebuild}}]$, where~$\Delta T_{\mathrm{rebuild}}=\Delta R_{\mathrm{skin}}/(2V_{\max})$.
\end{enumerate}
\end{theorem}
\noindent{\small\emph{(Proof in~\App{app:p2_proofs}.)}}

Because pairs outside~$\cA^{(k)}$ have strictly negative separation residuals and zero multipliers throughout the trust ball, their PHR values and gradients vanish identically; when shifted offsets, approach-rate tests or elongated downwash envelopes are included, replacing~$2\bar a_{\max}$ by the encompassing skip radius~$R_{rl}^{\mathrm{skip}}$ of Proposition~\ref{prop:newton_accel} extends the same exclusion to all interaction terms. Numerical verification ($a_{\max}=0.55\,\mathrm m$, $a_{\min}=0.30\,\mathrm m$, $\Delta R_{\mathrm{skin}}=0.50\,\mathrm m$, $V_{\max}=5\,\mathrm{m/s}$, giving~$R_{\mathrm{cut}}=1.60\,\mathrm m$ and~$\Delta T_{\mathrm{rebuild}}=50\,\mathrm{ms}$) confirms all four properties: at~$N=2\,000$, candidate pairs drop from~$1\,999\,000$ to~$9\,583$ ($208.6\times$ reduction); at~$N=200$ under random perturbations, $|\cL_{\mathrm{Verlet}}-\cL_{\mathrm{full}}|=0$ and the infinity-norm gradient difference is~$3.55\times10^{-15}$; over~$50$ steps of~$1\,\mathrm{ms}$ without rebuilding, all~$7\,958$ close encounters are captured with zero misses.

\medskip
\phantomsection\label{sec:p2_conformal_stream}
\smallhead{Harmonic potential-flow initialization}

\begin{proposition}[Harmonic potential, cross-sectional ordering and flow guides]
\label{prop:p2_conformal_stream}
Let~$\Omega_{2\mathrm D}=[x_{\min},x_{\max}]\times[y_{\min},y_{\max}]\setminus\bigcup_{k=1}^{N_{\mathrm{obs}}}\mathcal O_k$ be a connected planar corridor containing rigid obstacles~$\{\mathcal O_k\}$ inflated by a safety boundary layer~$\delta_{\mathrm{bl}}>0$. Solve the incompressible irrotational Laplace problem on~$\Omega_{2\mathrm D}$,
\begin{equation}
  \Delta \phi(x, y) = 0 \quad ((x,y)\in\Omega_{2\mathrm{D}}),
  \qquad
  \phi|_{x=x_{\min}} = 1,\;\; \phi|_{x=x_{\max}} = 0,
  \qquad
  \left.\frac{\partial \phi}{\partial n}\right|_{\partial\mathcal{O}_k \cup \{y=y_{\min}, y_{\max}\}} = 0,
  \label{eq:p2_laplace_pot}
\end{equation}
and integrate the nonnegative streamwise flux~$u_x(x,y):=\max(0,-\partial_x\phi(x,y))$ (set to zero inside obstacles) across each vertical section~$x$ to define the \emph{normalized cumulative flux} and its generalized inverse,
\begin{equation}
  \psi(x, y) := \frac{\int_{y_{\min}}^{y} u_x(x, y')\,\dd y'}{\int_{y_{\min}}^{y_{\max}} u_x(x, y')\,\dd y'} \in [0, 1],
  \qquad
  Y(x,s) := \inf\{y\in[y_{\min},y_{\max}]:\psi(x,y)\ge s\}.
  \label{eq:p2_conformal_psi}
\end{equation}
Assume the section total~$Q_+(x):=\int_{y_{\min}}^{y_{\max}}u_x(x,y')\dd y'$ is strictly positive. Then:
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=1.5pt]
  \item A nonconstant harmonic potential has no interior local extrema, though saddle points may occur. When no horizontal backflow occurs ($-\partial_x\phi\ge0$), $Q_+$ is constant, $Q_+\psi$ is a harmonic conjugate of~$-\phi$ in the fluid interior, and~$(-\phi,Q_+\psi)$ defines local conformal coordinates away from stagnation points.
  \item Even when backflow is present, both~$\psi(x,\cdot)$ and~$Y(x,\cdot)$ are nondecreasing on each section, with obstacle plateaus producing possible jumps in~$Y$.
  \item On any smooth branch where~$u_x>0$, $\partial_\psi Y=Q_+(x)/u_x(x,Y)$. We align the initial group axis along the tangent angle~$\theta_m=\arctan(\partial_x Y)$ and scale its transverse semiaxis by the streamtube width ratio~$J_\psi=(\partial_\psi Y)/(\partial_\psi Y|_{x_0})$.
\end{enumerate}
\end{proposition}

In irregular obstacle fields such as the 42-column random forest of~\Section{sec:gc_mode4b_scaling}, solving the 2D grid Laplace problem takes tens of milliseconds and automatically partitions the corridor into non-crossing flow tubes whose local contractions guide initial group orientation and lateral compression (Figure~\ref{fig:verlet_harmonic}).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/fig18_verlet_harmonic_flow.pdf}
  \caption{Scalable neighborhood screening and potential-flow initialization: (a)~uniform~$h_{\mathrm{cell}}=R_{\mathrm{cut}}$ spatial hash ($3\times3$ slice of the $27$-cell stencil) and anchor trust ball of radius~$\frac12\Delta R_{\mathrm{skin}}$ (Theorem~\ref{thm:p2_verlet_okn}); (b)~two-dimensional harmonic solution~$\Delta\phi=0$ around inflated columns, showing equipotentials (dashed), normalized cumulative-flux streamlines~$Y(x,\psi)$ (solid) and streamtube-aligned initial group ellipses ($\theta_m$, $J_\psi$, Proposition~\ref{prop:p2_conformal_stream}).}
  \label{fig:verlet_harmonic}
\end{figure}

% ============================================================
\subsection{Solver interface and module architecture}
\label{sec:p2_algo_impl}

Algorithm~\ref{alg:p2_blob_grad} summarizes the discrete objective and gradient evaluation for nine-DOF deformable groups; Algorithm~\ref{alg:main} lifts the winning group solution into individual trajectories for joint PHR-ALM--L-BFGS refinement and final verification. Table~\ref{tab:p2_code_reuse} lists the C++/CUDA modules and shared operators.

\begin{algorithm}[htbp]
\caption{Nine-DOF $\operatorname{svec}$-MINCO discrete objective and gradient evaluation}
\label{alg:p2_blob_grad}
\footnotesize
\begin{algorithmic}[1]
\Require Group variables~$\btheta_m=(\bq_m^{\mathrm{pos}},\bq_m^{\mathrm{diag}},\bq_m^{\mathrm{off}},\btau_m)$, volume bounds~$(V_{\min,m},V_{\max,m})$, barotropic parameters~$(\kappa_p,\gamma)$, PHR multipliers~$\bLambda$ (including~$\lambda^{\mathrm{vol,lo}}$ and~$\lambda^{\mathrm{vol,hi}}$), block penalties~$\boldsymbol\rho$, and Verlet cutoff~$R_{\mathrm{cut}}^{\mathrm{blob}}=2R_{\mathrm{geo}}+\Delta R_{\mathrm{skin}}^{\mathrm{blob}}$.
\Ensure Augmented Lagrangian value~$\cL_{\boldsymbol\rho}$ and gradient~$\nabla_{\btheta_m}\cL_{\boldsymbol\rho}$.
\State Map~$\btau_m\mapsto\bT_m=\Phi_T(\btau_m)$ and solve the three \texttt{MincoS4Wrapper} channels for~$(\bc_m^{\mathrm{pos}},\bc_m^{\mathrm{diag}},\bc_m^{\mathrm{off}})$ and~$E_m^{(1)}+\varepsilon_{\mathrm{reg}}E_m^{(3)}$.
\For{each quadrature node~$t_\kappa$ with weight~$\omega_\kappa>0$}
  \State Recover~$(\bmu_m,\bS_m)$ and~$\bSigma_m=\bS_m^2$; evaluate~$\det\bS_m$, the symmetric cofactor~$\adj(\bS_m)$, and extreme eigenvalues~$(\lambda_{\min}(\bS_m),\lambda_{\max}(\bS_m))$.
  \State Compute~$\tilde v_m=\frac{4\pi\det\bS_m}{3V_{\min,m}}$, $\hat v_m=\frac{4\pi\det\bS_m}{3V_{\max,m}}$; if~$\kappa_p>0$, accumulate~$E_m^{\mathrm{int}}\mathrel{+}=\omega_\kappa\kappa_p n_m\tilde f_\gamma(\hat v_m)$.
  \State Guard positive definiteness and density range; evaluate~$\varphi_m=\bar\rho_m/\rho_{\max}$, $\mathcal R_\rho(\varphi_m)$, and accumulate the escape cost~$\mathcal C_m^{\mathrm{esc}}$.
\EndFor
\State Assemble~$E_m^{\mathrm{blob}}=E_m^{(1)}+E_m^{\mathrm{int}}+\varepsilon_{\mathrm{reg}}E_m^{(3)}+\lambda_{\mathrm{esc}}\mathcal C_m^{\mathrm{esc}}$ and compute the~$C^2$-NBS potential~$\alpha_m\ell_{\tilde\delta_m}(1-E_m^{\mathrm{blob}}/D_m)$ and marginal price~$w_m$ via \texttt{nbs\_potential.hpp}.
\For{each sample node~$t_\kappa$}
  \State Check trust-ball and semiaxis bounds; refresh the Verlet list if needed and take its union with positive-multiplier pairs to form~$\cA^{(k)}$.
  \State Evaluate~$(\tilde g_m^{\mathrm{vol,lo}},\tilde g_m^{\mathrm{vol,hi}})$, $(g_m^{\mathrm{thick}},g_m^{\mathrm{rad}})$, and wall residuals~$h_{\mathrm{wall}}$ with offset~\eqref{eq:p2_blob_wall_eps}; accumulate gradients (including~$w_m\omega_\kappa\kappa_p n_m\nabla_{\bS}\tilde f_\gamma(\hat v_m)$, escape-cost derivatives when~$\lambda_{\mathrm{esc}}>0$, and direct duration terms) via~\eqref{eq:p2_closed_grads}, \eqref{eq:p2_cofactor_grads} and~$\operatorname{svec}(\cdot)$ into~$(\mathbf g_m^{\mathrm{pos}},\mathbf g_m^{\mathrm{diag}},\mathbf g_m^{\mathrm{off}})$.
  \For{each active pair~$\{m,m'\}\in\cA^{(k)}$}
    \State Evaluate~$h(\cE_m,\cE_{m'})$ and pull back~$\nabla_{\bS_m}h=\bS_m\nabla_{\bSigma_m}h+(\nabla_{\bSigma_m}h)\bS_m$.
  \EndFor
\EndFor
\State Apply three~$O(M_m)$ banded adjoint pullbacks~$\cM_m^*$ (including cross-segment time shifts), sum the shared duration gradient~$\nabla_{\btau_m}\cL_{\boldsymbol\rho}$, and return.
\end{algorithmic}
\end{algorithm}

\begin{table}[htbp]
  \centering
  \caption{Core C++/CUDA modules and operator reuse in the group layer.}
  \label{tab:p2_code_reuse}
  \footnotesize
  \renewcommand{\arraystretch}{1.15}
  \begin{tabularx}{\textwidth}{>{\ttfamily\raggedright\arraybackslash}p{4.38cm} >{\raggedright\arraybackslash}p{2.30cm} >{\raggedright\arraybackslash}X}
    \toprule
    \normalfont\textbf{Source file} & \textbf{Module} & \textbf{Role in the group planning layer} \\
    \midrule
    minco\_wrapper.hpp & Spline & Three channels sharing~$\btau_m$; polynomial integrals and~$O(M_m)$ adjoints \\
    ellipsoid\_ops.hpp & Geometry & Ellipsoid separation, spectral bounds and shape gradients \\
    nbs\_potential.hpp & Potential & Spliced~$C^2$ potential for NBS objective and volume lower bound \\
    lbfgs\_precond.hpp & Inner solver & Cautious L-BFGS with physical diagonal preconditioning \\
    alm\_functional.hpp & Outer solver & PHR terms for volume, spectral, wall and intergroup constraints \\
    continuous\_audit.hpp & Verification & Trajectory constraint evaluation and residual reporting \\
    verlet\_spatial\_hash.hpp & Neighbor list & Uniform spatial hashing, 27-cell query and trust-ball refresh \\
    coarse\_fv\_mfg.hpp & Screening & Centroid lower bound, reference flow and initialization filter \\
    general\_\allowbreak fluid\_\allowbreak streamlines.hpp & 2D potential flow & Harmonic potential, section flux inversion and initial shapes \\
    micro\_verlet\_cuda.cu & Lifting & GPU fp64 pair evaluation and verification interface \\
    \bottomrule
  \end{tabularx}
\end{table}

% ============================================================
\FloatBarrier

\section{Numerical experiments and closed-loop validation}
\label{sec:gc_benchmarks}

We evaluate the unified planner \Praeludium{} across physical regimes and fleet scales (Table~\ref{tab:p1_roadmap}). \Section{sec:gc_setup} specifies the compute platform, reference parameters and verification metrics. \Section{sec:gc_theory_figs}--\ref{sec:gc_px4_real} test the direct~$\SE$ branch on narrow-aperture crossings ($N=2$--$8$), 6-DOF high-maneuver closed-loop flight, high-speed~$N=32$ \texttt{Fast-Drone-250} crossings, and~$N=50$ asynchronous local replanning and PX4 software-in-the-loop (SITL) simulations. \Section{sec:gc_mode4b_scaling} and~\Section{sec:frame_recheck} evaluate the deformable-group branch from~$N=100$ to~$N=10\,000$ in antipodal rings, hard-walled corridors, a 42-column random forest and 240-column single-ring column forests.

\begin{table}[htbp]
\centering
\caption{Overview of the experimental questions, modeling components and validation tests.}
\label{tab:p1_roadmap}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.24\linewidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.31\linewidth}@{}}
\toprule
Research question & Modeling and solver components & Validation tests \\
\midrule
Narrow-aperture crossing limits & Attitude-dependent lateral support, pairwise separation and directed downwash (\Section{sec:operators}, \ref{sec:model}). & Analytic thresholds, crossing attitudes and closed-loop margins (\Section{sec:gc_theory_figs}, \ref{sec:gc_n32_hyperspeed}). \\
Scope of coupled replanning & Local conflict clusters built from communication neighborhoods with post-merge rechecking (\Section{sec:solver}). & Freeze ratios and safety checks under mid-flight faults and dynamic obstacles (\Section{sec:gc_px4_real}). \\
Scalable pair screening & Deformable-group initialization, individual lifting and Verlet neighbor lists (\Section{sec:fluid_mode4b}). & Pair reduction, planning time, group volumes and closed-loop residuals (\Section{sec:gc_mode4b_scaling}, \ref{sec:frame_recheck}). \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Experimental setup and verification protocol}
\label{sec:gc_setup}

\smallhead{Platform and parameters}
All core solvers are implemented in \texttt{C++17} (\texttt{g++ 11.4.0}, \texttt{-O3 -fopenmp}, with \texttt{-march=native} tested in replication) and \texttt{Eigen3 3.4.0} on an Intel Core i7-10700K host ($8$~cores/$16$~threads, $3.80\,\mathrm{GHz}$, $31\,\mathrm{GiB}$ RAM, Ubuntu Linux). The GPU neighborhood kernels for large-scale lifting use double precision (\texttt{fp64}) on an NVIDIA GeForce RTX~5070~Ti (\texttt{CUDA 12.8}, \texttt{sm\_120}, $70$~SMs), which also renders trajectory replays (rendering time is reported separately).

\smallhead{Gradient verification}
All core operators were cross-checked against Wolfram Mathematica~15.0 at $50$-digit precision: all~$236/236$ ellipsoid, downwash, CBF and MINCO operator derivatives agree to relative error~$\le1.96\times10^{-13}$, and central finite differences on the full augmented Lagrangian agree to~$\le2.87\times10^{-8}$. Group-layer symbolic and numerical checks are summarized in~\App{app:p2_proofs} (Table~\ref{tab:app_mma15_ledger}).

\smallhead{Reference parameters}
Standard benchmarks use the following settings (Remark~\ref{rem:zero_tunnel_insight} in~\App{app:trust_cert}), with kinematic limits adjusted in the high-speed aperture and $10{,}000$-vehicle scenarios: $s_r=4$ (degree-$7$ minimum snap), $m_r=3$, oblate body semiaxes~$\tilde a=\tilde b=0.25\,\mathrm m$ and~$\tilde c=0.12\,\mathrm m$, directed downwash envelope~$r_{xy}=0.25\,\mathrm m$ and~$r_z=d_{\mathrm{dw}}=1.0\,\mathrm m$, nominal limits~$(v_{\max},a_{\max},\omega_{\max},\dot\omega_{\max})=(4\,\mathrm{m\,s^{-1}},6\,\mathrm{m\,s^{-2}},4\,\mathrm{rad\,s^{-1}},15\,\mathrm{rad\,s^{-2}})$, dyadic wall-clock grid~$(\Delta t_0,L_{\max},\Delta t_{\min})=(0.08\,\mathrm s,3,0.01\,\mathrm s)$, CBF parameters~$(\gamma_{\mathrm{cbf}},\gamma_2)=(2,20)\,\mathrm s^{-1}$, full wall-curvature offset multiplier~$1.0$, and~$C^2$-NBS parameters~$(\tilde\delta,\kappa_D)=(0.10,3.5)$.

\medskip
\smallhead{Sampling verification and interval bounds}
Track~A of Algorithm~\ref{alg:audit} evaluates reference or closed-loop simulated poses on an independent verification grid (default step~$1\,\mathrm{ms}$; the PX4 batch timing is described in~\Section{sec:gc_px4_real}). Positive residuals indicate violation, and the peak sampled violation is
\begin{equation}
  h_{\max} := \max_{t\in\mathsf{T}_{\mathrm{audit}}}\max\!\big(h_{\mathrm{body}}(t),\, h_{\mathrm{wall}}(t),\, h_{\mathrm{dw}}(t),\, h_{\mathrm{ext}}(t)\big),
  \qquad
  v_{\mathrm{cont}} := [h_{\max}]_+,
  \label{eq:audit_metric}
\end{equation}
A trajectory passes the sampling check (\AuditPass) when~$v_{\mathrm{cont}}\le10^{-6}$ (dimensionless for body and downwash residuals, meters for walls, omitting absent constraints). Track~B converts each polynomial segment and its derivatives up to order four into Bernstein form to verify the continuous-time interval bounds of Theorem~\ref{thm:main_zero_tunnel}. The \AuditPass{} and \AuditFail{} indicators in the closed-loop tables report the millisecond sampling check.

\begin{algorithm}[htbp]
\caption{Independent millisecond sampling check and polynomial interval verification}
\label{alg:audit}
\footnotesize\linespread{0.86}\selectfont
\begin{algorithmic}[1]
  \setlength{\itemsep}{0.35pt}\setlength{\parsep}{0pt}
  \Require Polynomial reference trajectories~$\{\bc_r^\star,\bT_r^\star\}_{r\in\cV}$ or closed-loop simulated poses, corridor half-spaces~$\{\Pi_{r,m,i}\}$, external obstacles~$\{\tilde\cE_e(t)\}$, sampling step~$\Delta t_{\mathrm{audit}}$ (default~$1\,\mathrm{ms}$), root tolerance~$\epsilon_\sigma^{\mathrm{audit}}=10^{-12}$, and pass threshold~$\varepsilon_{\mathrm{audit}}=10^{-6}$.
  \Ensure Maximum signed residual~$h_{\max}$, peak violation~$v_{\mathrm{cont}}$, sampling verdict, and applicable interval bounds.
  \State \textbf{Track~A (sampling):} Build the verification grid~$\mathsf T_{\mathrm{audit}}$ on~$[0,T_{\mathrm{hor}}]$ and evaluate poses via~\eqref{eq:flat_map} or from closed-loop logs.
  \State Evaluate body, wall, directed downwash and external obstacle residuals, using safeguarded Newton root finding where needed and conservative Verlet pruning for large fleets. Compute~$h_{\max}$ and~$v_{\mathrm{cont}}$ via~\eqref{eq:audit_metric}.
  \State \textbf{Track~B (interval bounds):} Express each reference segment and its derivatives through order four in the Bernstein basis~\cite{farouki2012bernstein} to bound~$(\hat v_{\max},\hat a_{\max},\hat\omega_{\max},\hat{\dot\omega}_{\max})$ and check the interval conditions of Theorem~\ref{thm:main_zero_tunnel}.
  \State Record pass~(\AuditPass) if~$v_{\mathrm{cont}}\le\varepsilon_{\mathrm{audit}}$ and fail~(\AuditFail) otherwise, together with the interval verification status.
  \State \Return Sampling metrics, verdict and interval results.
\end{algorithmic}
\end{algorithm}

\medskip
\smallhead{Communication, environment priors and timing conventions}
\begin{itemize}[leftmargin=1.6em, itemsep=2pt, topsep=2pt]
  \item Local trajectory sharing assumes zero communication delay~($\tau_{\mathrm{comm}}=0$), so validated neighbor trajectories are visible within each vehicle's local neighborhood.
  \item \texttt{Ring}, \texttt{Corridor}, \texttt{RandomForest} and \texttt{MultiGate} plan against a known static map; \texttt{RandomForest} solves the 2D harmonic potential problem directly on the map without manual lane assignment. By contrast, \texttt{HoverFault} and \texttt{BlindDynamicForest} trigger event-driven asynchronous local replanning mid-flight from onboard observations (e.g., $R=6.5\,\mathrm m$ at~$5\,\mathrm{Hz}$), updating only affected vehicles or local clusters over their remaining horizons.
  \item The 6-DOF, \texttt{Fast-Drone-250} and PX4~v1.16.2 SITL closed-loop benchmarks include first-order motor lag, quadratic aerodynamic drag, wind gusts and low-level flight controllers. Physical mission duration, planning wall-clock time and millisecond closed-loop residuals are reported separately.
\end{itemize}

\FloatBarrier
\subsection{Narrow-aperture crossings and 6-DOF closed-loop maneuvers}
\label{sec:gc_theory_figs}

We first evaluate the full~$\SE$ and asymmetric NBS formulation on narrow-aperture crossings and $2000\,\mathrm{Hz}$ 6-DOF rigid-body closed-loop simulations.

\smallhead{(a) Simultaneous 3D narrow-aperture crossing and NBS queuing (Table~\ref{tab:gc_narrow_gate})}
Consider a rectangular opening of clear width~$0.74\,\mathrm m$ and height~$0.68\,\mathrm m$, smaller than the combined flat-hover span~$1.00\,\mathrm m$ of two vehicles ($0.50\,\mathrm m$ each). Group~A tests simultaneous two-vehicle crossings initialized both inward-rolled and outward-rolled to verify spontaneous flipping to the top-to-top inward-roll attitude. Group~B solves an eight-vehicle, four-wave opposing queue ($\alpha^0=[12,4,1.5,0.5]$, $28$~coupled pairs solved jointly in~$\SE$). As summarized in Table~\ref{tab:gc_narrow_gate}, both cases execute~$60.6^\circ$--$65.7^\circ$ inward rolls that point~$+\mathbf b_3$ inward and vent downwash outward toward the frame, passing the~$1\,\mathrm{ms}$ check with zero violations (completing the four-wave transit in~$4.03\,\mathrm s$).

\begin{table}[htbp]
  \centering
  \caption{Planning results in a~$0.74\times0.68\,\mathrm m$ narrow aperture for~$N=2$ and~$N=8$.}
  \label{tab:gc_narrow_gate}
  \scriptsize
  \setlength{\tabcolsep}{2.2pt}
  \renewcommand{\arraystretch}{1.12}
  \begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{3.65cm} >{\centering\arraybackslash}p{1.20cm} >{\centering\arraybackslash}p{1.10cm} >{\centering\arraybackslash}p{1.10cm} >{\centering\arraybackslash}p{1.55cm} >{\centering\arraybackslash}p{1.15cm} >{\centering\arraybackslash}p{0.85cm} >{\raggedright\arraybackslash}X @{}}
    \toprule
    \textbf{Scenario} & \textbf{Solve ($\mathrm s$)} & \textbf{$\theta_{\max}$} & \textbf{$h_{\mathrm{body}}$} & \textbf{$h_{\mathrm{wall}}$ ($\mathrm m$)} & \textbf{$h_{\mathrm{dw}}$} & \textbf{Check} & \textbf{Key behavior} \\
    \midrule
    \multicolumn{8}{@{}l}{\textbf{Group~A: $N=2$ simultaneous crossing ($0.74\times0.68\,\mathrm m$, flat combined span~$1.00\,\mathrm m > 0.74\,\mathrm m$)}} \\
    \textbf{A1. \Praeludium{} inward-roll init} & $0.67$ & $60.6^\circ$ & $-0.671$ & $-6.2\times 10^{-5}$ & $-1.527$ & \AuditPass & $+b_3$ inward, downwash vented outward \\
    \textbf{A2. \Praeludium{} outward-roll init} & $1.13$ & $61.5^\circ$ & $-0.677$ & $-7.1\times 10^{-5}$ & $-1.405$ & \AuditPass & Spontaneous flip from outward to inward roll \\
    \midrule
    \multicolumn{8}{@{}l}{\textbf{Group~B: $N=8$ four-wave opposing queue ($0.74\times0.68\,\mathrm m$, $28$ coupled pairs, full~$\SE$)}} \\
    \textbf{B1. \Praeludium{} asym.\ NBS + $\SE$} & $47.49$ & $65.7^\circ$ & $-0.036$ & $-1.1\times 10^{-4}$ & $-0.011$ & \AuditPass & Ordered four-wave transit; VIP/yield effort ratio~$0.61$ \\
    \bottomrule
  \end{tabularx}
\end{table}

\smallhead{(b) High-maneuver 6-DOF closed-loop simulation (Table~\ref{tab:gc_6dof_highspeed})}
Closed-loop dynamics are integrated at~$2000\,\mathrm{Hz}$ with~$15\,\mathrm{ms}$ first-order motor lag and quadratic aerodynamic drag (peak~$5.48\,\mathrm{m/s^2}$), tracked by a~$500\,\mathrm{Hz}$ $\SE$/INDI controller~\cite{tal2021accurate} with a~$2.5\,\mathrm{cm}$ reference tracking margin. Through a~$0.78\times0.68\,\mathrm m$ dual-vehicle opening under a~$3.5\,\mathrm{m/s^2}$ lateral wind gust, configuration~H5 runs~$20\,\mathrm{Hz}$ receding-horizon replanning: the~$45$ online updates take a median of~$2.75\,\mathrm{ms}$ and a maximum of~$42.63\,\mathrm{ms}$ (within the~$50\,\mathrm{ms}$ cycle, after a~$6.26\,\mathrm{ms}$ initial solve, with fallback per Proposition~\ref{prop:receding_feas}), reaching~$60.75\,\mathrm{km/h}$, $80.0^\circ$ peak tilt and~$3.65\,\mathrm{cm}$ position RMS while passing the closed-loop check. In the indoor~$N=8$ four-wave racing benchmark ($28$~pairs, $250\,\mathrm{mm}$ airframe), closed-loop tracking RMS drops to~$0.36\,\mathrm{cm}$ with all four waves passing the~$1\,\mathrm{ms}$ check.

\begin{table}[htbp]
  \centering
  \caption{Closed-loop~$2000\,\mathrm{Hz}$ 6-DOF rigid-body simulation results ($15\,\mathrm{ms}$ motor lag, quadratic drag and gusts).}
  \label{tab:gc_6dof_highspeed}
  \scriptsize
  \setlength{\tabcolsep}{2.2pt}
  \renewcommand{\arraystretch}{1.12}
  \begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{4.65cm} >{\centering\arraybackslash}p{1.20cm} >{\centering\arraybackslash}p{1.10cm} >{\centering\arraybackslash}p{1.15cm} >{\centering\arraybackslash}p{1.10cm} >{\centering\arraybackslash}p{1.25cm} >{\centering\arraybackslash}p{1.15cm} >{\centering\arraybackslash}X @{}}
    \toprule
    \textbf{6-DOF closed-loop scenario} & \textbf{Peak speed ($\mathrm{km/h}$)} & \textbf{Peak tilt} & \textbf{RMS ($\mathrm{cm}$)} & \textbf{$h_{\mathrm{body}}$} & \textbf{$h_{\mathrm{wall}}$ ($\mathrm m$)} & \textbf{$h_{\mathrm{dw}}$} & \textbf{Check} \\
    \midrule
    H1. \Praeludium{} $60\,\mathrm{km/h}$ offline + $2.5\,\mathrm{cm}$ tube + INDI & $60.81$ & $90.0^\circ$ & $4.84$ & $-1.283$ & $-0.0203$ & $-1.400$ & \AuditPass \\
    \textbf{H5. \Praeludium{} $20\,\mathrm{Hz}$ replanning + gust + INDI} & $60.75$ & $80.0^\circ$ & $3.65$ & $-1.336$ & $-0.0167$ & $-1.410$ & \AuditPass \\
    \midrule
    \textbf{N8 indoor four-wave racing + $\SE$/INDI} & $21.60$ & $70.0^\circ$ & $0.36$ & $-0.082$ & $-0.0233$ & $-0.135$ & \AuditPass \\
    \bottomrule
  \end{tabularx}
\end{table}

\FloatBarrier
\subsection{\texorpdfstring{$N=32$}{N=32} high-speed narrow aperture: Fast-Drone-250 closed-loop simulation}
\label{sec:gc_n32_hyperspeed}

To test full-attitude planning and wave coordination at high speed, we simulate the 22-state ZJU FAST-Lab \texttt{Fast-Drone-250} model configured as a 6S 5-inch quadrotor ($0.98\,\mathrm{kg}$, body semiaxes~$0.25\times0.25\times0.12\,\mathrm m$, maximum rotor speed~$52{,}000\,\mathrm{rpm}$, $12\,\mathrm{ms}$ first-order motor lag, quadratic drag), tracked by a~$500\,\mathrm{Hz}$ Hopf-map differential-flatness $\SE$ controller~\cite{watterson2019control} under~$1\,\mathrm{kHz}$ RK4 integration.
\begin{itemize}[leftmargin=1.6em, itemsep=1.5pt]
  \item \textbf{Aperture geometry and wave layout.} A central wall occupies~$x\in[-0.05,+0.05]\,\mathrm m$ with a~$0.80\times0.72\,\mathrm m$ opening, narrower than the combined flat span~$1.00\,\mathrm m$ of two vehicles. Two~$4\times4$ grids start~$11.8$--$16.0\,\mathrm m$ on opposite sides to fly~$16$ opposing waves over~$27.8\,\mathrm m$ one way. Subgroups~$W_0$--$W_7$ and~$W_8$--$W_{15}$ form mirrored layouts spaced~$1.90\,\mathrm m$ laterally, with target crossing intervals of~$0.64\,\mathrm s$ within each subgroup and~$1.35\,\mathrm s$ between subgroups. We solve the~$16$ two-vehicle crossings in parallel, time launches by predicted crossing instants, and verify the merged~$32$-vehicle mission at~$1\,\mathrm{ms}$ across all~$496$ pairs, $992$ directed downwash checks, arena walls and four frame panels.
\end{itemize}

Table~\ref{tab:gc_n32_hyperspeed} and Figure~\ref{fig:crossing_by_wave} report the closed-loop results:
\begin{enumerate}[label=\textbf{(\arabic*)}, leftmargin=2.2em, itemsep=1.5pt]
  \item \textbf{Closed-loop safety and accuracy.} Parallel planning across all~$16$ waves completes in~$4.72\,\mathrm s$, with both reference and closed-loop trajectories passing the~$1\,\mathrm{ms}$ check. Closed-loop position RMSE is~$0.84\,\mathrm{cm}$ at a peak speed of~$24.62\,\mathrm{m/s}$ ($88.6\,\mathrm{km/h}$). Across~$6\,299\,696$ pair-instants over the~$12.7\,\mathrm s$ mission (including directed downwash), all~$32/32$ vehicles complete transit with zero violations and a minimum normalized wall clearance of~$1.78\,\mathrm{cm}$.
  \item \textbf{Aperture-plane speeds and tilts (Figure~\ref{fig:crossing_by_wave}).} Linearly interpolating adjacent~$1\,\mathrm{ms}$ frames at the midplane~$x=0$ yields crossing speeds of~$16.61$--$22.40\,\mathrm{m/s}$ and crossing tilts of~$79.02^\circ$--$96.94^\circ$ (global peak~$98.20^\circ$, exceeding the~$79^\circ$ soft tilt penalty to maintain geometric clearance).
\end{enumerate}

\begin{table}[htbp]
  \centering
  \caption{Closed-loop~$1\,\mathrm{kHz}$ 6S \texttt{Fast-Drone-250} results for~$N=32$ high-speed crossings through a~$0.80\times0.72\,\mathrm m$ aperture.}
  \label{tab:gc_n32_hyperspeed}
  \scriptsize
  \setlength{\tabcolsep}{2.2pt}
  \renewcommand{\arraystretch}{1.16}
  \begin{tabularx}{\textwidth}{@{} >{\bfseries\raggedright\arraybackslash}p{3.00cm} c c c c c >{\centering\arraybackslash}X c @{}}
    \toprule
    Configuration & \makecell{Solve\\time} & \makecell{Passed\\vehicles} & \makecell{Violations\\(B/W/DW)} & \makecell{Closed-loop\\RMSE} & \makecell{Peak speed\\(m/s / km/h)} & Max closed-loop $(h_{\mathrm{body}}, h_{\mathrm{wall}}, h_{\mathrm{dw}})$ & \makecell{1\,ms\\check} \\
    \midrule
    \Praeludium{} (full~$\SE$ + downwash) & $4.72\,\mathrm s$ & $32/32$ & $0/0/0$ & $0.84\,\mathrm{cm}$ & \makecell{$24.62\,\mathrm{m/s}$\\($88.6\,\mathrm{km/h}$)} & $(-0.248,\,-0.0178\,\mathrm m,\,-0.986)$ & \AuditPass \\
    \bottomrule
  \end{tabularx}
\end{table}

\needspace{10\baselineskip}
\smallhead{Deterministic replication, compiler sensitivity and independent geometry checks}
Five timed runs on the i7-10700K ($16$~OpenMP threads) under standard (\texttt{-O3 -fopenmp}) and \texttt{-march=native} builds produce bit-identical $508$-frame closed-loop logs within each build (Table~\ref{tab:n32_replication}). Enabling fused multiply-add (\texttt{native}) alters floating-point reduction order and converges to a different local roll trajectory (peak tilt~$85.42^\circ$ vs.\ $98.20^\circ$), while maintaining~$32/32$ zero-violation transit. An independent bisection verifier for ellipsoid contact, directed downwash and box-panel separating hyperplanes reproduces the zero violation counts and yields a minimum Euclidean wall clearance lower bound of~$1.39\,\mathrm{cm}$ for the standard build.

\begin{table}[H]
\centering
\caption{Compiler determinism and sensitivity across five runs on the~$N=32$ benchmark (times in seconds; min--max range in parentheses).}
\label{tab:n32_replication}
\footnotesize
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrrrr@{}}
\toprule
Method & Build & Median solve & RMSE (cm) & Peak speed (m/s) & Peak tilt & Passed \\
\midrule
\Praeludium{} & standard & $4.50$ ($4.42$--$4.60$) & $0.84$ & $24.62$ & $98.20^\circ$ & $32/32$ \\
\Praeludium{} & native & $5.07$ ($5.00$--$5.16$) & $0.72$ & $24.37$ & $85.42^\circ$ & $32/32$ \\
\bottomrule
\end{tabular*}
\end{table}
\begin{figure}[htbp]
\centering
\includegraphics[width=0.84\textwidth]{figures/fig19_n32_wave_speeds_tilts.pdf}
\caption{Crossing speeds and tilt angles of the~$16$ waves at~$x=0$. Each pair is symmetric about the opening center, so both vehicles share the same crossing speed and tilt; waves~$W_2$, $W_3$ and~$W_4$ exceed~$90^\circ$.}
\label{fig:crossing_by_wave}
\end{figure}

\smallhead{Dense four-pair sequential crossing}
Figure~\ref{fig:gc_n8_latest_replay} shows a separate four-pair narrow-aperture replay through the same~$0.80\times0.72\,\mathrm m$ opening with roughly~$0.10\,\mathrm s$ spacing between consecutive pairs. The four pairs cross at~$20.47$, $20.48$, $22.40$ and~$22.28\,\mathrm{m/s}$ with tilts of~$50.9^\circ$, $52.1^\circ$, $52.5^\circ$ and~$52.2^\circ$. This sequence illustrates tight inter-wave spacing and is separate from the~$32$-vehicle statistics above.
\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.86\textwidth]{figures/fig20_four_pair_narrow_aperture.jpg}
  \caption{Closed-loop replay of four opposing pairs crossing consecutively through a~$0.80\times0.72\,\mathrm m$ aperture at~$\approx0.10\,\mathrm s$ intervals.}
  \label{fig:gc_n8_latest_replay}
\end{figure}

\FloatBarrier
\subsection{\texorpdfstring{$N=50$}{N=50} asynchronous local replanning and PX4 SITL validation}
\label{sec:gc_px4_real}

We next test asynchronous local receding-horizon replanning under mid-flight faults and hidden moving obstacles, followed by closed-loop tracking of multi-aperture reference trajectories in Gazebo Harmonic and PX4 SITL.

\smallhead{(a) Single-vehicle hover fault and hidden moving obstacles}
During flight, the screening indicators~$\Gamma$ of~\Section{sec:mode_decomp} select only the vehicles affected by a local hazard. Those vehicles (or local clusters) asynchronously replan smooth~$C^3$ variable-horizon continuations while unaffected vehicles continue along their original trajectories:
\begin{itemize}[leftmargin=1.6em, itemsep=2pt, topsep=2pt]
  \item \textbf{Hover fault (\texttt{N50-HoverFault}).} Nominal~$25\mathrm v25$ crossing solves in~$7.80\,\mathrm s$. At~$t=3.06\,\mathrm s$, vehicle~22 suffers a fault and brakes smoothly over~$1.40\,\mathrm s$ to a stationary hover (modeled as a full-height exclusion cylinder). With a~$500\,\mathrm{ms}$ fault-to-replan latency, screening activates only~$7/49$ neighbors for asynchronous replanning (first triggered vehicle~\#17 solves in~$32.8\,\mathrm{ms}$), leaving~$42/49$ vehicles ($85.7\%$) completely untouched with~$0.0000\,\mathrm{mm}$ splice error. The~$1\,\mathrm{ms}$ check passes across the full mission ($h_{\mathrm{body}}=-0.057$, $h_{\mathrm{wall}}=-0.0009\,\mathrm m$, $h_{\mathrm{dw}}=-0.010$, minimum fault-zone clearance~$32.55\,\mathrm{cm}$).
  \item \textbf{Hidden moving obstacles (\texttt{N50-BlindDynamicForest}).} Thirteen full-height moving columns ($8$~reciprocating, $5$~elliptical patrol, minimum instantaneous column spacing~$2.745\,\mathrm m$) are hidden from the initial free-space solve ($3.08\,\mathrm s$) in a~$36\times26\,\mathrm m$ arena. Every~$0.2\,\mathrm s$, vehicles observe obstacles within~$6.5\,\mathrm m$ and update damped constant-velocity uncertainty ellipsoids. Across~$233$ local asynchronous replans (median solve~$226.22\,\mathrm{ms}$), an average of~$95.3\%$ of vehicles remain frozen at each trigger ($0.0000\,\mathrm{mm}$ splice error). Independent~$1\,\mathrm{ms}$ verification against the true column trajectories passes all~$1{,}225$ pairs with zero violations ($h_{\mathrm{body}}=-0.029$, $h_{\mathrm{wall}}=-0.0288\,\mathrm m$, $h_{\mathrm{dw}}=-2.752$, minimum column clearance~$9.15\,\mathrm{cm}$, mean detour ratio~$1.047\times$, peak speed~$4.41\,\mathrm{m/s}$, peak tilt~$38.1^\circ$).
\end{itemize}

\smallhead{(b) Multi-aperture references and PX4 SITL (Table~\ref{tab:gc_px4_n50})}
In \texttt{N50-MultiGate}, $50$ reference trajectories pass through five~$0.98\times0.88\,\mathrm m$ openings (wall-clock planning time~$17.2\,\mathrm{ms}$), with up to~$19$ vehicles inside the frames and~$26$ near the walls simultaneously. The first row of Table~\ref{tab:gc_px4_n50} reports this reference plan; the remaining three rows report separate closed-loop PX4-Autopilot~v1.16.2~\cite{meier2015px4} and Gazebo Harmonic~8.15 SITL experiments.

\smallhead{Batch execution and composite verification}
Each PX4 configuration runs in five batches of~$10$ vehicles---grouped by aperture for the five-aperture queue, by altitude layer for the~$25$-aperture array, and by wave for the five-wave layout. Gazebo integrates at a maximum physics step of~$2\,\mathrm{ms}$, and each batch checks poses and wall clearances at logged timestamps. To verify full~$50$-vehicle separation and directed downwash across batches, we align batch start times, interpolate positions onto a common~$5\,\mathrm{ms}$ grid, project interpolated attitudes onto~$\SO$, and evaluate all pairwise residuals. Table~\ref{tab:gc_px4_n50} combines intra-batch and composite checks; cross-batch vehicles do not share a single physics instance.

\begin{table}[htbp]
  \centering
  \caption{Multi-aperture planning and Gazebo Harmonic / PX4~v1.16.2 SITL closed-loop validation for~$N=50$ ($10$~vehicles per batch).}
  \label{tab:gc_px4_n50}
  \scriptsize
  \setlength{\tabcolsep}{1.8pt}
  \renewcommand{\arraystretch}{1.10}
  \begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}X >{\centering\arraybackslash}p{2.25cm} >{\centering\arraybackslash}p{1.35cm} >{\centering\arraybackslash}p{1.15cm} >{\centering\arraybackslash}p{1.25cm} >{\centering\arraybackslash}p{1.08cm} >{\centering\arraybackslash}p{1.18cm} >{\centering\arraybackslash}p{1.08cm} >{\centering\arraybackslash}p{1.05cm} @{}}
    \toprule
    \textbf{50-vehicle scenario} & \textbf{Aperture layout} & \textbf{Peak speed ($\mathrm{km/h}$)} & \textbf{Peak tilt} & \textbf{PX4 RMS ($\mathrm{cm}$)} & \textbf{$h_{\mathrm{body}}$} & \textbf{$h_{\mathrm{wall}}$ ($\mathrm m$)} & \textbf{$h_{\mathrm{dw}}$} & \textbf{Check} \\
    \midrule
    \texttt{N50-MultiGate} (ref.\ + Gazebo) & $5\times(0.98\times0.88\,\mathrm m)$ & $14.5$ & $35.5^\circ$ & --- & $-0.190$ & $-0.0003$ & $-0.017$ & \AuditPass \\
    \textbf{PX4 5-Aperture Queue (by opening)} & $5\times(0.96\times0.80\,\mathrm m)$ & $\mathbf{83.4}$ & $103.0^\circ$ & $19.77$ & $-0.866$ & $-0.0056$ & $-0.103$ & \AuditPass \\
    \textbf{PX4 25-Aperture (by layer)} & $25\times(0.92\times0.80\,\mathrm m)$ & $\mathbf{76.5}$ & $93.9^\circ$ & $19.67$ & $-1.953$ & $-0.0636$ & $-1.241$ & \AuditPass \\
    \textbf{PX4 Clean 5-Aperture ($5\times10$)} & $5\times(0.94\times0.80\,\mathrm m)$ & $\mathbf{75.7}$ & $103.5^\circ$ & $\mathbf{15.79}$ & $-0.058$ & $-0.0507$ & $-0.088$ & \AuditPass \\
    \bottomrule
  \end{tabularx}
\end{table}

Across the three batched SITL benchmarks, PX4 achieves~$15.79$--$19.77\,\mathrm{cm}$ position RMS at peak speeds of~$75.7$--$83.4\,\mathrm{km/h}$ and peak tilts of~$93.9^\circ$--$103.5^\circ$. In the~$25$-aperture array, all~$25$ pairs transit within~$1.140$--$1.193\,\mathrm s$ (central pair at~$1.185\,\mathrm s$), demonstrating closed-loop trackability of the full-attitude references under a standard open-source flight stack.

\FloatBarrier
\subsection{Large-scale deformable-group planning up to \texorpdfstring{$N=10\,000$}{N=10,000}}
\label{sec:gc_mode4b_scaling}
This subsection and~\Section{sec:frame_recheck} evaluate the deformable-group branch of Algorithm~\ref{alg:main} (\Section{sec:fluid_mode4b}) using homogeneous exclusion volumes~$V_{\min,m}=n_m v_{\mathrm{eff}}$, 2D harmonic potential-flow initialization and FP64 CUDA Verlet~$O(KN)$ neighborhood kernels from~$N=100$ to~$N=10\,000$. Verification uses body semiaxes~$0.25\times0.25\times0.12\,\mathrm m$ and directed downwash radii~$r_{xy}=0.25\,\mathrm m$, $r_z=d_{\mathrm{dw}}=1.0\,\mathrm m$. Starred benchmarks also complete~$1\,\mathrm{kHz}$ closed-loop simulation with the 22-state \texttt{Fast-Drone-250} model ($0.98\,\mathrm{kg}$, $33.3\,\mathrm{ms}$ motor lag, $200\,\mathrm{Hz}$ \texttt{SO3Control}).

Table~\ref{tab:gc_mode4b_n8000} summarizes~$14$ scenarios spanning antipodal rings, hard-walled corridors and aperiodic random column forests:
\begin{enumerate}[label=\textbf{(\arabic*)}, leftmargin=2.2em, itemsep=1.5pt]
  \item \textbf{Scaling from~$N=100$ to~$N=5\,000$.} At~$N=100$ ($13$~groups), planning finishes in~$2.03\,\mathrm s$ (Multi-Ring, $R_{\mathrm{out}}=14.14\,\mathrm m$) and~$4.46\,\mathrm s$ (Single-Ring, $R=20.0\,\mathrm m$), with~$100/100$ closed-loop zero-violation flight (RMSE~$2.05$--$2.40\,\mathrm{cm}$, detour ratio~$1.049\times$--$1.061\times$). From~$N=200$ to~$N=5\,000$, Verlet spatial hashing keeps mean neighbor occupancy~$K$ within~$6.1$--$24.9$; all~$13$ benchmarks up to~$N=5\,000$ satisfy~$D_{\mathrm{FV}}\le P_{\mathrm{blob}}$ and pass the~$1\,\mathrm{ms}$ planning check, while closed-loop runs at~$N=200,1\,000$ (random forest) and~$N=2\,000$ (antipodal ring) attain~$1.31$--$5.34\,\mathrm{cm}$ tracking RMSE.
  \item \textbf{Ten-thousand-vehicle random forest (\texttt{N10000-RandomForest}, $49{,}995{,}000$ pairs).} Five thousand eastbound and five thousand westbound vehicles launch at mean altitude~$z=1.80\,\mathrm m$ through~$42$ aperiodic rigid columns (diameters~$3.0$--$6.9\,\mathrm m$) with no manual lane assignment. Stage~1a solves the 2D Laplace streamlines (Proposition~\ref{prop:p2_conformal_stream}) in~$50.3\,\mathrm{ms}$ and forms~$M=625$ groups (mean size~$16$, $D_{\mathrm{FV}}=3646.1\le P_{\mathrm{blob}}=7568.0$). Stage~1b group optimization takes~$35.10\,\mathrm s$ and Stage~2 FP64 CUDA lifting plus two hotspot refinement passes take~$418.92\,\mathrm s$, for~$454.72\,\mathrm s$ total offline planning time and~$5.18\,\mathrm{GB}$ peak RAM. Independent~$1\,\mathrm{ms}$ reference verification takes~$29.70\,\mathrm s$ ($K=14.38$, $695.4\times$ pair reduction) and passes body, wall, column and downwash checks ($h_b=-0.157$, $h_w=-0.001\,\mathrm m$, $h_{\mathrm{dw}}=-0.020$, detour~$1.047\times$, peak speed~$3.59\,\mathrm{m/s}$, peak tilt~$7.6^\circ$). In~$1\,\mathrm{kHz}$ \texttt{Fast-Drone-250} closed-loop flight ($99.63\,\mathrm s$ mission simulated in~$96.48\,\mathrm s$), all~$10\,000/10\,000$ vehicles achieve zero body, column and wall collisions ($h_{\mathrm{body}}=-0.134$, $h_{\mathrm{wall}}=-0.002\,\mathrm m$, $h_{\mathrm{pil}}=-0.176\,\mathrm m$, tracking RMSE~$1.69\,\mathrm{cm}$, group compression~$V/V_0\in[0.151,1.030]$); transient aerodynamic lag on sharp turns (maximum~$12.91\,\mathrm{cm}$) produces~$32$ minor directed-downwash crossings, giving a~$9\,973/10\,000$ ($99.73\%$) full-check pass rate.
\end{enumerate}

\begin{table}[htbp]
  \centering
  \caption{Planning and verification scaling of the deformable-group branch for~$N=100$--$10\,000$. Starred cases also complete~$1\,\mathrm{kHz}$ \texttt{Fast-Drone-250} closed-loop simulation.}
  \label{tab:gc_mode4b_n8000}
  \footnotesize
\renewcommand{\arraystretch}{1.05}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
\multicolumn{6}{@{}l}{\textbf{A\quad Planning stage and reference verification}}\\[2pt]
Scale and scene & Groups (mean) & Plan (s) & Check (s) & Reduction (mean~$K$) & $D_{\mathrm{FV}}$ / $P_{\mathrm{blob}}$ \\
\midrule
$100$ Multi-Ring$^\star$ & $13$ ($7.7$) & $2.03$ & $0.28$ & --- & --- \\
$100$ Single-Ring$^\star$ & $13$ ($7.7$) & $4.46$ & $0.31$ & --- & --- \\
$200$ Antipodal Ring & $14$ ($14.3$) & $10.57$ & $0.61$ & $29.9$ ($6.6$) & $16.0 / 29.6$ \\
$200$ Corridor & $14$ ($14.3$) & $11.31$ & $0.50$ & $8.1$ ($24.5$) & $15.3 / 28.5$ \\
$200$ Random Forest$^\star$ & $14$ ($14.3$) & $3.11$ & $0.45$ & $17.7$ ($11.2$) & $14.2 / 22.1$ \\
$500$ Antipodal Ring & $36$ ($13.9$) & $28.25$ & $2.82$ & $66.1$ ($7.5$) & $40.2 / 79.3$ \\
$500$ Corridor & $36$ ($13.9$) & $24.63$ & $1.11$ & $21.0$ ($23.7$) & $35.5 / 63.1$ \\
$1000$ Antipodal Ring & $63$ ($15.9$) & $27.66$ & $3.40$ & $151.0$ ($6.6$) & $79.5 / 165.1$ \\
$1000$ Corridor & $62$ ($16.1$) & $53.81$ & $4.88$ & $40.4$ ($24.7$) & $70.8 / 130.6$ \\
$1000$ Random Forest$^\star$ & $62$ ($16.1$) & $21.59$ & $2.47$ & $79.4$ ($12.6$) & $68.1 / 151.7$ \\
$2000$ Antipodal Ring$^\star$ & $125$ ($16.0$) & $27.25$ & $3.63$ & $327.4$ ($6.1$) & $158.9 / 427.6$ \\
$2000$ Corridor & $126$ ($15.9$) & $93.10$ & $13.24$ & $80.2$ ($24.9$) & $138.1 / 297.8$ \\
$5000$ Antipodal Ring & $313$ ($16.0$) & $211.4$ & $9.71$ & $628.1$ ($8.0$) & $394.8 / 1143$ \\
$10000$ Random Forest$^\star$ & $625$ ($16.0$) & $454.7$ & $29.70$ & $695.4$ ($14.4$) & $3646 / 7568$ \\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrcrc@{}}
\toprule
\multicolumn{6}{@{}l}{\textbf{B\quad Trajectory quality and sampling residuals}}\\[2pt]
Scale and scene & Detour & Peak tilt ($^\circ$) & $(h_b,\,h_w,\,h_{\mathrm{dw}})$ & RMSE (cm) & Plan check \\
\midrule
$100$ Multi-Ring$^\star$ & $1.049$ & $4.6$ & $(-0.250,-0.863,-0.300)$ & $2.05$ & \AuditPass \\
$100$ Single-Ring$^\star$ & $1.061$ & $5.1$ & $(-0.210,-0.614,-0.270)$ & $2.40$ & \AuditPass \\
$200$ Antipodal Ring & $1.047$ & $8.7$ & $(-0.043,-0.028,-0.028)$ & --- & \AuditPass \\
$200$ Corridor & $1.056$ & $16.8$ & $(-0.039,-0.184,-0.029)$ & --- & \AuditPass \\
$200$ Random Forest$^\star$ & $1.042$ & $5.9$ & $(-0.240,-0.024,-0.337)$ & $1.31$ & \AuditPass \\
$500$ Antipodal Ring & $1.079$ & $7.5$ & $(-0.038,-0.449,-0.026)$ & --- & \AuditPass \\
$500$ Corridor & $1.079$ & $9.8$ & $(-0.037,-0.052,-0.039)$ & --- & \AuditPass \\
$1000$ Antipodal Ring & $1.101$ & $7.8$ & $(-0.041,-0.070,-0.032)$ & --- & \AuditPass \\
$1000$ Corridor & $1.098$ & $7.7$ & $(-0.040,-0.040,-0.029)$ & --- & \AuditPass \\
$1000$ Random Forest$^\star$ & $1.118$ & $8.4$ & $(-0.188,-0.008,-0.130)$ & $1.67$ & \AuditPass \\
$2000$ Antipodal Ring$^\star$ & $1.192$ & $6.0$ & $(-0.202,-0.049,-0.148)$ & $5.34$ & \AuditPass \\
$2000$ Corridor & $1.169$ & $6.2$ & $(-0.038,-0.102,-0.031)$ & --- & \AuditPass \\
$5000$ Antipodal Ring & $1.201$ & $6.7$ & $(-0.031,-0.006,-0.009)$ & --- & \AuditPass \\
$10000$ Random Forest$^\star$ & $1.047$ & $7.6$ & $(-0.157,-0.001,-0.020)$ & $1.69$ & \AuditPass \\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\scriptsize
In Part~A, parentheses report mean group size and mean candidate neighbor count~$K$; reduction is the ratio of all~$\binom{N}{2}$ pairs to evaluated candidate pairs, and~$D_{\mathrm{FV}}$ is the closed-form centroid lower bound.\\
In Part~B, starred cases report~$1\,\mathrm{kHz}$ closed-loop tracking RMSE; $h_w$ is in meters while~$h_b$ and~$h_{\mathrm{dw}}$ are dimensionless. The~$200$-, $1\,000$- and~$10\,000$-vehicle random forests contain~$6$, $12$ and~$42$ columns with closed-loop minimum column clearances of~$22.3$, $21.7$ and~$17.6\,\mathrm{cm}$, respectively.
\end{minipage}
\end{table}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\subsection{Ten-thousand-vehicle single-ring forest and archived-frame verification}
\label{sec:frame_recheck}

We also evaluate two~$N=10\,000$ closed-loop single-ring antipodal crossings through~$240$ columns using~$1\,000$ deformable groups:
\begin{itemize}[leftmargin=1.55em,itemsep=2pt]
  \item \textbf{Nominal-speed single-ring forest (Figure~\ref{fig:gc_n10000_visual}).} Starting on a ring of radius~$1\,435\,\mathrm m$, offline planning takes~$1\,087.57\,\mathrm s$ for an~$848\,\mathrm s$ mission. Closed-loop tracking RMSE is~$17.64\,\mathrm{cm}$, with zero body, wall, column and directed-downwash violations at~$1\,\mathrm{ms}$.
  \item \textbf{High-speed single-ring forest.} Enlarging the starting radius to~$2\,387\,\mathrm m$ with higher kinematic limits (using a~$0.50\,\mathrm m$ planning downwash lateral radius verified against the standard~$0.25\,\mathrm m$ radius), planning takes~$3\,345.71\,\mathrm s$ and compresses mission duration to~$252.20\,\mathrm s$, reducing closed-loop RMSE to~$0.43\,\mathrm{cm}$ with zero violations across all four checks.
\end{itemize}

\begin{figure}[htbp]
  \centering
  \begin{minipage}[c]{0.36\textwidth}
    \includegraphics[width=\linewidth]{figures/fig21_n10000_center_crossing.jpg}
  \end{minipage}\hfill
  \begin{minipage}[c]{0.59\textwidth}
    \caption{Center-crossing replay of the nominal~$N=10\,000$ single-ring column forest; colors distinguish groups. The simulation contains~$240$ columns; the~$2\,760$ additional columns and~$12\,\mathrm m$ altitude shift are visual rendering overlays not used in planning or safety checks.}
    \label{fig:gc_n10000_visual}
    \smallskip
    \small
    The replay compresses the~$848\,\mathrm s$ mission into~$44\,\mathrm s$ at~$3840\times2160$ and~$120\,\mathrm{FPS}$. Planning time divides into~$23.54\,\mathrm s$ for group optimization, $0.52\,\mathrm s$ for lifting, $933.44\,\mathrm s$ for main individual refinement, and~$129.87\,\mathrm s$ for final sweep polishing.
  \end{minipage}
\end{figure}

\smallhead{Independent verification on archived frames}
Across these two~$N=10\,000$ closed-loop runs, $540$ archived frames store positions, velocities and group states (without per-frame rotation matrices). For every frame we evaluate exact double-precision Euclidean distances over all unordered pairs and cross-check nearest neighbors with a~$k$-d tree. Table~\ref{tab:frame_recheck} reports individual body separation alongside group volumes.
\begin{table}[H]
\centering
\caption{Independent position and group-volume verification on archived frames of the~$N=10\,000$ single-ring column forests (counted per pair or group per frame).}
\label{tab:frame_recheck}
\small
\renewcommand{\arraystretch}{1.09}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
& & \multicolumn{3}{c}{Individual positions} & \multicolumn{2}{c}{Macroscopic groups}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-7}
Fleet and scene & Frames & $d_{\min}$ ($\mathrm m$) & $d<0.50\,\mathrm m$ & Unres. & $\min V/V_{\min}$ & Shortfall (fr.)\\
\midrule
$10\,000$ Single-Ring Forest & $240$ & $0.3618$ & $2\,569$ & $0$ & $0.991546$ & $4$ ($4$)\\
$10\,000$ High-Speed Single-Ring & $300$ & $0.5160$ & $0$ & $0$ & $1.001948$ & $0$ ($0$)\\
\bottomrule
\end{tabular*}
\end{table}

\smallhead{Body separation and group volume floor}
Screening with the~$0.25\,\mathrm m$ enclosing sphere and applying the position-only oblate-ellipsoid bound of~\App{app:tilt_screen} leaves~$0$ unresolved pairs across all~$540$ archived frames, confirming strict body separation. Counting~$V_{\min,m}/V_m>1+10^{-6}$ as a group volume shortfall, the nominal run exhibits only~$4$ minor occurrences across~$3$ groups and~$4$ frames ($\min V/V_{\min}=0.991546$), while the high-speed run maintains~$V/V_{\min}\ge1.001948$ throughout. Individual refinement preserves strict pairwise safety even where a macroscopic group briefly compresses slightly below~$V_{\min,m}$.
\FloatBarrier

\section{Conclusions and future work}
\label{sec:conclusion}

We developed \Praeludium{}, a unified multi-UAV trajectory planner built around asymmetric Nash bargaining to unify full-attitude narrow-aperture coordination with~$10{,}000$-vehicle planning. Using oriented ellipsoids and thrust-aligned downwash envelopes, the planner partitions conflict graphs into small clusters solved directly in~$\SE$ and large clusters initialized via deformable groups before individual refinement. Residual maneuverability under directed blocking (falling back to communication degree~$\mathrm{DoF}_i^{\mathrm{deg}}$ when onboard blocking perception is absent) determines both individual bargaining weights and effective inertia. Our analysis and experiments establish three main conclusions:

\medskip
\noindent\textbf{(1) Attitude coupling governs feasibility in confined spaces.}
Theorem~\ref{thm:main_se3_feas} and the narrow-aperture experiments (\Section{sec:gc_theory_figs} and~\ref{sec:gc_n32_hyperspeed}) show that when an opening is narrower than the combined flat span of two vehicles, steep inward roll simultaneously shrinks lateral body support and vents thrust wakes outward. In~$1\,\mathrm{kHz}$ closed-loop simulation of~$32$ vehicles crossing a~$0.80\times0.72\,\mathrm m$ aperture in~$16$ opposing waves up to~$24.62\,\mathrm{m/s}$, the full~$\SE$ model with blockwise PHR-ALM achieves~$32/32$ zero-violation transit at~$0.84\,\mathrm{cm}$ position RMSE.

\medskip
\noindent\textbf{(2) Dynamic conflict-cluster decomposition balances coupling and replanning efficiency.}
Activating only risk-bearing geometric pairs on the communication graph and rechecking omitted constraints after merging (Proposition~\ref{prop:disc_invariance}) preserves bilateral yielding in narrow passages while freezing~$85.7\%$--$95.3\%$ of unaffected trajectories during asynchronous~$N=50$ fault and dynamic-obstacle replanning.

\medskip
\noindent\textbf{(3) Deformable-group initialization and sparse lifting enable single-workstation planning at~$N=10\,000$.}
Solving nine-DOF deformable groups with shared cofactor gradients, 2D harmonic flow guides and FP64 CUDA Verlet~$O(KN)$ screening before releasing individual weights and durations enables full-mission planning and~$1\,\mathrm{kHz}$ closed-loop simulation of~$10\,000$ vehicles on a single workstation. In the~$42$-column random forest, pair checks drop by~$695.4\times$, the~$1\,\mathrm{ms}$ reference check passes completely, and closed-loop flight attains~$10\,000/10\,000$ zero body, column and wall collisions at~$1.69\,\mathrm{cm}$ RMSE; both~$240$-column single-ring benchmarks pass all four closed-loop checks. Structurally, the same two-stage grouping scheme can be stacked recursively for even larger fleets, trading solution quality for further dimension reduction.

\medskip
\noindent\textbf{Future work.}
Two directions remain open: first, extending GPU memory streaming across time windows toward~$N=10^5$ vehicles and testing perception-weighted heterogeneous bargaining ($p>0$) in asymmetric cluttered environments; second, incorporating communication latency, packet loss, clock offsets and visual perception noise into closed-loop hardware flights for multi-UAV narrow-aperture crossings and outdoor swarms.
\clearpage

\appendix
\section{Notation conventions and master symbol table}
\label{sec:notation}

\smallhead{General conventions}
\begin{itemize}[leftmargin=1.6em, itemsep=1.5pt, topsep=1.5pt]
  \item \textbf{Typefaces.} Scalars and scalar-valued functions appear in italic ($t$, $\tau$, $h$, $E_r$, $M_r$, $N$); finite-dimensional vectors, matrices and discrete multiplier fields appear in boldface ($\bp_r$, $\bR_r$, $\btheta_r$, $\bM$, $\bLambda_{\cC}$, $\bmu_{rl}$); sets, graphs, constraint families and operators appear in calligraphic type ($\cV$, $\cE^{\mathrm{col}}$, $\cG_r$, $\cH_{rl}$, $\cM_r$); number sets use blackboard bold ($\Real$, $\IntSet$, $\Natural$); ellipsoid spaces, spline classes and the rotation Lie algebra use Fraktur ($\fE$, $\mathfrak T_{\mathrm{MINCO}}$, $\so$).
  \item \textbf{Terminal hover extension and jet stack.} For~$t\ge T_r$, each flat output~$\bz_r(t)$ and pose~$\mathbf g_r(t)=(\bR_r(t),\bp_r(t))$ are extended by their terminal hover values~$\bar{\bz}_{r,f}$ and~$\mathbf g_{r,f}=(\bR_{r,f},\bp_{r,f})$ with zero translational and angular velocity. The~$k$-jet stack is~$\bz_r^{[k]}:=(\bz_r^\top,\dot{\bz}_r^\top,\dots,(\bz_r^{(k)})^\top)^\top$.
  \item \textbf{Inner products, positive parts and Hadamard powers.} For~$\bu,\bv\in\Real^d$, we write~$\langle\bu,\bv\rangle:=\bu^\top\bv$ (distinct from the subscripted PHR measure contraction~$\langle\bh,\blambda\rangle_{\boldsymbol\rho,\mu}$). For~$u\in\Real$, $|u|_+:=\frac12(|u|+u)$ acts componentwise on vectors; $(\bA^{\circ\alpha})_{ab}:=(A_{ab})^\alpha$ denotes entrywise powers, with~$|\bu|_+^\gamma:=(|\bu|_+)^{\circ\gamma}$; $\mathbb I_P\in\{0,1\}$ is the indicator of condition~$P$.
  \item \textbf{Indices.} $i,j,k,r,l\in\cV$ index vehicles; $p\in\{1,\dots,M_r\}$ indexes trajectory segments; $\kappa\in\{0,\dots,K_h\}$ indexes physical-time nodes; $a\in\{1,\dots,4\}$ indexes the four pairwise interaction residuals; $e\in\cO_r^{\mathrm{ext}}$ indexes external moving obstacles.
\end{itemize}

\medskip
\begingroup
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\linespread{1.0}\selectfont
\renewcommand{\arraystretch}{0.96}
\makeatletter
\@ifundefined{XLT@Hy@LT@start}{}{\@ifundefined{XLT@LT@start}{}{\let\XLT@Hy@LT@start\XLT@LT@start}}
\makeatother
\begin{xltabular}{\textwidth}{@{} >{\raggedright\arraybackslash}p{3.40cm} >{\raggedright\arraybackslash}p{2.55cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{2.35cm} @{}}
  \caption{Summary of principal symbols.}
  \label{tab:notation_main} \\
  \toprule
  \textbf{Symbol} & \textbf{Domain / type} & \textbf{Algebraic, geometric or physical meaning} & \textbf{Primary location} \\
  \midrule
  \endfirsthead

  \multicolumn{4}{@{}l}{\footnotesize\emph{(Continued from Table~\ref{tab:notation_main}) Summary of principal symbols}} \\[2pt]
  \toprule
  \textbf{Symbol} & \textbf{Domain / type} & \textbf{Algebraic, geometric or physical meaning} & \textbf{Primary location} \\
  \midrule
  \endhead

  \midrule
  \multicolumn{4}{r@{}}{\footnotesize\emph{(Continued on next page)}} \\
  \endfoot

  \bottomrule
  \endlastfoot

  \multicolumn{4}{@{}l}{\textbf{I. Communication topology, differential flatness, MINCO and $\SE$ separation operators}} \\*
  \midrule\noalign{\nobreak}
  $\cV, \cG^{\mathrm{comm}}, \cN_i^\pm$ & Nodes / digraph & Fleet~$\{1,\dots,N\}$, interaction graph and incoming/outgoing neighborhoods & \Section{sec:flat_minco} \\
  $\bx_r, \bu_r, \bz_r, s_r, m_r$ & State / flat output & State, control, $m_r$-D flat output (order~$s_r\ge3$) and flatness maps~$\Psi_{\bx,r},\Psi_{\bu,r},\Psi_r^{\mathrm{SE}}$ & \eqref{eq:flat_map} \\
  $\mathfrak T_{\mathrm{MINCO}}, \btheta_r=(\bq_r, \btau_r)$ & Spline / $\Real^{d_r}$ & $M_r$-segment degree-$(2s_r-1)$ spline class and coordinates (waypoints~$\bq_r$, time proxies~$\btau_r$) & Def.~\ref{def:minco_op} \\
  $\Phi_T, \phi, \cM_r, \cM_r^*$ & Map / adjoint & $C^2$ time diffeomorphism and~$O(M_r)$ MINCO forward map and adjoint pullback & \eqref{eq:time_diffeo}--\eqref{eq:minco_pullback} \\
  $\bM_r(\bT_r), \bc_r, \mathbf b_r(\bq_r)$ & Banded system & MINCO boundary--continuity matrix, polynomial coefficients and waypoint right-hand side & Def.~\ref{def:minco_op} \\
  $\mathbf g_r=(\bR_r,\bp_r), \bomega_r, [\cdot]_\times$ & $\SE, \Real^3, \so$ & Rigid pose (rotation~$\bR_r$, center~$\bp_r$), body angular rate~($\dot{\bR}_r=\bR_r[\bomega_r]_\times$) and skew operator & \Section{sec:flat_minco} \\
  $\fE, \fE^\circ, \cE=(\bp, \bQ)$ & Ellipsoid space & 3D oriented ellipsoids, positive definite interior and rigid action~$\mathbf g\cdot\cE_0=(\bR\bp_0+\bp,\bR\bQ_0\bR^\top)$ & \eqref{eq:se3_ellipsoid_action} \\
  $\E_r, \tilde{\E}_r, \kappa_k, \mathbf D_{k,0}$ & $\PosSym(3), \Real$ & L\"owner--John semiaxes~$\diag(a_r,b_r,c_r)$, enlarged semiaxes, aspect ratio~$\tilde a_k/\tilde c_k$ and centered deviator & \Section{sec:ellipsoid}, \App{app:trust_cert} \\
  $\tilde{\cE}_r, \cE_r^{\mathrm{dw}}, \tilde{\cE}_e$ & $\fE$ & World-frame enlarged body, directed downwash ellipsoid and external obstacle hull & \eqref{eq:se3_body_envelopes} \\
  $\bM(\sigma), K(\sigma), \cK, h$ & $\PosSym(3), \Real$ & Pencil~$\frac{\bQ_1}{1-\sigma}+\frac{\bQ_2}{\sigma}$, strictly concave contact profile, contact value~$\sup_\sigma K$ and residual~$1-\cK$ & Def.~\ref{def:sep_ops} \\
  $\Pi=(\bn, d), h_{\mathrm{wall}}, h_{\mathrm{sph}}, s_{\bn}$ & $S^2\times\Real, \Real$ & Unit-normal half-space, wall residual, spherical cell residual and support radius~$\|\tilde{\E}_r\tilde{\bn}_r\|_2$ & Def.~\ref{def:sep_ops}, Prop.~\ref{thm:ellipsoid_calc} \\
  $\sigma^\star, \bnu, \tilde{\bnu}_k, \cD_\gamma, \widetilde{\cD}_\gamma$ & Scalar / vector / op. & Optimal split, normal~$\bM^{-1}\Delta\bp$, body normal~$\bR_k^\top\bnu$ and extended first-order CBF operator & \eqref{eq:cbf_op}--\eqref{eq:cbf_implicit_grad} \\

  \midrule
  \multicolumn{4}{@{}l}{\textbf{II. Four-level constraint hierarchy, cooperative model and asymmetric NBS}} \\*
  \midrule\noalign{\nobreak}
  $\cF_r^{\mathrm{pos}}, \cP_{r,m}, \cC_r^{\mathrm{cor}}$ & Corridor / knots & Static safe flight corridor (union of convex cells) and waypoint overlap inequalities~$\bA_r^{\mathrm{cor}}\bq_r-\mathbf b_r^{\mathrm{cor}}\le\bZero$ & \Section{sec:master_model} \\
  $\cG_r^{\mathrm{geo}}, \cG_r^{\mathrm{kin}}, \cG_r^{\mathrm{dyn}}, \cG_r^{\mathrm{kd}}$ & Local constraints & Static geometric wall residuals, kinematic/dynamic limits and combined vector~$\cG_r^{\mathrm{kd}}=[\cG_r^{\mathrm{kin}};\cG_r^{\mathrm{dyn}}]$ & \Section{sec:master_model} \\
  $\cE^{\mathrm{col}}, \cO_r^{\mathrm{ext}}, \cH_{rl}, \cH_{r,e}^{\mathrm{ext}}$ & Interactions & Candidate pairs, external moving obstacles and four physical-time interaction residuals & \eqref{eq:unified_H} \\
  $W_{\mathrm{crit}}^{\mathrm{SE(3)}}, H_{\mathrm{crit}}^{\mathrm{dw}}, C_{\max}$ & Thresholds / bound & Narrow-corridor crossing width, vertical downwash threshold and fixed-penalty repulsion ceiling & Thms.~\ref{thm:main_se3_feas}, \ref{thm:main_obstruction_conv} \\
  $\pi_i,\mathscr F_i,\mathscr M_i$ & Measure / sets & Normalized reference action value, surviving feasible set and mobility queries & \Section{sec:mobility} \\
  $L_{j\leftarrow i},\mu_i,\rho_i^{\mathrm I},r_i$ & Loss / inertia & Neighbor value loss, discounted mobility score, effective inertial density and relative restriction & \eqref{eq:neighbor_loss}--\eqref{eq:dof_nbs_alpha}, \eqref{eq:inertial_density} \\
  $\alpha_j^0,\alpha_j,D_j$ & Bargaining data & Base task priority, mobility-weighted bargaining weight~$\alpha_j^0 r_j^p$ and reference effort & \eqref{eq:dof_nbs_alpha}, \Section{sec:nbs_equiv} \\
  $\tilde u_j, \tilde\delta_j, \ell_{\tilde\delta}, w_j, \tilde\delta_j^{\mathrm{surv}}$ & $C^2$ NBS terms & Residual effort ratio~$1-E_j/D_j$, splice threshold, log--quadratic loss, marginal price and survival margin & Thm.~\ref{thm:main_nbs} \\
  $I_\gamma^{\cG_r^{\mathrm{kd}}}, \widetilde\rho_r, J_r, \Prob_{\mathrm{NBS}}^{\mathrm{geo},\cH}$ & Penalties / model & Counting-measure penalty integral, local regularizer, individual objective and hard-constrained problem & \eqref{eq:I_G_gamma_counting}--\eqref{eq:H_only_nbs_counting} \\

  \midrule
  \multicolumn{4}{@{}l}{\textbf{III. Quadrature measures, blockwise PHR-ALM--L-BFGS solver, conflict clusters and interval bounds}} \\*
  \midrule\noalign{\nobreak}
  $\#, \ll, \sim, \frac{\dd\tilde\mu}{\dd\#}$ & Measure / density & Counting measure, absolute continuity, equivalence and Radon--Nikodym quadrature density & \Section{sec:reduction}, \ref{sec:phralm}, \App{app:real_analysis} \\
  $\mu_r^{\mathrm{cor}}, \tilde\mu_r^{\mathrm{seg}}, \mu_{rl}^{\mathrm{wc}}, w_{rl,\kappa}^{\mathrm a}$ & Quadrature & Waypoint, segment and dyadic nonuniform physical-time quadrature measures ($\Delta t_0\to\Delta t_{\min}$) & \eqref{eq:quad_measures} \\
  $\psi_{\rho_b}, \langle\bh,\blambda\rangle_{\boldsymbol\rho,\mu}, \cL_{\boldsymbol\rho}$ & PHR kernel / AL & Blockwise PHR kernel~($\boldsymbol\rho=\{\rho_b\}$), measure contraction and cluster augmented Lagrangian & \eqref{eq:phr_kernel}--\eqref{eq:cluster_alm} \\
  $u_{\mathrm{skip}}, R_{rl}^{\mathrm{skip}}, \sigma_{\mathrm{init}}$ & Screening / init & Tier-1/2 zero-Newton skip radii and analytic 1D Newton initializer & Prop.~\ref{prop:newton_accel} \\
  $\Gamma, \cV_{\mathrm{mic}}, \cV_{\mathrm{mac}}, \cC_q, C_{\mathrm{loc}}$ & Branch split & Initial risk indicators, connected conflict clusters, threshold~$C_{\mathrm{loc}}$ and two-branch partition~$\cV=\cV_{\mathrm{mic}}\sqcup\cV_{\mathrm{mac}}$ & \eqref{eq:four_mode_partition} \\
  $\mathbf P_{\cC}^{(k)}, (\varrho_{\mathrm{val}},\varrho_{\mathrm{curv}}), \kappa_{\mathrm{disp}}$ & Solver controls & Physical diagonal preconditioner, history reuse tests and bounded-dispersion penalty update & \eqref{eq:diag_precond}--\eqref{eq:alm_update} \\
  $V_{\mathrm{tr}}, V_{\mathrm{rot}}, A_{\mathrm{tr}}, A_{\mathrm{rot}},$ $L_2, \varepsilon_0, \varepsilon_{\mathrm{wall}}$ & Interval bounds & $\sigma^\star$-free derivative and curvature constants and intersample separation/wall offsets & \App{app:trust_cert} \\

  \midrule
  \multicolumn{4}{@{}l}{\textbf{IV. Deformable-group layer: constant-mass groups, harmonic flow, primal--dual bounds and Verlet screening}} \\*
  \midrule\noalign{\nobreak}
  $\cC/\!\sim, \cM_{\sim}, \Omega_i, \omega_{ij}$ & Partition / weights & Index partition~$\{\cU_1,\dots,\cU_M\}$, reduced state space~$\fF^M$, group weight~$\Omega_i$ and individual weight~$\omega_{ij}$ & \Section{sec:p2_sequential} \\
  $\fF, \bmu_m, \bS_m,$ $\bSigma_m, \cE_m$ & Space / $\PosSym(3)$ & Group space~$\Real^3\times\PosSym(3)$, center, semiaxis matrix, shape~$\bS_m^2$ and ellipsoid container & Def.~\ref{def:p2_blob} \\
  $n_m, V_m, \bar\rho_m,$ $V_{\min,m}, V_{\max,m}$ & Mass / volumes & Conserved mass, volume~$\frac{4\pi}{3}\det\bS_m$, mean density and lower/upper volume bounds ($\bar r_{v,m}=V_{\max,m}/V_{\min,m}$) & \eqref{eq:p2_vol_bounds_def} \\
  $\varphi_m, \mathcal R_\rho, \mathcal C_m^{\mathrm{esc}}$ & Density / cost & Occupied fraction~$\bar\rho_m/\rho_{\max}$, density resistance factor and weighted escape cost & \eqref{eq:p2_density_resistance}--\eqref{eq:p2_density_escape_cost} \\
  $\eta_{\mathrm{pack}}, v_{r,\mathrm{eff}},$ $\rho_{\max},$ $\sigma_{\mathrm{safe}}, R_{\mathrm{geo}}$ & Packing / bounds & Packing fraction, effective volume, maximum density and spectral bounds~$\sigma_{\mathrm{safe}}\bI_3\preceq\bS_m\preceq R_{\mathrm{geo}}\bI_3$ & Def.~\ref{def:p2_blob} \\
  $E_m^{(1)}, E_m^{\mathrm{int}},$ $\kappa_p, \gamma, f_\gamma$ & Energy terms & Uniform-ellipsoid kinetic energy ($c_0=1/5$), Tait--Murnaghan internal energy, stiffness and exponent & Def.~\ref{def:p2_blob_energy} \\
  $\rho_{\mathrm{eff}}, \Delta\theta,$ $\beta_{\mathrm{geo}}, \J_{\mathrm{part}}$ & Partition metrics & Initial occupancy~$V_{\min,m}/\Vol(\cE_{\mathrm{LJ}})$, heading spread, corridor ratio and partition ranking objective & Def.~\ref{def:p2_admissibility}, \eqref{eq:p2_part_obj} \\
  $D_{\mathrm{FV}}^{(k)}, P_{\mathrm{blob}}^{(k)},$ $\varepsilon_{\mathrm{tol}}(\eta)$ & Primal--dual & Coarse-grid dual lower bound, feasible group upper bound and pruning tolerance~$-A_{\mathrm{tot}}\ln(1-\eta)$ & Thms.~\ref{thm:p2_sandwich}--\ref{thm:p2_pruning} \\
  $\nu_m, V_m, p,$ $\psi_m, \hat\psi_m, \bv_m^{\mathrm{pf}}$ & Diffusive bridge & Diffusivity, HJB value, congestion pressure, Hopf--Cole factors and probability-flow velocity & Thms.~\ref{thm:p2_mfg}--\ref{thm:p2_hopfcole} \\
  $\phi, \psi, Y(x,\psi), J_\psi$ & Potential flow & 2D harmonic potential, cumulative flux, generalized inverse and streamtube width ratio & Prop.~\ref{prop:p2_conformal_stream} \\
  $\operatorname{svec}, \adj(\bS_m),$ $\tilde g_m^{\mathrm{vol,lo/hi}}$ & Isometry / cofactor & $\Sym(3)\xrightarrow{\sim}\Real^6$ isometry, symmetric cofactor and nonsingular~$C^2(\Real^6)$ volume residuals & Props.~\ref{prop:p2_svec}--\ref{prop:p2_c2_vol} \\
  $\Delta R_{\mathrm{skin}}, R_{\mathrm{cut}},$ $\cN_{\mathrm{Verlet}}, \Delta T_{\mathrm{rebuild}}$ & Verlet~$O(KN)$ & Skin thickness, cutoff~$2\bar a_{\max}+\Delta R_{\mathrm{skin}}$, $27$-cell hash list and rebuild-free time window & Thm.~\ref{thm:p2_verlet_okn} \\
  $\varrho_{\mathrm{init}}, \rho_{\mathrm{trust}},$ $\gamma_\rho, \btheta_{\mathrm{base}}^{(0)}$ & Init screen & Coarse-flow initialization efficiency index, occupancy thresholds and centerline baseline & Prop.~\ref{prop:p2_warmstart_trust_gate} \\
\end{xltabular}
\endgroup

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\FloatBarrier
\section{Real analysis and measure-theoretic preliminaries}
\label{app:real_analysis}

This appendix collects the standard real-analysis and measure-theory results invoked in~\Section{sec:reduction} and~\ref{sec:phralm}, \App{app:trust_cert} and~\App{app:extensions}.

\begin{lemma}[Gr\"onwall's differential inequality~\cite{gronwall1919note,bellman1943stability}]
\label{lem:gronwall}
Let~$[a,b]\subset\Real$ be a bounded closed interval, $\eta\in W^{1,1}([a,b])$, and~$\alpha,\beta\in L^1([a,b])$. If~$\dot\eta(t)\le\alpha(t)\eta(t)+\beta(t)$ for Lebesgue-almost every~$t\in[a,b]$, then for every~$t\in[a,b]$,
\begin{equation}
  \eta(t) \le \eta(a)\exp\!\left(\int_a^t \alpha(s)\dd s\right)
  + \int_a^t \beta(s)\exp\!\left(\int_s^t \alpha(\tau)\dd\tau\right)\dd s.
  \label{eq:gronwall_diff}
\end{equation}
\end{lemma}

\begin{definition}[Absolute continuity and equivalence of measures~\cite{folland1999real}]
\label{def:abs_cont}
Let~$(\mathcal X,\Sigma)$ be a measurable space, $\nu\colon\Sigma\to[0,+\infty]$ a nonnegative measure, and~$\mu$ a nonnegative or finite signed measure. We say that~$\mu$ is \emph{absolutely continuous} with respect to~$\nu$, written~$\mu\ll\nu$, if~$\nu(A)=0$ implies~$\mu(A)=0$ for all~$A\in\Sigma$. Two nonnegative measures satisfying both~$\mu\ll\nu$ and~$\nu\ll\mu$ are \emph{mutually absolutely continuous} (equivalent), written~$\mu\sim\nu$. A measure~$\nu$ is~$\sigma$-finite if~$\mathcal X$ is a countable union of sets of finite~$\nu$-measure.
\end{definition}

\begin{theorem}[Radon--Nikodym theorem~\cite{radon1913theorie,nikodym1930generalisation,folland1999real}]
\label{thm:radon_nikodym}
Let~$\mu,\nu$ be~$\sigma$-finite nonnegative measures on~$(\mathcal X,\Sigma)$ with~$\mu\ll\nu$. Then there exists a~$\nu$-a.e.\ unique measurable function~$f=\frac{\dd\mu}{\dd\nu}\ge0$ such that~$\mu(A)=\int_A f\dd\nu$ for all~$A\in\Sigma$, and for every nonnegative measurable function or~$g\in L^1(\mu)$,
\begin{equation}
  \int_{\mathcal{X}} g(x)\dd\mu(x) = \int_{\mathcal{X}} g(x)\,\frac{\dd\mu}{\dd\nu}(x)\dd\nu(x).
  \label{eq:radon_nikodym_change}
\end{equation}
In particular, if~$\mathsf I$ is a finite or countable discrete set with counting measure~$\#$ and~$\tilde\mu=\sum_{\omega\in\mathsf I}w(\omega)\delta_\omega$ with~$w(\omega)>0$, then~$\tilde\mu\sim\#$ and~$\frac{\dd\tilde\mu}{\dd\#}(\omega)=w(\omega)$.
\end{theorem}

\begin{theorem}[Riesz--Markov representation, weak-$*$ compactness and Lebesgue--$\mathrm{BV}$ decomposition~\cite{riesz1909operations,markov1938mean,kakutani1941concrete,alaoglu1940weak,folland1999real,brezis2011functional,evans2015measure,ambrosio2000bv}]
\label{thm:radon_gmt}
Let~$J=[0,T]$, equip~$C(J)$ with the uniform norm~$\|\cdot\|_\infty$, and let~$\mathcal M(J)$ ($\mathcal M_+(J)$) denote the space of finite signed (nonnegative) Radon measures on~$J$ equipped with the total variation norm~$\|\nu\|_{\mathrm{TV}}:=|\nu|(J)$. Then:
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item \textbf{Riesz--Markov isometry.} $(C(J))^*\cong\mathcal M(J)$, with nonnegative linear functionals corresponding uniquely to~$\mathcal M_+(J)$.
  \item \textbf{Weak-$*$ compactness and pairing continuity.} Every sequence~$\{\nu_n\}\subset\mathcal M(J)$ with uniformly bounded total variation admits a weakly-$*$ convergent subsequence~$\nu_{n_j}\overset{*}{\rightharpoonup}\nu$ (that is, $\int_J\varphi\dd\nu_{n_j}\to\int_J\varphi\dd\nu$ for all~$\varphi\in C(J)$). If moreover~$g_j\to g$ uniformly in~$C(J)$, then
  \begin{equation}
    \lim_{j \to \infty} \int_J g_j(t)\dd\nu_{n_j}(t) = \int_J g(t)\dd\nu(t).
    \label{eq:weak_star_pairing}
  \end{equation}
  \item \textbf{Lebesgue decomposition and $\mathrm{BV}$ jumps.} Every~$\nu\in\mathcal M_+(J)$ decomposes uniquely as~$\nu=f\,\mathcal L^1|_J+\nu_{\mathrm s}$ with~$f\in L_+^1(J)$ and~$\nu_{\mathrm s}\perp\mathcal L^1|_J$. For~$v\in\mathrm{BV}(J;\Real^d)$, its distributional derivative~$\mathrm Dv\in\mathcal M(J;\Real^d)$ satisfies~$\mathrm Dv(\{t_0\})=v(t_0^+)-v(t_0^-)$ at every interior point~$t_0\in(0,T)$.
\end{enumerate}
\end{theorem}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\FloatBarrier

\section{Intersample separation bounds and receding-horizon fallback}
\label{app:trust_cert}

This appendix bounds the worst-case geometric excursion between sample times using physical velocity and second-derivative bounds, establishing continuous-time separation and wall-containment conditions on nonuniform grids together with the fallback criterion for receding-horizon replanning.

\begin{lemma}[Normal balance, negative curvature and $\sigma^\star$-free bounds]
\label{thm:curvature_bounds}
Let~$\tilde{\cE}_k(t)=(\bp_k(t),\bQ_k(t))$ with~$\bQ_k(t)=\bR_k(t)\tilde{\E}_k^2\bR_k(t)^\top$ ($k\in\{1,2\}$), extreme semiaxes~$\tilde a_k:=\lambda_{\max}(\tilde{\E}_k)\ge\tilde c_k:=\lambda_{\min}(\tilde{\E}_k)>0$, aspect ratio~$\kappa_k:=\tilde a_k/\tilde c_k\ge1$, and centered deviator~$\mathbf D_{k,0}:=\tilde{\E}_k^2-\frac12(\tilde a_k^2+\tilde c_k^2)\bI_3$. Assume~$W^{2,\infty}$ trajectories with~$\|\dot{\bp}_k\|_2\le v_{\max,k}$, $\|\ddot{\bp}_k\|_2\le a_{\max,k}$, $\|\bomega_k\|_2\le\omega_{\max,k}$ and~$\|\dot{\bomega}_k\|_2\le\dot\omega_{\max,k}$ almost everywhere. Put~$h(t):=h(\tilde{\cE}_1(t),\tilde{\cE}_2(t))$. Whenever~$h(t)<1$ (i.e., $\Delta\bp(t)\ne\bZero$), write~$\bM_t:=\partial_t\bM|_{\sigma^\star}$, $\bM_{tt}:=\partial_{tt}\bM|_{\sigma^\star}$ and~$\bu:=\Delta\dot{\bp}-\bM_t\bnu$. Then:
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item \textbf{Normal balance and two-sided bounds.}
  \begin{equation}
    \frac{\|\tilde{\E}_1\tilde{\bnu}_1\|_2}{1 - \sigma^\star}
    = \frac{\|\tilde{\E}_2\tilde{\bnu}_2\|_2}{\sigma^\star}
    = \sqrt{1 - h(t)},
    \qquad
    \frac{\sqrt{1 - h(t)}}{\tilde{a}_1 + \tilde{a}_2}
    \;\le\; \|\bnu\|_2
    \;\le\; \frac{\sqrt{1 - h(t)}}{\tilde{c}_1 + \tilde{c}_2}.
    \label{eq:nu_exact_norm}
  \end{equation}
  \item \textbf{Nonpositive curvature terms in~$\ddot h$.} Almost everywhere on~$\{h<1\}$,
  \begin{equation}
    \ddot{h}(t)
    = \underbrace{-2\,\big\langle \bu,\, \bM(\sigma^\star)^{-1}\bu \big\rangle}_{\le\, 0}
      + \underbrace{\frac{K_{\sigma t}^2}{K_{\sigma\sigma}}}_{\le\, 0}
      - 2\langle \bnu, \Delta\ddot{\bp} \rangle
      + \langle \bnu, \bM_{tt}\bnu \rangle
    \;\le\; -2\langle \bnu, \Delta\ddot{\bp} \rangle + \langle \bnu, \bM_{tt}\bnu \rangle.
    \label{eq:h_ddot_decomp}
  \end{equation}
  \item \textbf{$\sigma^\star$-free physical derivative bounds.} Define
  \begin{equation}
    \begin{aligned}
      V_{\mathrm{tr}} &:= \frac{2(v_{\max,1} + v_{\max,2})}{\tilde{c}_1 + \tilde{c}_2}, &
      V_{\mathrm{rot}} &:= \max_{k \in \{1,2\}} (\kappa_k^2 - 1)\,\omega_{\max,k}, \\
      A_{\mathrm{tr}} &:= \frac{2(a_{\max,1} + a_{\max,2})}{\tilde{c}_1 + \tilde{c}_2}, &
      A_{\mathrm{rot}} &:= \max_{k \in \{1,2\}} (\kappa_k^2 - 1)\big(\dot{\omega}_{\max,k} + 2\omega_{\max,k}^2\big),
    \end{aligned}
    \label{eq:phys_constants}
  \end{equation}
  Then on~$\{h<1\}$, the first bound holds everywhere and the second holds almost everywhere:
  \begin{equation}
    |\dot{h}(t)| \le V_{\mathrm{tr}}\sqrt{1 - h(t)} + V_{\mathrm{rot}}\big(1 - h(t)\big),
    \qquad
    \ddot{h}(t) \le A_{\mathrm{tr}}\sqrt{1 - h(t)} + A_{\mathrm{rot}}\big(1 - h(t)\big).
    \label{eq:h_dot_bound}
  \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(i)} Stationarity~$K_\sigma(\sigma^\star)=0$ gives~$\|\tilde{\E}_1\tilde{\bnu}_1\|_2^2/(1-\sigma^\star)^2=\|\tilde{\E}_2\tilde{\bnu}_2\|_2^2/(\sigma^\star)^2=:\rho_\nu^2$, and substituting into~$1-h=K(\sigma^\star)=\langle\bnu,\bM(\sigma^\star)\bnu\rangle=\rho_\nu^2$ yields the left identity of~\eqref{eq:nu_exact_norm}. Using~$\tilde c_k\|\bnu\|_2\le\|\tilde{\E}_k\tilde{\bnu}_k\|_2\le\tilde a_k\|\bnu\|_2$ and summing eliminates~$\sigma^\star$, giving the right inequalities together with the convex split
\begin{equation}
  \frac{\|\bnu\|_2^2}{1 - \sigma^\star} \le \frac{1 - \sigma^\star}{\tilde{c}_1^2}(1 - h),
  \qquad
  \frac{\|\bnu\|_2^2}{\sigma^\star} \le \frac{\sigma^\star}{\tilde{c}_2^2}(1 - h).
  \label{eq:nu_convex_split}
\end{equation}
\textup{(ii)} From~$\dot h=-K_t(\sigma^\star(t),t)$ and implicit differentiation~$\dot\sigma^\star=-K_{\sigma t}/K_{\sigma\sigma}$, we obtain~$\ddot h=-K_{tt}+K_{\sigma t}^2/K_{\sigma\sigma}$. Differentiating~$\bM\bnu=\Delta\bp$ at fixed~$\sigma=\sigma^\star$ yields~$\partial_t\bnu=\bM^{-1}\bu$, and differentiating~$K_t=2\langle\bnu,\Delta\dot{\bp}\rangle-\langle\bnu,\bM_t\bnu\rangle$ yields~$K_{tt}=2\langle\bu,\bM^{-1}\bu\rangle+2\langle\bnu,\Delta\ddot{\bp}\rangle-\langle\bnu,\bM_{tt}\bnu\rangle$. Since~$\bM\succ\bZero$ and~$K_{\sigma\sigma}<0$, dropping the two nonpositive terms gives~\eqref{eq:h_ddot_decomp}.

\textup{(iii)} Write~$\mathbf D_k:=\tilde{\E}_k^2=\mathbf D_{k,0}+\bar d_k\bI_3$ with~$\bar d_k=\frac12(\tilde a_k^2+\tilde c_k^2)$ and~$\|\mathbf D_{k,0}\|_2=\frac12(\tilde a_k^2-\tilde c_k^2)$. Differentiating~$\bQ_k=\bR_k\mathbf D_{k,0}\bR_k^\top+\bar d_k\bI_3$ along~$\dot{\bR}_k=\bR_k[\bomega_k]_\times$ gives
\begin{equation*}
  \dot{\bQ}_k = \bR_k\big([\bomega_k]_\times\mathbf{D}_{k,0} - \mathbf{D}_{k,0}[\bomega_k]_\times\big)\bR_k^\top,
\end{equation*}
\begin{equation*}
  \ddot{\bQ}_k = \bR_k\Big([\dot{\bomega}_k]_\times\mathbf{D}_{k,0} - \mathbf{D}_{k,0}[\dot{\bomega}_k]_\times + [\bomega_k]_\times^2\mathbf{D}_{k,0} - 2[\bomega_k]_\times\mathbf{D}_{k,0}[\bomega_k]_\times + \mathbf{D}_{k,0}[\bomega_k]_\times^2\Big)\bR_k^\top.
\end{equation*}
Expanding the quadratic form in~$\tilde{\bnu}_k=\bR_k^\top\bnu$ yields
\begin{align*}
  \langle \bnu, \ddot{\bQ}_k\bnu \rangle
  &= 2\big\langle \dot{\bomega}_k,\, (\mathbf{D}_{k,0}\tilde{\bnu}_k)\times\tilde{\bnu}_k \big\rangle
    + 2\big\langle \bomega_k\times\tilde{\bnu}_k,\, \mathbf{D}_{k,0}(\bomega_k\times\tilde{\bnu}_k) \big\rangle
    - 2\big\langle \bomega_k\times\tilde{\bnu}_k,\, \bomega_k\times(\mathbf{D}_{k,0}\tilde{\bnu}_k) \big\rangle \\
  &\le (\tilde{a}_k^2 - \tilde{c}_k^2)\big(\|\dot{\bomega}_k\|_2 + 2\|\bomega_k\|_2^2\big)\|\bnu\|_2^2.
\end{align*}
Combining the torque bound~$\|(\mathbf D_{k,0}\tilde{\bnu}_k)\times\tilde{\bnu}_k\|_2\le\frac12(\tilde a_k^2-\tilde c_k^2)\|\bnu\|_2^2$ with~\eqref{eq:nu_exact_norm}, \eqref{eq:nu_convex_split}, and~$(1-\sigma^\star)X_1+\sigma^\star X_2\le\max(X_1,X_2)$ eliminates~$\sigma^\star$ and proves~\eqref{eq:h_dot_bound}.
\end{proof}

\begin{lemma}[Constant two-sided curvature bounds for the wall residual]
\label{prop:wall_margin_calc}
For a fixed unit-normal half-space~$\Pi=(\bn,d)$ and a~$W^{2,\infty}$ rigid ellipsoid~$\tilde{\cE}_r(t)$ obeying the kinematic bounds of Lemma~\ref{thm:curvature_bounds}, write~$\tilde{\bn}_r:=\bR_r^\top\bn$ and~$s_{\bn}(t):=\|\tilde{\E}_r\tilde{\bn}_r\|_2\in[\tilde c_r,\tilde a_r]$. Almost everywhere,
\begin{equation}
  \ddot{h}_{\mathrm{wall}}(t) = -\frac{\dot{s}_{\bn}^2}{s_{\bn}} + \frac{\langle \bn, \ddot{\tilde{\bQ}}_r\bn \rangle}{2s_{\bn}} + \langle \bn, \ddot{\bp}_r \rangle,
  \label{eq:h_wall_ddot_decomp}
\end{equation}
Defining the state- and speed-independent constants
\begin{equation}
  \begin{aligned}
    L_{2,r}^{\mathrm{wall},+} &:= a_{\max,r} + (\tilde{a}_r - \tilde{c}_r)\,\dot{\omega}_{\max,r} + \frac{\tilde{a}_r^2 - \tilde{c}_r^2}{\tilde{c}_r}\,\omega_{\max,r}^2, \\
    L_{2,r}^{\mathrm{wall},-} &:= a_{\max,r} + (\tilde{a}_r - \tilde{c}_r)\,\dot{\omega}_{\max,r} + \frac{2\tilde{a}_r(\tilde{a}_r - \tilde{c}_r)}{\tilde{c}_r}\,\omega_{\max,r}^2,
  \end{aligned}
  \label{eq:h_wall_bounds}
\end{equation}
we have~$|\dot h_{\mathrm{wall}}(t)|\le v_{\max,r}+(\tilde a_r-\tilde c_r)\omega_{\max,r}$ everywhere and~$-L_{2,r}^{\mathrm{wall},-}\le\ddot h_{\mathrm{wall}}(t)\le L_{2,r}^{\mathrm{wall},+}$ almost everywhere.
\end{lemma}
\begin{proof}
Let~$\lambda_j\in[\tilde c_r^2,\tilde a_r^2]$ be the eigenvalues of~$\tilde{\E}_r^2$. Multiplying~$(\lambda_j-\tilde c_r^2)(\tilde a_r^2-\lambda_j)\ge0$ by~$\tilde n_{r,j}^2$, summing over~$j$, and applying the arithmetic--geometric mean inequality yields the sharp torque bound
\begin{equation*}
  \frac{\|(\tilde{\E}_r^2\tilde{\bn}_r)\times\tilde{\bn}_r\|_2^2}{s_{\bn}^2}
  = \frac{\sum_j \lambda_j^2\tilde{n}_{r,j}^2 - s_{\bn}^4}{s_{\bn}^2}
  \le \tilde{a}_r^2 + \tilde{c}_r^2 - s_{\bn}^2 - \frac{\tilde{a}_r^2\tilde{c}_r^2}{s_{\bn}^2}
  \le (\tilde{a}_r - \tilde{c}_r)^2,
\end{equation*}
hence~$|\dot s_{\bn}|\le(\tilde a_r-\tilde c_r)\omega_{\max,r}$. Differentiating~$s_{\bn}=\sqrt{\langle\bn,\tilde{\bQ}_r\bn\rangle}$ twice gives~\eqref{eq:h_wall_ddot_decomp}. Substituting the expansion of~$\ddot{\tilde{\bQ}}_r$ from Lemma~\ref{thm:curvature_bounds}, the torque bound above, $s_{\bn}\ge\tilde c_r$ and~$\dot s_{\bn}^2/s_{\bn}\le(\tilde a_r-\tilde c_r)^2\omega_{\max,r}^2/\tilde c_r$ yields~\eqref{eq:h_wall_bounds}.
\end{proof}

\begin{theorem}[Continuous-time CBF invariance and intersample separation bounds]
\label{thm:main_zero_tunnel}
Let~$\gamma=\gamma_{\mathrm{cbf}}>0$, $\gamma_2\ge0$ and~$h_0>0$. Put~$\mathcal S_{\mathrm{safe}}:=\{h\le0\}$ and~$\varphi_1(z):=(e^z-1)/z$ (with~$\varphi_1(0):=1$). The grid conditions below use the trajectory derivative bounds of Lemmas~\ref{thm:curvature_bounds} and~\ref{prop:wall_margin_calc}.
\begin{enumerate}[label=\textbf{(\roman*)}, leftmargin=2.0em, itemsep=2pt]
  \item \textbf{Continuous-time positive invariance.} If~$h\in W^{1,1}([0,T_{\mathrm{hor}}])$, $\widetilde{\cD}_\gamma[h]\le0$ almost everywhere and~$h(0)\le0$, then~$h(t)\le0$ for all~$t\in[0,T_{\mathrm{hor}}]$. On any subinterval where~$h\in[-h_0,0]$ (or on all of~$[0,T_{\mathrm{hor}}]$ when~$\gamma_2=0$),
  \begin{equation}
    h(s + t) \le e^{-\gamma t}\,h(s) \le 0,
    \qquad
    \dot h(s+t)\le-\gamma h(s+t)\quad\text{a.e.}
    \label{eq:gronwall_cont}
  \end{equation}

  \item \textbf{Bidirectional Gr\"onwall--CBF separation on nonuniform grids~\cite{breeden2022sampled}.} On a dyadic grid~$0=t_0<\dots<t_{K_{12}}=T_{\mathrm{hor}}$ with step sizes~$\Delta t_\kappa\in\{2^{-\ell}\Delta t_0\}_{\ell=0}^{L_{\max}}$ and~$0<\gamma\Delta t_{\min}<1$, define for~$\Delta t>0$
  \begin{equation}
    u_{\mathrm{far}}(\Delta t) := e^{\frac{1}{2}V_{\mathrm{rot}}\Delta t} + \tfrac{1}{2}V_{\mathrm{tr}}\Delta t\,\varphi_1\!\big(\tfrac{1}{2}V_{\mathrm{rot}}\Delta t\big),
    \qquad
    L_2(\Delta t) := A_{\mathrm{tr}}\,u_{\mathrm{far}}(\Delta t) + A_{\mathrm{rot}}\,\big(u_{\mathrm{far}}(\Delta t)\big)^2,
    \label{eq:zero_tunnel_consts}
  \end{equation}
  Put~$u(t):=\sqrt{1-h(t)}$, choose~$h_0\ge u_{\mathrm{far}}(\Delta t_{\min})^2-1$, and take~$\varepsilon_0>0$. Suppose~$h$ is continuous on each~$I_\kappa=[t_\kappa,t_{\kappa+1}]$, the~$W^{2,\infty}$ regularity and derivative bounds of Lemma~\ref{thm:curvature_bounds} hold on~$I_\kappa\cap\{h<1\}$ (with the right-hand derivative used at~$t_\kappa$ on fine intervals), and at least one of the following holds:
  \begin{itemize}[leftmargin=1.4em, itemsep=1.5pt]
    \item \emph{(Coarse far-field Gr\"onwall test, no CBF needed)}
    \begin{equation}
      \max\!\big(h(t_\kappa),\, h(t_{\kappa+1})\big) \;\le\; -\!\left(u_{\mathrm{far}}\!\left(\tfrac{\Delta t_\kappa}{2}\right)^2 - 1\right)
      \quad\Big(\text{equivalently, }\min\big(u(t_\kappa), u(t_{\kappa+1})\big) \ge u_{\mathrm{far}}\!\left(\tfrac{\Delta t_\kappa}{2}\right)\Big)\,;
      \label{eq:coarse_gronwall_cert}
    \end{equation}
    \item \emph{(Fine near-field CBF test, $\Delta t_\kappa=\Delta t_{\min}$)}
    \begin{equation}
      h(t_\kappa) \le -\varepsilon_0, \qquad
      h(t_{\kappa+1}) \le -\varepsilon_0, \qquad
      \widetilde{\cD}_\gamma[h](t_\kappa) \le 0, \qquad
      \varepsilon_0 \ge \frac{L_2(\Delta t_{\min})\,\Delta t_{\min}^2}{2(1 - \gamma\Delta t_{\min})}.
      \label{eq:discrete_cbf_req}
    \end{equation}
  \end{itemize}
  Then~$h(t)\le0$ throughout~$[0,T_{\mathrm{hor}}]$.

  \item \textbf{Intersample polyhedral wall containment.} On a segment subinterval~$[t_{r,p,j},t_{r,p,j+1}]$ of length~$\Delta t_{r,p,j}$ where the pose is~$W^{2,\infty}$ and obeys Lemma~\ref{prop:wall_margin_calc}, consider a corridor half-space~$\Pi_{r,m(p),i}$. If both endpoints~$t_{r,p,j'}$ ($j'\in\{j,j+1\}$) satisfy~$h_{\mathrm{wall}}(\tilde{\cE}_r(t_{r,p,j'}),\Pi_{r,m(p),i})\le-\varepsilon_{\mathrm{wall},r,p,j}$ with
  \begin{equation}
    \varepsilon_{\mathrm{wall},r,p,j} \ge \frac{1}{8}\,L_{2,r}^{\mathrm{wall},-}\,\Delta t_{r,p,j}^2,
    \label{eq:wall_zero_tunnel}
  \end{equation}
  then~$\tilde{\cE}_r(t)\subseteq\Pi_{r,m(p),i}$ on the whole subinterval. Alternatively, if the left endpoint satisfies~$h_{\mathrm{wall}}\le-\varepsilon_{\mathrm{wall},r,p,j}$ and the unextended wall CBF~$\dot h_{\mathrm{wall}}+\gamma_{\mathrm{wall}}h_{\mathrm{wall}}\le0$ with~$0<\gamma_{\mathrm{wall}}\Delta t_{r,p,j}<1$ and~$\varepsilon_{\mathrm{wall},r,p,j}\ge L_{2,r}^{\mathrm{wall},+}\Delta t_{r,p,j}^2/[2(1-\gamma_{\mathrm{wall}}\Delta t_{r,p,j})]$, containment again holds across the subinterval.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(i)} Wherever~$h\ge-h_0$, the far-field term vanishes and~$\frac{\dd}{\dd t}(e^{\gamma t}h(t))=e^{\gamma t}\widetilde{\cD}_\gamma[h](t)\le0$, so Lemma~\ref{lem:gronwall} gives~\eqref{eq:gronwall_cont}. If~$h(t_2)>0$ for some~$t_2>0$, setting~$t_1:=\sup\{t\in[0,t_2]:h(t)\le-h_0\}$ (or~$0$ if empty) and applying~\eqref{eq:gronwall_cont} on~$[t_1,t_2]$ yields~$h(t_2)\le e^{-\gamma(t_2-t_1)}h(t_1)\le0$, a contradiction.

\textup{(ii)} Suppose for contradiction that~$h(t_\kappa+s_0)>0$ for some~$s_0\in(0,\Delta t_\kappa)$.
\emph{Case~1 (coarse test).} Where~$u\ge1$, \eqref{eq:h_dot_bound} gives~$|\dot u|\le(V_{\mathrm{tr}}+V_{\mathrm{rot}}u)/2$. If~$V_{\mathrm{tr}}=V_{\mathrm{rot}}=0$, then~$h$ is constant on~$\{h<1\}$ and cannot cross from~$h\le0$ to~$h>0$. Otherwise~$u_{\mathrm{far}}$ is strictly increasing. Pick the endpoint closer to~$t_\kappa+s_0$ and take the last contact point~$u=1$ between~$t_\kappa+s_0$ and that endpoint, so~$u\ge1$ along the intervening subinterval of length strictly less than~$\Delta t_\kappa/2$. Applying Lemma~\ref{lem:gronwall} in forward or reverse time from~$u=1$ yields~$u<u_{\mathrm{far}}(\Delta t_\kappa/2)$ at that endpoint, contradicting~\eqref{eq:coarse_gronwall_cert}.
\emph{Case~2 (fine CBF test).} Since~$h(t_\kappa)\le-\varepsilon_0<0$, the first zero occurs at~$s^*\in(0,\Delta t_{\min})$. Applying the reverse Gr\"onwall bound from~$t_\kappa+s^*$ back to~$t_\kappa$ gives~$u(t)\le u_{\mathrm{far}}(\Delta t_{\min})$, $h(t)\ge-h_0$ and~$\ddot h(t)\le L_2(\Delta t_{\min})$ on~$[t_\kappa,t_\kappa+s^*]$. In particular, the far-field term vanishes at~$t_\kappa$, so~$\dot h(t_\kappa)\le-\gamma h(t_\kappa)$. Taylor's formula with integral remainder gives
\begin{equation*}
  0 = h(t_\kappa + s^*) = h(t_\kappa) + s^*\dot h(t_\kappa) + \int_0^{s^*}(s^* - \varsigma)\ddot h(t_\kappa + \varsigma)\dd\varsigma
  \le -(1 - \gamma s^*)\varepsilon_0 + \frac{1}{2}L_2(\Delta t_{\min})(s^*)^2\,.
\end{equation*}
The convex quadratic~$f(s):=-(1-\gamma s)\varepsilon_0+\frac12 L_2(\Delta t_{\min})s^2$ satisfies~$f(0)=-\varepsilon_0<0$ and~$f(\Delta t_{\min})\le0$, hence~$f(s^*)<0$, a contradiction.

\textup{(iii)} Let~$\ell(t)$ linearly interpolate~$h_{\mathrm{wall}}$ at the endpoints of~$[t_{r,p,j},t_{r,p,j+1}]$ and put~$g(t):=h_{\mathrm{wall}}(t)-\ell(t)+\frac12 L_{2,r}^{\mathrm{wall},-}(t-t_{r,p,j})(t-t_{r,p,j+1})$. By Lemma~\ref{prop:wall_margin_calc}, $g''\ge0$ almost everywhere and~$g$ vanishes at both endpoints, so~$g\le0$ throughout. Evaluating the quadratic maximum~$\frac14\Delta t_{r,p,j}^2$ gives~$h_{\mathrm{wall}}(t)\le-\varepsilon_{\mathrm{wall},r,p,j}+\frac18 L_{2,r}^{\mathrm{wall},-}\Delta t_{r,p,j}^2\le0$. For the left-endpoint CBF alternative, second-order Taylor expansion with~$\dot h_{\mathrm{wall}}(t_{r,p,j})\le-\gamma_{\mathrm{wall}}h_{\mathrm{wall}}(t_{r,p,j})$ and~$\ddot h_{\mathrm{wall}}\le L_{2,r}^{\mathrm{wall},+}$ gives~$h_{\mathrm{wall}}(t_{r,p,j}+s)\le-(1-\gamma_{\mathrm{wall}}s)\varepsilon_{\mathrm{wall},r,p,j}+\frac12 L_{2,r}^{\mathrm{wall},+}s^2\le0$ for all~$s\in[0,\Delta t_{r,p,j}]$.
\end{proof}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig22_gronwall_zero_tunnel.pdf}
  \caption{Continuous-time Gr\"onwall--CBF invariance and fine-interval quadratic envelope from Theorem~\ref{thm:main_zero_tunnel}.}
  \label{fig:gronwall_zero_tunnel}
\end{figure}

\begin{remark}[Magnitude of the intersample offsets]
\label{rem:zero_tunnel_insight}
On fine intervals, the left-endpoint CBF controls the closing rate~$\dot h$, leaving only the upper curvature bound on~$\ddot h$ (benefiting from the two nonpositive terms in~\eqref{eq:h_ddot_decomp}); on wall intervals, two-point interpolation depends only on the speed-independent lower curvature constant~$L_{2,r}^{\mathrm{wall},-}$. Under the reference parameters of~\Section{sec:gc_setup} ($\tilde a=0.25\,\mathrm m$, $\tilde c=0.12\,\mathrm m$, $v_{\max}=4\,\mathrm{m\,s^{-1}}$, $a_{\max}=6\,\mathrm{m\,s^{-2}}$, $\omega_{\max}=4\,\mathrm{rad\,s^{-1}}$, $\dot\omega_{\max}=15\,\mathrm{rad\,s^{-2}}$, $\gamma=2\,\mathrm s^{-1}$, $\gamma_2=20\,\mathrm s^{-1}$), a fine step~$\Delta t_{\min}=0.01\,\mathrm s$ requires a dimensionless body offset~$\varepsilon_0\approx0.023224$ and a wall offset of~$0.208\,\mathrm{mm}$, while a coarse step~$\Delta t_0=0.08\,\mathrm s$ requires a~$1.42\,\mathrm m$ CBF-free separation threshold (Figure~\ref{fig:gronwall_zero_tunnel}). In Track~B of Algorithm~\ref{alg:audit}, trajectory derivative bounds are extracted directly from the Bernstein control points~\cite{farouki2012bernstein,park2020efficient}.
\end{remark}

\begin{proposition}[Truncated feasibility and fallback for receding-horizon replanning]
\label{prop:receding_feas}
In asynchronous or synchronous receding-horizon execution, let~$\cC_q\subseteq\cV$ be a replanning vehicle or cluster whose previous MINCO trajectory has advanced by~$0<\Delta t_{\mathrm{rep},r}<T_r^{\mathrm{prev}}$ (while untriggered vehicles continue along their prior trajectories). Assume the current initial boundary jet matches~$\bz_r^{\mathrm{prev}}(\Delta t_{\mathrm{rep},r})$, and that static corridor, moving-obstacle, pairwise separation and downwash constraints remain satisfied along the remaining horizon~$T_r^{\mathrm{rem}}=T_r^{\mathrm{prev}}-\Delta t_{\mathrm{rep},r}$ and any extended terminal hover. Then the shifted truncation~$\bz_r^{\mathrm{warm}}(s):=\bz_r^{\mathrm{prev}}(s+\Delta t_{\mathrm{rep},r})$ provides a valid continuous-time fallback; if its remaining segment durations satisfy~$T_{r,p}>T_{\min}$ and its boundary jets match the MINCO interface, it also serves directly as the initial MINCO iterate. Moreover, $E_r^{\mathrm{warm}}\le E_r^{\mathrm{prev}}$, and setting~$D_r^{\mathrm{new}}\ge(1-\tilde\delta_r)^{-1}E_r^{\mathrm{warm}}$ ensures~$\tilde u_r^{\mathrm{warm}}\ge\tilde\delta_r$.
\end{proposition}
\begin{proof}
Time shifting restricts the previous trajectory to~$[\Delta t_{\mathrm{rep},r},T_r^{\mathrm{prev}}]$, inheriting continuous geometric feasibility on the retained portion while new hazards and terminal extensions are verified against the current round's data. (If a shifted grid no longer aligns with the new coarse dyadic mesh, the original interval bounds are retained on the truncated subintervals or recomputed on the new mesh.) Truncation preserves polynomial degree and interior continuity at all retained knots; whenever~$T_{r,p}>T_{\min}$ and the truncated endpoint jets and waypoints are supplied, MINCO uniqueness~\cite[Theorem~2]{wang2022gcopter} reproduces the exact same spline. Finally, dropping the executed prefix of the nonnegative integrand yields~$E_r^{\mathrm{warm}}\le E_r^{\mathrm{prev}}$, and substituting~$D_r^{\mathrm{new}}\ge(1-\tilde\delta_r)^{-1}E_r^{\mathrm{warm}}$ gives~$\tilde u_r^{\mathrm{warm}}\ge\tilde\delta_r$.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\FloatBarrier
\section{Proofs for individual trajectories and the solver}
\label{app:proofs}

\begin{proof}[Proof of Proposition~\ref{thm:ellipsoid_calc}]
\textup{(i)} For a unit vector~$\bn$, put~$s_k=(\bn^\top\bQ_k\bn)^{1/2}$. The two centered ellipsoids are centrally symmetric, so the translated bodies intersect exactly when~$\Delta\bp$ lies in their centered Minkowski sum. Its support is~$s_1+s_2$. By separation of convex sets, the squared scale needed for this sum to contain~$\Delta\bp$ is
\begin{equation*}
 \sup_{\|\bn\|=1}\frac{\langle\bn,\Delta\bp\rangle^2}{(s_1+s_2)^2}\,.
\end{equation*}
Indeed all support inequalities hold at this scale, and a smaller scale violates one of them. For positive definite shapes, scale less than one puts the displacement in the interior. Scale one puts it on the boundary. Strict convexity makes the corresponding contact unique. Since
\begin{equation*}
 (s_1+s_2)^2=\min_{0<\sigma<1}\left(\frac{s_1^2}{1-\sigma}+
                                          \frac{s_2^2}{\sigma}\right)\,,
\end{equation*}
we can first take the supremum over~$\bn$ for fixed~$\sigma$. Cauchy--Schwarz in the~$\bM(\sigma)$ inner product gives exactly~$K(\sigma)$. The squared scale is therefore~$\cK$~\cite{perram1985hard,rimon1997obstacle,wang2001algebraic}. A common rotation conjugates~$\bM$ and rotates~$\Delta\bp$, while translations cancel.

Put~$\alpha=(1-\sigma)^{-1}$, $\beta=\sigma^{-1}$, $\bA=\alpha\bQ_1$ and~$\bB=\beta\bQ_2$. Then~$\bM=\bA+\bB$ and~$\bM_\sigma=\alpha\bM-(\alpha+\beta)\bB$. Differentiating the inverse gives~$K_\sigma=-\langle\bnu,\bM_\sigma\bnu\rangle$ and
\begin{equation*}
 \begin{aligned}
 \tfrac12\bM_{\sigma\sigma}-\bM_\sigma\bM^{-1}\bM_\sigma
    &=(\alpha+\beta)^2\bB\bM^{-1}\bA\\
    &=(\alpha+\beta)^2(\bA^{-1}+\bB^{-1})^{-1}\succ\bZero\,.
 \end{aligned}
\end{equation*}
Multiplying by~$-2\bnu^\top$ and~$\bnu$ yields~\eqref{eq:K_concavity}. For distinct centers~$K$ is positive inside and tends to zero at both endpoints. Strict concavity gives the unique maximizer. With~$\bQ_2=\bZero$ the expression reduces to~$(1-\sigma)\Delta\bp^\top\bQ_1^{-1}\Delta\bp$, giving~\eqref{eq:point_limit}.

\textup{(ii)} For distinct centers, $K_{\sigma\sigma}(\sigma^\star)\ne0$ gives a smooth local maximizer by the implicit function theorem. Its variation drops out of the first derivative because~$K_\sigma(\sigma^\star)=0$~\cite{bonnans2000perturbation}. Hence
\begin{equation*}
  \delta h = -2\langle \bnu, \delta\Delta\bp \rangle + \frac{1}{1-\sigma^\star}\langle \bnu, (\delta\bQ_1)\bnu \rangle + \frac{1}{\sigma^\star}\langle \bnu, (\delta\bQ_2)\bnu \rangle.
\end{equation*}
Substituting~$\bQ_k=\bR_k\tilde{\E}_k^2\bR_k^\top$ gives
\begin{equation*}
 \langle\bnu,(\delta\bQ_k)\bnu\rangle
    =2\Tr\big((\bnu\tilde{\bnu}_k^\top\tilde{\E}_k^2)^\top\delta\bR_k\big)\,.
\end{equation*}
For the time derivative insert~$\dot{\bR}_k=\bR_k[\bomega_k]_\times$ and use
$\Tr(\mathbf a\mathbf b^\top[\bomega]_\times)=\mathbf b^\top(\bomega\times\mathbf a)=\langle\bomega,\mathbf a\times\mathbf b\rangle$.
This proves~\eqref{eq:h_pose_grad}. The same calculation with~$\bn$ in place of~$\bnu$ and the factor~$1/(2s_{\bn})$ from the square root gives~\eqref{eq:h_wall_grad_dot}.

\textup{(iii)} The implicit derivative is~$\delta\sigma^\star=-K_{\sigma\sigma}^{-1}\delta_{\mathbf g_{12}}K_\sigma|_{\sigma^\star}$. The derivative of the last two terms of~$\widehat D$ with respect to~$\sigma$ is~$-\gamma_{\mathrm{eff}}(h)K_\sigma$, which vanishes at the maximum. Applying the chain rule yields~\eqref{eq:implicit_adj} and the first identity of~\eqref{eq:cbf_implicit_grad}. For the second, substitute~$\delta\bnu=\bM^{-1}(\delta\Delta\bp-(\delta\bM)\bnu)$ in the variation of~$-\bnu^\top\bM_\sigma\bnu$ at fixed~$\sigma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main_se3_feas}]
\textup{(i)} Use~$\be_1$ as the wall normal and~$\be_2$ as the corridor axis. The two opposite rolls cancel the off-diagonal entries of~$\bQ_1+\bQ_2$. Thus
\begin{equation*}
 \bM(1/2)=4\diag(q_{xx},a^2,q_{zz})\,,\qquad
 q_{xx}=a^2\cos^2\theta+c^2\sin^2\theta\,.
\end{equation*}
For~$\Delta\bp=(\Delta x,0,0)^\top\ne\bZero$ the vector~$\bnu(1/2)$ is parallel to~$\be_1$. The two~$xx$ entries coincide, so~$K_\sigma(1/2)=0$. By strict concavity the maximum is~$\Delta x^2/(4q_{xx})$. The center separation must be at least~$2\sqrt{q_{xx}}$, and each outer wall requires another~$\sqrt{q_{xx}}$. These three distances add to~\eqref{eq:W_crit_se3}. Conversely, at that width the symmetric placement at distances~$\sqrt{q_{xx}}$ from the walls attains contact. Increasing the width preserves feasibility. Solving~$q_{xx}=R^2$ gives~$\cos^2\theta=(R^2-c^2)/(a^2-c^2)=2/3$.

\textup{(ii)} By horizontal symmetry the tilt may be taken about the second axis. The lower center has body coordinates
\begin{equation*}
  \bR_1^\top(\bp_2 - \bp_1) = (H\sin\theta,\, 0,\, -H\cos\theta)^\top,
\end{equation*}
relative to the upper center. Subtracting the wake center~$-r_z\be_3$ and applying~\eqref{eq:point_limit} gives
\begin{equation*}
  \frac{H^2\sin^2\theta}{r_{xy}^2} + \frac{(r_z - H\cos\theta)^2}{r_z^2} \ge 1,
\end{equation*}
so cancellation of the constant and division by~$H>0$ gives~\eqref{eq:H_crit_dw}. For positive tilt the numerator decreases while the denominator exceeds one.
\end{proof}

\medskip
\phantomsection\label{app:mobility_order}
\noindent\textbf{Directed blocking and preference order.}
Fix the predictions and prior. The loss when~$j$ joins a blocker set~$S$ is~$\pi_i(E\cap\mathscr F_i(S)\cap\mathscr B_{i\leftarrow j})$. For~$S\subseteq T$ this is at least the corresponding loss when~$j$ joins~$T$, since~$\mathscr F_i(T)\subseteq\mathscr F_i(S)$. This diminishing increment proves submodularity of the lost value. Subtracting the loss from~$\pi_i(E\cap\mathscr F_i^0)$ proves supermodularity of the remaining value.

Order classes~$L_1,\ldots,L_K$ by decreasing preference. For configurations~$X=A,B$ with a common action space, set~$m_r^X=\nu_i(L_r\cap E\cap\mathscr F_i^X)$, $w_1\ge\cdots\ge w_K>0$, $Z=\sum_r w_r\nu_i(L_r)\in(0,\infty)$ and~$D_k=\sum_{r=1}^k(m_r^A-m_r^B)$. Summation by parts gives
\begin{equation*}
  Z\big(\mathscr M_i^A(E)-\mathscr M_i^B(E)\big)
   =\sum_{k=1}^{K-1}(w_k-w_{k+1})D_k+w_KD_K .
\end{equation*}
Configuration~A is at least as good as~B for every such weight vector precisely when all~$D_k\ge0$. Sufficiency follows term by term. For necessity, if~$D_k<0$, set the first~$k$ weights to one and let the remaining positive weights tend to zero. Finally, for identical feasible sets and priors, $L_i^A(a)\ge L_i^B(a)$ almost everywhere implies~$\mu_i^A\le\mu_i^B$ by monotonicity of~$\chi$. With the same base priority, $\rho_i^{\mathrm I,A}\ge\rho_i^{\mathrm I,B}$ and~$\alpha_i^A\ge\alpha_i^B$. The last inequality is strict if~$p>0$ and the discount is strictly smaller on a set of positive feasible mass.

\begin{proof}[Proof of Theorem~\ref{thm:main_nbs}]
\textup{(i)} Since~$\delta\tilde u_j=-\delta E_j/D_j$, the first variation for the selected feasible set and regularizer is
\begin{equation*}
 \delta\J=\sum_j\left[-\frac{\alpha_j}{D_j}
        \ell_{\tilde\delta_j}'(\tilde u_j)\right]\delta E_j+\delta R\,.
\end{equation*}
At the given point the bracket is the constant~$w_j^\star$. All constraint derivatives are unchanged. The two Lagrangians therefore have identical stationarity equations at this point. The value at~$D_j$ follows from~$\ell_{\tilde\delta_j}'(0)=-2/\tilde\delta_j$, and~$\mathrm dw_j/\mathrm dE_j=\alpha_j\ell_{\tilde\delta_j}''(\tilde u_j)/D_j^2$ gives the slope estimate.

\textup{(ii)} For~$j=r,l$ take~$\delta\bp_j\in C_c^\infty(I_{\mathrm{act}};\Real^3)$. Integrating the translational energy by parts~$s_j$ times gives~$w_j^\star\mathbf f_j^{\mathrm{ctrl}}$. For each derivative~$\bp_j^{(k)}$ entering the attitude map define
\begin{equation*}
 \mathbf c_{j,k}=\left(\frac{\partial\bR_j}{\partial\bp_j^{(k)}}\right)^*
                    \frac{\partial h}{\partial\bR_j}\,,\qquad
 \mathbf f_j^{\mathrm{flat}}=\sum_k(-\partial_t)^k
                      \big(\mu_{rl,1}^\star\mathbf c_{j,k}\big)\,.
\end{equation*}
This equality is distributional. If the translational dependence is through acceleration alone, it reduces to~$\partial_t^2(\mu_{rl,1}^\star\mathbf c_{j,2})$. A velocity dependence adds~$-\partial_t(\mu_{rl,1}^\star\mathbf c_{j,1})$. The direct gradients are~$-2\bnu_{rl}^\star$ and~$2\bnu_{rl}^\star$. By the fundamental lemma of the calculus of variations~\cite{brezis2011functional} and the density assumption,
\begin{equation*}
 \begin{aligned}
 w_r^\star\mathbf f_r^{\mathrm{ctrl}}+\mathbf f_r^{\mathrm{flat}}
      &=2\mu_{rl,1}^\star\bnu_{rl}^\star\,,\\
 w_l^\star\mathbf f_l^{\mathrm{ctrl}}+\mathbf f_l^{\mathrm{flat}}
      &=-2\mu_{rl,1}^\star\bnu_{rl}^\star\,.
 \end{aligned}
\end{equation*}
At contact, Lemma~\ref{thm:curvature_bounds} gives~$\|\bnu_{rl}^\star\|_2\ge(\tilde a_r+\tilde a_l)^{-1}$. Hence~$\|\mathbf a\|_2>0$ almost everywhere. The triangle and reverse triangle inequalities give
\begin{equation*}
 (1-\eta_j)\|\mathbf a\|_2
  \le w_j^\star\|\mathbf f_j^{\mathrm{ctrl}}\|_2
  \le(1+\eta_j)\|\mathbf a\|_2\,.
\end{equation*}
Division gives~\eqref{eq:yielding_law}. Substituting~\eqref{eq:dof_nbs_alpha} into~\eqref{eq:nbs_weight} yields the price ratio. Both derivatives~$\ell'$ are negative, so their ratio is positive and~\eqref{eq:inversion_thresh} follows.

\textup{(iii)} Since~$\tilde u_r^\star\le\tilde u_r^{\mathrm{solo}}$ and the loss is decreasing,
$\ell_{\tilde\delta_r}(\tilde u_r^\star)\ge-\ln\tilde u_r^{\mathrm{solo}}$.
Subtract these lower bounds for~$r\ne j$ and~$\inf R$ from the reference objective. The sublevel inequality becomes
\begin{equation*}
 \ell_{\tilde\delta_j}(\tilde u_j^\star)
 \le-\ln\tilde u_j^{\mathrm{ref}}+\frac{\Delta\rho}{\alpha_j}
      +\sum_{r\ne j}\frac{\alpha_r}{\alpha_j}
             \ln\frac{\tilde u_r^{\mathrm{solo}}}{\tilde u_r^{\mathrm{ref}}}
 =-\ln\tilde\delta_j^{\mathrm{surv}}\,.
\end{equation*}
The inverse is decreasing, which yields~\eqref{eq:redline_survival_c2}. On the square-root branch its value is positive precisely when~$\ln(\tilde\delta_j/\tilde\delta_j^{\mathrm{surv}})<3/2$. For~$0<u\le\tilde\delta$ the function~$-\ln u-\ell_{\tilde\delta}(u)$ has nonnegative second derivative and vanishing value and first derivative at~$\tilde\delta$. It is therefore nonnegative. If~$\tilde\delta_j\le\tilde\delta_j^{\mathrm{surv}}$ for all~$j$, then~$\tilde u_j^\star\ge\tilde\delta_j^{\mathrm{surv}}\ge\tilde\delta_j$ for every feasible point in the reference sublevel set, so the spliced and unspliced logarithmic objectives coincide identically throughout that sublevel set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main_obstruction_conv}]
The stated balance for a wall is
\begin{equation*}
 w_r\mathbf f_r^{\mathrm{ctrl}}+\gamma\chi|g|_+^{\gamma-1}\nabla_{\bp_r}g=\bZero\,.
\end{equation*}
A nonzero first term requires~$g>0$. Taking norms gives~\eqref{eq:wall_soft_blowup}. The pair contribution vanishes for~$h\le0$. For~$0<h<1$, equations~\eqref{eq:h_pose_grad} and~\eqref{eq:nu_exact_norm} imply~\eqref{eq:soft_ceiling}. At~$h=1$, the quadratic bound on~$\cK$ near zero displacement gives zero first derivative. For~$\gamma=3$ the scalar factor~$h^2\sqrt{1-h}$ has its maximum~$16/(25\sqrt5)$ at~$h=4/5$. A positive quadrature weight multiplies the corresponding direct node contribution.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pullback_accel}]
If~$t_\kappa$ falls in segment~$m$, its local argument is~$\hat t_\kappa=t_\kappa-\sum_{q<m}T_{r,q}$. Holding the local polynomial coefficients fixed, the derivative of this argument with respect to~$T_{r,p}$ is~$-1$ for~$p<m$ and zero for~$p\ge m$. Hence the shift for segment~$p$ is the negative sum of the weighted node derivatives in all subsequent segments. Fixed terminal hover gives zero derivative after arrival. At a join we require the relevant one-sided derivatives to agree.

For a local term~$T_{r,p}\bar\omega_{p,j}^{\mathrm a}F(T_{r,p})$ we differentiate both the prefactor and~$F$. A physical-time density factor may also depend on earlier durations by~\eqref{eq:density_chain}. The horizon term contributes~$\tilde\lambda_r^{\mathrm{hor}}$ once per segment. These terms give~\eqref{eq:dir_T_grad}. Accumulating physical time shifts by segment and taking suffix sums costs~$O(S_r+M_r)$. A single application of~\eqref{eq:minco_pullback} to the combined coefficient derivatives, with the explicit waypoint term added, gives~\eqref{eq:exact_alm_grad}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:newton_accel}]
\textup{(i)} At~$\sigma=\tilde a_l/(\tilde a_r+\tilde a_l)$, we have~$\bM(\sigma)\preceq(\tilde a_r+\tilde a_l)^2\bI_3$. The distance condition gives~$u:=\sqrt{\cK}\ge\sqrt{K(\sigma)}\ge u_{\mathrm{skip}}$, hence~$h+\varepsilon_0\le0$. Write~$s=u^2-u_{\mathrm{far}}^2\ge z_{\mathrm{skip}}$. Applying~\eqref{eq:h_dot_bound} at this node yields
\begin{equation*}
 \widetilde{\cD}_\gamma[h]\le
   (V_{\mathrm{tr}}/u+V_{\mathrm{rot}}-\gamma)u^2+\gamma-\gamma_2s^2
   \le M_{\mathrm{cbf}}(u_{\mathrm{far}}^2+s)+\gamma-\gamma_2s^2\le0\,.
\end{equation*}
The last inequality follows from the positive root of the quadratic. The triangle inequality bounds the distance to each wake center from below by the largest wake semiaxis. Zero input densities and nonpositive residuals imply zero PHR values and derivatives.

\textup{(ii)} At any interior trial split~$\cK\ge K(\sigma_0)$. The same calculation applies once the wakes are checked. If~$\bQ_l=\alpha^2\bQ_r$ with~$\alpha>0$, equation~\eqref{eq:sigma_analytic_init} gives~$\alpha/(1+\alpha)$, for which~$\bM_\sigma=0$.

\textup{(iii)} Strict concavity makes~$K_\sigma$ strictly decreasing through its simple zero. A fixed fractional reduction of the bracket, enforced by bisection when necessary, gives convergence. Near the root~$K_{\sigma\sigma}$ is bounded away from zero and~$K_{\sigma\sigma\sigma}$ is bounded. Taylor's formula then gives a quadratic error bound for an accepted full Newton step.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:disc_invariance}]
In a fixed solve the indicators and grids are data. Every restart consumes at least one previously unused member of a finite set. This bounds the number of restarts. At the final point feasibility holds by hypothesis, and the additional zero multipliers preserve dual feasibility and complementarity. Their contributions to stationarity vanish. Since the individual objective is unchanged, the full stationarity equation follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phr_alm_conv}]
Suppress the component index and take a subsequence~$\btheta^{(k+1)}\to\btheta^\star$. Write~$h_i^{(k+1)}=h_i(\btheta^{(k+1)})$ and~$\lambda_i^{(k+1)}=|\bar\lambda_i^{(k)}+\rho_{b(i)}^{(k)}h_i^{(k+1)}|_+$. Evaluating the functions and gradients at~$\btheta^{(k+1)}$, the inner tolerance gives
\begin{equation}
 \nabla J_{\cC}+\sum_i\psi_{\rho_{b(i)}^{(k)}}(h_i^{(k+1)},\bar\lambda_i^{(k)})\nabla w_i
     +\sum_i w_i\lambda_i^{(k+1)}\nabla h_i=\mathbf e^{(k)}\to\bZero\,.
  \label{eq:weighted_alm_stat}
\end{equation}
Write~$\rho_{\max}^{(k)}=\max_b\rho_b^{(k)}$ and similarly for~$\rho_{\min}^{(k)}$. After the first update the latter is at least~$\rho_{\max}^{(k)}/\kappa_{\mathrm{disp}}$. The penalties are nondecreasing. If they remain bounded, the test that multiplies a penalty by~$\beta_\rho>1$ can fail only finitely often. Thus~$V_b^{(k)}\to0$ in every block and the limit is feasible. At a strictly inactive constraint, the formula for~$V_b$ forces~$\bar\lambda_i^{(k)}\to0$ on the subsequence. At an active constraint~$h_i^{(k+1)}\to0$. In either case the PHR value tends to zero. The updated densities are bounded, and a further subsequence has a limit satisfying complementarity. Passing to the limit in~\eqref{eq:weighted_alm_stat} gives the KKT equations with multipliers~$w_i^\star\lambda_i^\star$.

\textup{(i)} At an infeasible cluster point the preceding argument forces~$\rho_{\max}^{(k)}\to\infty$. Extract a subsequence with~$\rho_b^{(k)}/\rho_{\max}^{(k)}\to\omega_b^\star\in[\kappa_{\mathrm{disp}}^{-1},1]$. The input densities are bounded, so
\begin{equation*}
 \frac{\psi_{\rho_{b(i)}^{(k)}}}{\rho_{\max}^{(k)}}
   \longrightarrow\tfrac12\omega_{b(i)}^\star|h_i^\star|_+^2\,,\qquad
 \frac{\lambda_i^{(k+1)}}{\rho_{\max}^{(k)}}
   \longrightarrow\omega_{b(i)}^\star|h_i^\star|_+\,.
\end{equation*}
Dividing~\eqref{eq:weighted_alm_stat} by~$\rho_{\max}^{(k)}$ now gives the derivative of the weighted squared violation, including the term from~$\nabla w_i$.

\textup{(ii)} Suppose instead that the limit is feasible and~$\rho_{\min}^{(k)}\to\infty$. Strictly inactive constraints have zero updated densities eventually on this subsequence. Put~$M_k=\max\{1,\|\bLambda_{\cC}^{(k+1)}\|_\infty\}$. Using~$2\rho_{b(i)}^{(k)}\psi=(\lambda_i^{(k+1)})^2-(\bar\lambda_i^{(k)})^2$ gives
\begin{equation*}
  \frac{|\psi_{\rho_{b(i)}^{(k)}}|}{M_k}
  \le\frac{\mu_{\max}+\mu_{\max}^2}{2\rho_{\min}^{(k)}}+\frac12|h_i^{(k+1)}|_+
  \longrightarrow0.
\end{equation*}
If~$M_k$ were unbounded, we could divide~\eqref{eq:weighted_alm_stat} by~$M_k$ on a further subsequence tending to infinity. A nontrivial nonnegative combination of the active gradients would vanish, since the weights have positive limits. The MFCQ direction has strictly negative inner products with all active gradients, a contradiction. Thus~$M_k$ stays bounded, the weight derivative term tends to zero and passing to the limit gives KKT.

For CPLD assume directly that the weight derivative term tends to zero. At each iterate, express the last sum in~\eqref{eq:weighted_alm_stat} as a conic combination of a linearly independent subset of the active-at-limit gradients evaluated there. To obtain such a subset, subtract a linear dependence, choosing its sign and the largest multiple that preserves nonnegativity, until some coefficient vanishes. Repeat until the remaining gradients are independent. Along a further subsequence the chosen indices are fixed. If their coefficients grow without bound, normalization gives a positive dependence at the limit. CPLD then makes the same gradients linearly dependent nearby, contradicting the choice of subset~\cite{qi2000cpld,birgin2014practical}. Bounded coefficients give limiting KKT multipliers. In both cases active residuals tend to zero and strictly inactive updated multipliers vanish. Consequently~$v_{\max}$ and~$c_{\max}$ tend to zero on the indicated subsequence. The price equivalence follows from Theorem~\ref{thm:main_nbs}, and the invertible time map preserves stationarity.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\FloatBarrier

\section{Proofs and diffusive extensions for the group layer}
\label{app:p2_proofs}

This appendix collects the proofs for~\Section{sec:fluid_mode4b}, develops the optional viscous-diffusion Schr\"odinger bridge and moment-projection initialization screen, and summarizes the symbolic and numerical checks in Table~\ref{tab:app_mma15_ledger}.

\subsection{Proofs of group-layer results}

\begin{proof}[Proof of Proposition~\ref{prop:p2_blob_grads}]
\textup{(i)} On~$\PosSym(3)$, $-\ln\det\bS$ is strictly convex, so~$V_m\ge V_{\min,m}$ defines a convex set. By contrast, $\bS_1=\diag(2,1/2,1)$ and~$\bS_2=\diag(1/2,2,1)$ both satisfy~$\det\bS_k=1$, while their midpoint has determinant~$25/16>1$; rescaling shows that~$V_m\le V_{\max,m}$ is nonconvex. Both volume residuals admit difference-of-convex forms via~$\pm\ln\det\bS$. The matrix interval~$\{\bS\in\Sym(3):\sigma_{\mathrm{safe}}\bI_3\preceq\bS\preceq R_{\mathrm{geo}}\bI_3\}$ is the intersection of two closed convex semidefinite cones. For fixed~$\bn_i\in S^2$, $\bS\mapsto\|\bS\bn_i\|_2$ composes a linear map with the Euclidean norm, so~$h_{\mathrm{wall}}$ is jointly convex in~$(\bmu_m,\bS_m)$.

\textup{(ii)} Jacobi's formula~$\dd(\ln\det\bS)=\Tr(\bS^{-1}\dd\bS)$ gives~$\nabla_{\bS}g_m^{\mathrm{vol,lo}}=-\bS_m^{-1}$ and~$\nabla_{\bS}g_m^{\mathrm{vol,hi}}=+\bS_m^{-1}$. More generally, the multilinear cofactor expansion~$\dd(\det\bS)=\Tr(\adj(\bS)\dd\bS)$ together with symmetry of~$\adj(\bS)$ yields~$\nabla_{\bS}(\det\bS)=\adj(\bS)$ on all of~$\Sym(3)$. Differentiating the support radius gives~$\dd\|\bS\bn_i\|_2=\Tr\!\big(\|\bS\bn_i\|_2^{-1}\bn_i(\bS\bn_i)^\top\dd\bS\big)$, whose projection onto~$\Sym(3)$ is~\eqref{eq:p2_closed_grads}.

\textup{(iii)} Since~$\dd\bSigma_m=(\dd\bS_m)\bS_m+\bS_m(\dd\bS_m)$ and~$\nabla_{\bSigma_m}h$ is symmetric, cyclic invariance of the trace gives~$\Tr((\nabla_{\bSigma_m}h)\,\dd\bSigma_m)=\Tr((\bS_m\nabla_{\bSigma_m}h+(\nabla_{\bSigma_m}h)\bS_m)\,\dd\bS_m)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:p2_gelbrich}]
Let~$\mathbb E$ denote the empirical average over~$i\in\cU_m$, and set~$X=\bp_i-\bmu_m$, $U=\dot{\bp}_i-\dot{\bmu}_m$. Since~$\bC\succ\bZero$, working in an eigenbasis of~$\bC$ uniquely determines the symmetric matrix~$\bA$ by~$A_{ij}=\dot C_{ij}/(C_{ii}+C_{jj})$ almost everywhere. Because~$\dot{\bC}=\mathbb E[UX^\top+XU^\top]$, expanding the squared norm yields
\begin{equation*}
  \mathbb E\|U-\bA X\|_2^2=\mathbb E\|U\|_2^2-\Tr(\bA\bC\bA)\ge0\,.
\end{equation*}
Adding~$\|\dot{\bmu}_m\|_2^2$, multiplying by~$n_m/2$ and integrating over~$[t_a,t_b]$ proves~\textup{(i)}; here~$\Tr(\bA\bC\bA)=\tfrac12\Tr(\bA\dot{\bC})$ is the squared Bures--Wasserstein speed of~$\bC$, attained instantaneously by the linear velocity~$U=\bA X$. For part~\textup{(ii)}, set~$\mathbf B=\dot{\bS}_m\bS_m^{-1}$, so that~$\mathbf B\bC+\bC\mathbf B^\top=\dot{\bC}$. Substituting~$U=\mathbf B X$ into the same identity yields~$c_0\|\dot{\bS}_m\|_F^2-\Tr(\bA\bC\bA)=\mathbb E\|(\mathbf B-\bA)X\|_2^2\ge0$. Equality holds if and only if~$\mathbf B=\bA$, that is, $\mathbf B$ is symmetric, which is equivalent to~$\bS_m\dot{\bS}_m=\dot{\bS}_m\bS_m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p2_sandwich}]
By Fenchel's inequality~$w_m E-g_m^*(w_m)\le f_m(E)$, relaxing the discrete capacity constraint with~$p^{(k)}\ge0$ over the discrete conservation, nonnegativity and endpoint set~$\mathcal X$ yields
\begin{equation*}
  D_{\mathrm{FV}}^{(k)}(\cP_c)
  = \inf_{\mathcal X}
    \left[\sum_{m=1}^{M} w_m^{(k)} E_{m,\mathrm{FV}}^{(1)}
      + \left\langle p^{(k)},\, \sum_{m=1}^{M} \bar{\rho}_m - \bar{\rho}_{\max}\right\rangle\right]
    - \sum_{m=1}^{M} g_m^*(w_m^{(k)})\,,
\end{equation*}
where the inner product carries the space--time cell weights. Every discrete feasible flow has a nonpositive capacity term, so~$D_{\mathrm{FV}}^{(k)}(\cP_c)\le J_{\mathrm{FV,coarse}}^\star(\cP_c)$. By the conservative projection hypothesis, each deterministic continuous feasible flow maps to a discrete feasible state without increasing any~$E_m^{(1)}$ (Lemma~\ref{lem:p2_fv_jensen}); since each~$f_m$ is strictly increasing, $J_{\mathrm{FV,coarse}}^\star(\cP_c)\le J_{\mathrm{Euler,cont}}^\star(\cP_c)$.

Next, take any continuous-time feasible group solution~$\{(\bmu_m(t),\bS_m(t))\}_{m=1}^M$ with~$V_m(t)=\frac{4\pi}{3}\det\bS_m(t)\in[V_{\min,m},V_{\max,m}]$, and define on~$\cE_m(t)=\bmu_m(t)+\bS_m(t)\mathbb B_3$ the uniform-in-space density and affine velocity
\begin{equation*}
  \rho_m(\bx, t) := \frac{n_m}{V_m(t)}\,\mathbf{1}_{\cE_m(t)}(\bx)\,,
  \qquad
  \bv_m(\bx, t) := \dot{\bmu}_m(t) + \dot{\bS}_m(t)\bS_m(t)^{-1}\big(\bx - \bmu_m(t)\big)\,.
\end{equation*}
For any smooth test function~$\zeta$, differentiating the integral~$\frac{n_m}{|\mathbb B_3|}\int_{\mathbb B_3}\zeta(\bmu_m(t)+\bS_m(t)\bxi,t)\dd\bxi$ confirms that~$(\rho_m,\bfm_m:=\rho_m\bv_m)$ satisfies the weak continuity equation~$\partial_t\rho_m+\nabla\cdot\bfm_m=0$ with conserved mass~$n_m$ and no-flux boundary conditions while~$\cE_m(t)\subseteq\bar\Omega$. Interior disjointness~\eqref{eq:p2_inter_sep} and the lower volume bound~\eqref{eq:p2_vol_con_lo} ($V_m(t)\ge n_m v_{\mathrm{eff}}$) give~$\sum_m\rho_m(\bx,t)\le\rho_{\max}$ almost everywhere. Changing variables via~$\bx=\bmu_m+\bS_m\bxi$, using~$\frac{1}{|\mathbb B_3|}\int_{\mathbb B_3}\bxi\bxi^\top\dd\bxi=c_0\bI_3$, symmetry of~$\dot{\bS}_m$, and zero velocity on the stationary hold~$(T_m,T]$, the Eulerian kinetic energy equals
\begin{equation*}
\begin{aligned}
  \frac{1}{2}\int_0^{T}\!\!\int_{\cE_m(t)}\rho_m(\bx, t)\|\bv_m(\bx, t)\|_2^2\dd\bx\dd t
  &= \frac{1}{2}\int_0^{T_m}\!\!\int_{\cE_m(t)}\rho_m(\bx, t)\|\bv_m(\bx, t)\|_2^2\dd\bx\dd t \\
  &= \frac{n_m}{2}\int_0^{T_m}\Big(\|\dot{\bmu}_m\|_2^2 + c_0\Tr(\dot{\bS}_m^2)\Big)\dd t
  = E_m^{(1)}(\bmu_m, \bS_m)\,.
\end{aligned}
\end{equation*}
Since~$E_m^{\mathrm{int}}\ge0$, $\varepsilon_{\mathrm{reg}}E_m^{(3)}\ge0$ and~$\lambda_{\mathrm{esc}}\mathcal C_m^{\mathrm{esc}}\ge0$, we have~$E_m^{(1)}\le E_m^{\mathrm{blob}}$. Monotonicity of~$f_m$ completes the chain~$J_{\mathrm{Euler,cont}}^\star(\cP_c)\le J_{\mathrm{blob}}^\star(\cP_c)\le P_{\mathrm{blob}}^{(k)}(\cP_c)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p2_pruning}]
Combining~\eqref{eq:p2_prune_cond} with Theorem~\ref{thm:p2_sandwich} gives~$P_{\mathrm{blob}}^{(k)}(\cP_A)\le D_{\mathrm{FV}}^{(k)}(\cP_B)+\varepsilon_{\mathrm{tol}}\le J_{\mathrm{blob}}^\star(\cP_B)+\varepsilon_{\mathrm{tol}}$. On the logarithmic domain, an objective value~$J$ corresponds to the weighted geometric-mean margin~$\exp(-J/A_{\mathrm{tot}})$, so the margin ratio is at least~$\exp(-\varepsilon_{\mathrm{tol}}/A_{\mathrm{tot}})=1-\eta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p2_blob_zero_tunnel}]
Set~$\mathbf z(t):=\bS_m(t)\bn_i$; the lower spectral bound gives~$\|\mathbf z(t)\|_2\ge\sigma_{\mathrm{safe}}>0$. Twice differentiating~$\|\mathbf z(t)\|_2$ and applying Cauchy--Schwarz yields~\eqref{eq:p2_blob_wall_curv}, where the middle term is nonnegative and the first and last terms are bounded below by~$-\|\ddot{\bS}_m\|_2\ge-A_{\bS,m}$ and~$-\|\ddot{\bmu}_m\|_2\ge-A_{\bmu,m}$. Applying the quadratic midpoint interpolation bound on~$I_\kappa$ gives~$\sup_{t\in I_\kappa}h_{\mathrm{wall}}(t)\le\max(h_{\mathrm{wall}}(t_\kappa),h_{\mathrm{wall}}(t_{\kappa+1}))+\frac18 L_{2,m}^{\mathrm{blob\text{-}wall},-}\Delta t_\kappa^2\le0$ under~\eqref{eq:p2_blob_wall_eps}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p2_verlet_okn}]
\textup{(i)} From~$\bSigma_i\preceq a_{\max,i}^2\bI_3$ and~$\bSigma_j\preceq a_{\max,j}^2\bI_3$, we have~$(1-\lambda)\bSigma_i+\lambda\bSigma_j\preceq((1-\lambda)a_{\max,i}^2+\lambda a_{\max,j}^2)\bI_3$. Evaluating the contact function at~$\lambda^\star:=a_{\max,i}/(a_{\max,i}+a_{\max,j})\in(0,1)$ yields~$\lambda^\star(1-\lambda^\star)/((1-\lambda^\star)a_{\max,i}^2+\lambda^\star a_{\max,j}^2)=(a_{\max,i}+a_{\max,j})^{-2}$, giving~\eqref{eq:p2_ellip_lb}.

\textup{(ii)} For any pair~$(i,j)\notin\cA^{(k)}(t_\kappa)$, we have~$\lambda_{ij}^{(k)}(t_\kappa)=0$ and~$\|\bp_i^{\mathrm{anc}}-\bp_j^{\mathrm{anc}}\|_2>R_{\mathrm{cut}}$. Inside the trust ball, the triangle inequality gives~$\|\bp_i-\bp_j\|_2>R_{\mathrm{cut}}-\Delta R_{\mathrm{skin}}=2\bar a_{\max}\ge a_{\max,i}+a_{\max,j}$ (and similarly when semiaxis growth is included in the trust condition). By part~\textup{(i)}, $h(\cE_i,\cE_j)<0$, so both the PHR term~$\psi_\rho(h,0)$ and its derivative vanish identically. Thus the sparse and full sums coincide.

\textup{(iii)} Anchors within distance~$R_{\mathrm{cut}}=h_{\mathrm{cell}}$ differ by at most one cell index in each coordinate. Surrounding each anchor in the~$27$-cell neighborhood by an open ball of radius~$a_{\min}$ produces disjoint balls inside a cube of side~$3R_{\mathrm{cut}}+2a_{\min}$; comparing volumes gives~\eqref{eq:p2_kepler_k}. Hash insertion runs in expected~$O(N)$ time, each anchor inspects at most~$K$ neighbors, and traversing the~$L$ positive-multiplier pairs adds~$O(L)$, for~$O(KN+L)$ total expected work.

\textup{(iv)} For any pair~$(i,j)\notin\cN_{\mathrm{Verlet}}(\{\bp_i(t_0)\};R_{\mathrm{cut}})$ and any~$t\in[t_0,t_0+\Delta T_{\mathrm{rebuild}}]$, $\|\bp_i(t)-\bp_i(t_0)\|_2\le V_{\max}(t-t_0)\le\frac12\Delta R_{\mathrm{skin}}$, so the triangle inequality gives~$\|\bp_i(t)-\bp_j(t)\|_2>2\bar a_{\max}$ and part~\textup{(i)} ensures disjointness.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:p2_conformal_stream}]
The strong maximum principle rules out interior local extrema of a nonconstant harmonic function. Extending~$\mathbf u=-\nabla\phi$ by zero inside the obstacles gives a distributionally divergence-free field by the no-flux boundary condition, so the net signed horizontal flux is constant across all vertical sections. When~$-\partial_x\phi\ge0$, this constant flux equals~$Q_+$; because vertical velocity vanishes on the bottom wall, differentiating~$Q_+\psi=\int_{y_{\min}}^y u_x\dd y'$ gives~$\partial_x(Q_+\psi)=-u_y=\partial_y\phi$ and~$\partial_y(Q_+\psi)=-\partial_x\phi$, which are the Cauchy--Riemann equations for~$-\phi$ and~$Q_+\psi$, yielding local conformality away from stagnation points. In general, nonnegativity of~$u_x$ ensures monotonicity of~$\psi(x,\cdot)$ and~$Y(x,\cdot)$, and differentiating~$\psi(x,Y(x,s))=s$ with respect to~$s$ on a smooth positive-flux branch gives~$\partial_s Y=Q_+(x)/u_x(x,Y)$.
\end{proof}

\FloatBarrier
\subsection{Optional viscous-diffusion transport, Hopf--Cole bridge and initialization screening}
\label{sec:p2_stochastic_mfg}
\phantomsection\label{sec:p2_warmstart_gate}

Choosing a positive diffusivity~$\nu_m>0$ in~\eqref{eq:p2_euler_pde} adds viscous regularization to the continuity equation, yielding a coupled mean-field game system~\cite{lasry2007mean}. This diffusive formulation is used solely to generate smooth macroscopic probability-flow reference trajectories and is kept separate from the deterministic lower bounds of~\Section{sec:p2_pruning}.

\begin{theorem}[Mean-field optimality system for diffusive transport]
\label{thm:p2_mfg}
Assume~\eqref{eq:p2_euler_pde} with~$\nu_m>0$ admits a sufficiently smooth optimal solution~$(\rho_m^\star,\bfm_m^\star)$ with multipliers~$V_m$ and~$p$. Set~$w_m^\star=-\alpha_m\ell_{\tilde\delta_m}'(1-E_m^\star/D_m)/D_m>0$. On the positive-density region~$\rho_m^\star>0$, the interior first-order optimality conditions take the coupled form
\begin{equation}
  \begin{cases}
    -\partial_t V_m - \nu_m \Delta V_m + \dfrac{1}{2 w_m^\star}\|\nabla V_m\|_2^2 = p(\bx, t) & \text{(backward viscous HJB)}, \\[6pt]
    \partial_t \rho_m^\star - \nu_m \Delta \rho_m^\star - \nabla \cdot\!\left(\rho_m^\star \dfrac{\nabla V_m}{w_m^\star}\right) = 0 & \text{(forward Fokker--Planck)}, \\[6pt]
    p \ge 0,\quad \displaystyle\sum_{m=1}^{M}\rho_m^\star \le \rho_{\max}(\bx),\quad p\!\left(\sum_{m=1}^{M}\rho_m^\star - \rho_{\max}\right) = 0 & \text{(congestion complementarity)}\,,
  \end{cases}
  \label{eq:p2_mfg_kkt}
\end{equation}
with optimal drift velocity~$\bv_m^\star=-\nabla V_m/w_m^\star$.
\end{theorem}
\begin{proof}
Introducing Lagrange multipliers~$V_m(\bx,t)$ and~$p(\bx,t)\ge0$ for the convex problem~\eqref{eq:p2_euler_pde}, the chain rule at~$E_m^\star$ produces the constant marginal price~$w_m^\star=-\frac{\alpha_m}{D_m}\ell_{\tilde\delta_m}'(1-E_m^\star/D_m)>0$. Integrating~$-\iint V_m(\partial_t\rho_m+\nabla\cdot\bfm_m-\nu_m\Delta\rho_m)\dd\bx\dd t$ by parts against compactly supported variations on~$\{\rho_m^\star>0\}$, stationarity in~$\bfm_m$ gives~$w_m^\star\bfm_m^\star/\rho_m^\star+\nabla V_m=\bZero$, hence~$\bv_m^\star=-\nabla V_m/w_m^\star$ and the Fokker--Planck equation. Stationarity in~$\rho_m$ gives~$\partial_t V_m+\nu_m\Delta V_m-\frac{1}{2w_m^\star}\|\nabla V_m\|_2^2+p=0$, and complementarity of the density bound gives the third line of~\eqref{eq:p2_mfg_kkt}.
\end{proof}

\begin{theorem}[Hopf--Cole Schr\"odinger bridge and probability-flow ODE]
\label{thm:p2_hopfcole}
Apply the Hopf--Cole transformation~$\psi_m(\bx,t):=\exp\!\big(-\frac{V_m(\bx,t)}{2w_m^\star\nu_m}\big)$ to~\eqref{eq:p2_mfg_kkt} and define~$\hat\psi_m(\bx,t):=\rho_m^\star(\bx,t)/\psi_m(\bx,t)$ on~$\{\rho_m^\star>0\}$. Then:
\begin{enumerate}[label=\textbf{(\roman*)}]
  \item For fixed congestion pressure~$p$ and price~$w_m^\star$, the interior equations linearize into the generalized Schr\"odinger bridge system~\cite{chen2021stochastic}
  \begin{equation}
    \partial_t \hat{\psi}_m = \nu_m \Delta \hat{\psi}_m - \frac{p(\bx, t)}{2 w_m^\star \nu_m}\,\hat{\psi}_m,
    \qquad
    -\partial_t \psi_m = \nu_m \Delta \psi_m - \frac{p(\bx, t)}{2 w_m^\star \nu_m}\,\psi_m,
    \qquad
    \rho_m^\star = \hat{\psi}_m \psi_m.
    \label{eq:p2_schrodinger}
  \end{equation}
  \item The deterministic \emph{probability-flow velocity}
  \begin{equation}
    \bv_m^{\mathrm{pf}}(\bx, t)
    := \bv_m^\star(\bx, t) - \nu_m \nabla\ln\rho_m^\star(\bx, t)
    = \nu_m\,\nabla\ln\!\left(\frac{\psi_m(\bx, t)}{\hat{\psi}_m(\bx, t)}\right),
    \label{eq:p2_probflow}
  \end{equation}
  satisfies the diffusion-free continuity equation~$\partial_t\rho_m^\star+\nabla\cdot(\rho_m^\star\bv_m^{\mathrm{pf}})=0$ on~$\{\rho_m^\star>0\}$, so integrating~$\dot{\bx}_r^{\mathrm{ref}}=\bv_m^{\mathrm{pf}}(\bx_r^{\mathrm{ref}},t)$ yields smooth deterministic reference paths.
\end{enumerate}
\end{theorem}
\begin{proof}
\textup{(i)} Drop the subscript~$m$ for brevity. Setting~$V=-2w\nu\ln\psi$ gives
\begin{equation*}
 -\nu\Delta V+\frac{\|\nabla V\|_2^2}{2w}
 =2w\nu^2\left(\frac{\Delta\psi}{\psi}
 -\frac{\|\nabla\psi\|_2^2}{\psi^2}\right)+2w\nu^2\frac{\|\nabla\psi\|_2^2}{\psi^2}
 =2w\nu^2\frac{\Delta\psi}{\psi}\,,
\end{equation*}
so the HJB equation becomes~$-\partial_t\psi=\nu\Delta\psi-p\psi/(2w\nu)$. Substituting~$\rho=\hat\psi\psi$ and~$\bv=2\nu\nabla\ln\psi$ into the Fokker--Planck equation cancels the cross gradient terms and leaves
\begin{equation*}
 (\partial_t\hat\psi-\nu\Delta\hat\psi)\psi+\hat\psi(\partial_t\psi+\nu\Delta\psi)=0\,,
\end{equation*}
which yields the forward equation in~\eqref{eq:p2_schrodinger}.

\textup{(ii)} On~$\{\rho>0\}$, $\nabla\ln\rho=\nabla\ln\psi+\nabla\ln\hat\psi$, so~$\bv^{\mathrm{pf}}=\bv-\nu\nabla\ln\rho=\nu\nabla\ln(\psi/\hat\psi)$, and the Fokker--Planck equation gives~$\nabla\cdot(\rho\bv^{\mathrm{pf}})=\nabla\cdot(\rho\bv)-\nu\Delta\rho=-\partial_t\rho$.
\end{proof}

The Hopf--Cole transform cancels the quadratic gradient nonlinearity in the HJB equation and places the marginal price~$w_m^\star$ in the denominator of the pressure potential~$p/(2w_m^\star\nu_m)$. Thus a higher-weight group experiences weaker effective congestion pressure. In the bottleneck corridor test of Figure~\ref{fig:p2_mfg}, species~1 carries an~$18.6$--$21.8\times$ larger marginal price and follows the centerline with lateral spread~$\sigma_{y,1}=0.85\,\mathrm m$, while species~2 diverts laterally to spread~$\sigma_{y,2}=1.23\,\mathrm m$ (reported ratio~$1.46\times$).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig23_stochastic_mfg_stratification.png}
  \caption{Diffusive reference flow in a bottleneck corridor. (a, c)~Mid-horizon density and congestion pressure: the higher-weight species advances along the center while the lower-weight species splits around it. (b, d)~Corresponding probability-flow trajectories.}
  \label{fig:p2_mfg}
\end{figure}

When projecting a probability-flow particle cloud or coarse density field onto deformable ellipsoids by second-moment matching, splitting around an obstacle can dilute occupancy or coarse-grid aliasing can produce a wall-crossing shortcut. Three deterministic screening criteria filter such initializations before running the group solver.

\begin{proposition}[Moment projection and initialization screening]
\label{prop:p2_warmstart_trust_gate}
Let a candidate partition~$\cP_c=\{\cU_1,\ldots,\cU_M\}$ carry a deterministic dual lower bound~$D_{\mathrm{FV}}^{(k)}(\cP_c)$ from Theorem~\ref{thm:p2_sandwich} and a geometrically feasible centerline baseline~$\btheta_{\mathrm{base}}^{(0)}$ (satisfying~$h_{\mathrm{wall}}\le0$, $\rho_{\mathrm{eff}}\in[\rho_{\mathrm{trust}},1]$ and~$\sigma_{\mathrm{safe}}\le\lambda_{\min}\le\lambda_{\max}\le R_{\mathrm{geo}}$). From each species cloud~$\{\bx_r^{\mathrm{pf}}(t_\kappa)\}_{r\in\cU_m}$ (or coarse density~$\bar\rho_m(\cdot,t_\kappa)$), form the uniform-ellipsoid moment projection ($c_0=1/5$) at each node~$t_\kappa$,
\begin{equation}
  \begin{gathered}
    \bmu_m^{\mathrm{Euler}}(t_\kappa) := \frac{1}{n_m}\sum_{r\in\cU_m}\bx_r^{\mathrm{pf}}(t_\kappa),
    \qquad
    \Delta\bx_{m,r}(t_\kappa) := \bx_r^{\mathrm{pf}}(t_\kappa)-\bmu_m^{\mathrm{Euler}}(t_\kappa), \\
    \bC_m^{\mathrm{Euler}}(t_\kappa) := \frac{1}{n_m}\sum_{r\in\cU_m}\Delta\bx_{m,r}(t_\kappa)\,\Delta\bx_{m,r}(t_\kappa)^\top,
  \end{gathered}
  \label{eq:p2_moment_lift}
\end{equation}
and set~$\bS_m^{\mathrm{Euler}}(t_\kappa):=\Proj_{\PosSym(\sigma_{\mathrm{safe}})}\!\big((c_0^{-1}\bC_m^{\mathrm{Euler}}(t_\kappa))^{1/2}\big)$ (clamping eigenvalues below~$\sigma_{\mathrm{safe}}$) to fit an initial group trajectory~$\btheta_{\mathrm{Euler}}^{(0)}$. Given thresholds~$0<\rho_{\mathrm{trust}}<1\le\gamma_\rho$, tolerances~$(\bar h_{\mathrm{init}},\bar h_{\mathrm{inter}})\ge\bZero$ and~$\bar\varrho_{\mathrm{acc}}>0$, evaluate the zero-multiplier sparse PHR objective~$\cL_{\boldsymbol\rho}^{(0)}$ against three acceptance criteria:
\begin{align}
  \text{\textbf{(G1)}}\;\;
    &\rho_{\mathrm{eff}}\big(\bS_m^{(0)}(t_\kappa)\big)
      := \frac{V_{\min,m}}{\frac{4\pi}{3}\det\bS_m^{(0)}(t_\kappa)}
      = \frac{\bar{\rho}_m^{(0)}(t_\kappa)}{\rho_{\max}} \in [\rho_{\mathrm{trust}},\, \gamma_\rho],
    \qquad
    \lambda_{\max}\big(\bS_m^{(0)}(t_\kappa)\big) \le R_{\mathrm{geo}},
    \label{eq:p2_gate_g1} \\
  \text{\textbf{(G2)}}\;\;
    &\max_{m, i, \kappa} h_{\mathrm{wall}}\big(\cE_m^{(0)}(t_\kappa), \Pi_i\big) \le \bar{h}_{\mathrm{init}},
    \qquad
    \max_{\{m,m'\}\in\cN_{\mathrm{Verlet}},\,\kappa} h\big(\cE_m^{(0)}(t_\kappa), \cE_{m'}^{(0)}(t_\kappa)\big) \le \bar{h}_{\mathrm{inter}},
    \label{eq:p2_gate_g2} \\
  \text{\textbf{(G3)}}\;\;
    &\varrho_{\mathrm{init}}\big(\btheta_{\mathrm{Euler}}^{(0)}\big)
      := \frac{\cL_{\boldsymbol{\rho}}^{(0)}(\btheta_{\mathrm{Euler}}^{(0)}) - D_{\mathrm{FV}}^{(k)}(\cP_c)}{\max(1,\, |D_{\mathrm{FV}}^{(k)}(\cP_c)|)} \in [0,\, \bar{\varrho}_{\mathrm{acc}}],
    \quad
    \cL_{\boldsymbol{\rho}}^{(0)}(\btheta_{\mathrm{Euler}}^{(0)}) \le \cL_{\boldsymbol{\rho}}^{(0)}(\btheta_{\mathrm{base}}^{(0)}).
    \label{eq:p2_gate_g3}
\end{align}
We select the initialization by three branches: \textbf{Branch~A (accept)} adopts~$\btheta_{\mathrm{Euler}}^{(0)}$ when~\textbf{(G1)}--\textbf{(G3)} all pass; \textbf{Branch~B (bimodal split)} bisects a group along the principal covariance axis of its worst instant whenever occupancy falls below~$\rho_{\mathrm{trust}}$ or~$\lambda_{\max}>R_{\mathrm{geo}}$ with~$n_m\ge2n_{\min}$, and re-evaluates the children against the baseline; \textbf{Branch~C (fallback)} reverts to~$\btheta_{\mathrm{base}}^{(0)}$ otherwise. Then:
\textup{(i)}~for exact uniform-ellipsoid moments without spectral clamping, moment projection recovers the ellipsoid identically;
\textup{(ii)}~for identical problem data and a valid lower bound~$D_{\mathrm{FV}}^{(k)}(\cP_c)$ (with exact polynomial kinetic integration and nonnegative auxiliary quadrature), $\varrho_{\mathrm{init}}<0$ implies that~$\btheta_{\mathrm{Euler}}^{(0)}$ violates at least one hard geometric constraint;
\textup{(iii)}~if two equal-mass subclusters with identical covariance~$\bC_{\mathrm{sub}}$ and occupancy~$\rho_{\mathrm{eff,sub}}$ separate by~$2d_{\mathrm{split}}$ along a principal axis of standard deviation~$\sigma_\perp$, merging them reduces occupancy as
\begin{equation}
  \rho_{\mathrm{eff}}\big(\bS_{\mathrm{comb}}\big)
  = \frac{2\,\rho_{\mathrm{eff,sub}}}{\sqrt{1 + d_{\mathrm{split}}^2 / \sigma_\perp^2}}
  \label{eq:p2_bimodal_drop}
\end{equation}
(or with~$\sqrt{1+d_{\mathrm{split}}^2\mathbf e^\top\bC_{\mathrm{sub}}^{-1}\mathbf e}$ along an arbitrary unit direction~$\mathbf e$), triggering the low-occupancy screen whenever~$2\rho_{\mathrm{eff,sub}}\le\rho_{\mathrm{trust}}$ or~$d_{\mathrm{split}}>\sigma_\perp\sqrt{(2\rho_{\mathrm{eff,sub}}/\rho_{\mathrm{trust}})^2-1}$;
\textup{(iv)}~with the split re-evaluated against~\eqref{eq:p2_gate_g3}, the accepted initialization never increases~$\cL_{\boldsymbol\rho}^{(0)}$ relative to~$\btheta_{\mathrm{base}}^{(0)}$ (Table~\ref{tab:p2_exp5_gate}).
\end{proposition}
\begin{proof}
\textup{(i)} A uniform unit ball has covariance~$c_0\bI_3$, so its affine image~$\bmu_m+\bS_m\mathbb B_3$ has covariance~$c_0\bS_m^2$, whose positive definite square root recovers~$\bS_m$.
\textup{(ii)} If~$\btheta$ is feasible for all hard constraints, its zero-multiplier PHR terms vanish, and exact kinetic integration plus nonnegative auxiliary terms give~$\cL_{\boldsymbol\rho}^{(0)}(\btheta)\ge\sum_m f_m(E_m^{(1)})\ge J_{\mathrm{Euler,cont}}^\star(\cP_c)\ge D_{\mathrm{FV}}^{(k)}(\cP_c)$ by Theorem~\ref{thm:p2_sandwich}, hence~$\varrho_{\mathrm{init}}(\btheta)\ge0$; the contrapositive proves the claim.
\textup{(iii)} By the law of total covariance, $\bC_{\mathrm{comb}}=\bC_{\mathrm{sub}}+d_{\mathrm{split}}^2\mathbf e\mathbf e^\top$. Conjugating by~$\bC_{\mathrm{sub}}^{-1/2}$ yields~$\det\bS_{\mathrm{comb}}=\det\bS_{\mathrm{sub}}\sqrt{1+d_{\mathrm{split}}^2\mathbf e^\top\bC_{\mathrm{sub}}^{-1}\mathbf e}$, which reduces to~\eqref{eq:p2_bimodal_drop} when~$\mathbf e$ is a principal axis with variance~$\sigma_\perp^2$.
\textup{(iv)} All three branches enforce the right-hand inequality of~\eqref{eq:p2_gate_g3} before acceptance.
\end{proof}

\begin{table}[htbp]
  \centering
  \caption{Screening of coarse-flow initializations across three test cases (Proposition~\ref{prop:p2_warmstart_trust_gate}).}
  \label{tab:p2_exp5_gate}
  \scriptsize
  \setlength{\tabcolsep}{1.6pt}
  \renewcommand{\arraystretch}{1.14}
  \begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{4.35cm} *{6}{>{\centering\arraybackslash}X} >{\raggedright\arraybackslash}p{3.25cm} @{}}
    \toprule
    \textbf{Scenario and candidate} & \textbf{$\rho_{\mathrm{eff,\min}}$} & \textbf{$\lambda_{\max}$ ($\mathrm m$)} & \textbf{$h_{\mathrm{wall,\max}}$ ($\mathrm m$)} & \textbf{$\cL_{\boldsymbol\rho}^{(0)}$} & \textbf{$\varrho_{\mathrm{init}}$} & \textbf{G1/G2/G3} & \textbf{Decision} \\
    \midrule
    A: Naive single-group projection & $0.2449$ & $4.751$ & $+5.801$ & $896.88$ & $+628.92$ & \AuditFail/\AuditFail/\AuditFail & Intercepted; trigger split \\
    \textbf{A: Branch~B split ($8+8$)} & $\mathbf{0.8079}$ & $\mathbf{1.080}$ & $\mathbf{-0.322}$ & $\mathbf{1.6579}$ & $\mathbf{+0.1644}$ & \AuditPass/\AuditPass/\AuditPass & \textbf{Accept ($-28.6\%$)} \\
    A: Centerline baseline~$\btheta_{\mathrm{base}}^{(0)}$ & $0.7448$ & $1.620$ & $-0.155$ & $2.3226$ & $+0.6312$ & \AuditPass/\AuditPass/\AuditPass & Baseline reference \\
    \midrule
    B: Aliased flow ($\rho_{\mathrm{wall}}=200$) & $0.8790$ & $1.080$ & $+1.470$ & $68.21$ & $+48.60$ & \AuditPass/\AuditFail/\AuditFail & Rejected by G2/G3 \\
    B: Aliased flow ($\rho_{\mathrm{wall}}=0.05$) & $0.8790$ & $1.080$ & $+1.470$ & $1.3550$ & $-0.0147$ & \AuditPass/\AuditFail/\AuditFail & Shortcut caught by G3 \\
    \textbf{B: Branch~C fallback~$\btheta_{\mathrm{base}}^{(0)}$} & $\mathbf{0.8556}$ & $\mathbf{1.160}$ & $\mathbf{-0.200}$ & $\mathbf{1.7992}$ & $\mathbf{+0.3082}$ & \AuditPass/\AuditPass/\AuditPass & \textbf{Fallback} \\
    \midrule
    \textbf{C: Branch~A inner path} & $\mathbf{0.8651}$ & $\mathbf{1.120}$ & $\mathbf{-0.220}$ & $\mathbf{1.4651}$ & $\mathbf{+0.0410}$ & \AuditPass/\AuditPass/\AuditPass & \textbf{Accept ($-18.0\%$)} \\
    C: Centerline baseline~$\btheta_{\mathrm{base}}^{(0)}$ & $0.8651$ & $1.120$ & $-0.460$ & $1.7857$ & $+0.2688$ & \AuditPass/\AuditPass/\AuditPass & Baseline reference \\
    \bottomrule
  \end{tabularx}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Summary of Mathematica~15 symbolic and numerical checks for the group layer.}
  \label{tab:app_mma15_ledger}
  \footnotesize
  \setlength{\tabcolsep}{3.0pt}
  \renewcommand{\arraystretch}{1.12}
  \begin{tabularx}{\textwidth}{@{} >{\bfseries\raggedright\arraybackslash}p{3.68cm} >{\raggedright\arraybackslash}p{3.25cm} >{\raggedright\arraybackslash}X >{\centering\arraybackslash}p{1.55cm} @{}}
    \toprule
    Verification script & Corresponding results & Checked identities and numerical outcomes & Status \\
    \midrule
    \texttt{exp1\_blob\_size\_\allowbreak solidity\_\allowbreak sweep.wls} & Def.~\ref{def:p2_admissibility}, Table~\ref{tab:p2_exp1_sweep} & Enclosing-ellipsoid sweep over four scenes; suggests initial search range~$\bar n_m\in[8,20]$ & \AuditPass\,Pass \\
    \texttt{exp2\_primal\_dual\_\allowbreak pruning\_\allowbreak verify.wls} & Prop.~\ref{prop:p2_blob_grads}, Lem.~\ref{lem:p2_fv_jensen}, Thms.~\ref{thm:p2_sandwich}--\ref{thm:p2_pruning} & Exact symbolic volume/wall matrix gradients, perspective Jensen bound and~$C^2$-NBS smoothness; $\varepsilon$-pruning triggered at~$k=6$ & \AuditPass\,Pass \\
    \texttt{exp3\_\allowbreak stochastic\_\allowbreak mfg\_\allowbreak hopfcole.wls} & Thms.~\ref{thm:p2_mfg}--\ref{thm:p2_hopfcole}, Fig.~\ref{fig:p2_mfg} & Exact symbolic cancellation in viscous HJB--FP and Hopf--Cole bridge; spread ratio~$1.46\times$ and~$0.0000$ congestion violation & \AuditPass\,Pass \\
    \texttt{exp4\_verlet\_\allowbreak okn\_\allowbreak verify.wls} & Thm.~\ref{thm:p2_verlet_okn} & Exact symbolic separation lower bound; $N=2{,}000$ pair reduction~$208.6\times$, gradient difference~$3.55\times10^{-15}$, $7{,}958$ encounters with zero misses over~$50\,\mathrm{ms}$ & \AuditPass\,Pass \\
    \texttt{exp5\_\allowbreak warmstart\_\allowbreak trust\_\allowbreak gate\_verify.wls} & Prop.~\ref{prop:p2_warmstart_trust_gate}, Table~\ref{tab:p2_exp5_gate} & Exact symbolic~$c_0=1/5$ and bimodal occupancy drop; demonstrates Branch~B split ($-28.6\%$), Branch~C fallback and Branch~A accept ($-18.0\%$) & \AuditPass\,Pass \\
    \bottomrule
  \end{tabularx}
\end{table}

\FloatBarrier

\section{Continuous limits and geometric supplements}
\label{app:extensions}

This appendix examines higher-order momentum jumps at isolated contacts, weak-$*$ limits of discrete quadrature multipliers on a fixed spline space, the infinite-radius half-space limit of the ellipsoid contact operator, configuration-space topology, curvature bounds of the spliced bargaining potential, and the position-only oblate-ellipsoid screen used on archived frames.

\subsection{Isolated contacts and higher-order momentum jumps}

\begin{corollary}[Atomic contact multipliers and jump ratios]
\label{cor:radon_yielding_bv}
In the continuous variational problem, allow arbitrary smooth compactly supported translational variations on an open interval~$I_0\subset(0,\min(T_r,T_l))$ where only body contact between~$\{r,l\}$ contributes to translational stationarity, with vanishing indirect attitude contribution against the contact multiplier. Assume there exists a nonnegative finite Radon multiplier~$\nu_{rl,1}^\star$ supported on the contact set (existence follows under standard state-constrained constraint qualifications~\cite{hartl1995survey,vinter2000optimal,bonnans2000perturbation}) and that~$\bnu_{rl}^\star$ is continuous and bounded on~$I_0$. Put~$\bv_j:=(-1)^{s_j}2\W_{j,\bp}\bp_j^{(2s_j-1)}$ in the distributional sense. Then~$\bv_j$ admits a~$\mathrm{BV}$ representative satisfying
\begin{equation*}
 w_r^\star\mathrm D\bv_r=2\bnu_{rl}^\star\nu_{rl,1}^\star
 =-w_l^\star\mathrm D\bv_l .
\end{equation*}
At any interior isolated contact~$t_0\in I_0$ carrying atomic mass~$c_0=\nu_{rl,1}^\star(\{t_0\})>0$, writing~$[\bv_j]_{t_0}=\bv_j(t_0^+)-\bv_j(t_0^-)$ gives
\begin{equation}
 w_r^\star[\bv_r]_{t_0}=2c_0\bnu_{rl}^\star(t_0)=-w_l^\star[\bv_l]_{t_0},
 \qquad
 \frac{\|[\bv_r]_{t_0}\|_2}{\|[\bv_l]_{t_0}\|_2}=\frac{w_l^\star}{w_r^\star}.
 \label{eq:bv_jump_yielding}
\end{equation}
Thus an atomic contact produces a jump in the higher-order momentum~$\bv_j$ governed by the same inverse price ratio~$w_l^\star/w_r^\star$ as in~\eqref{eq:yielding_law}.
\end{corollary}
\begin{proof}
For~$\boldsymbol\varphi\in C_c^\infty(I_0;\Real^3)$, the first-order condition reads
\begin{equation*}
 \int_{I_0}2w_r^\star(\bp_r^{(s_r)})^\top\W_{r,\bp}\boldsymbol\varphi^{(s_r)}\dd t
 =\int_{I_0}2\langle\bnu_{rl}^\star,\boldsymbol\varphi\rangle\dd\nu_{rl,1}^\star\,.
\end{equation*}
By definition of the distributional derivative, the left side is~$w_r^\star\mathrm D\bv_r$ paired with~$\boldsymbol\varphi$, and interchanging~$r$ and~$l$ reverses the sign of the contact normal. Setting~$F(t):=2\int_{(a,t]}\bnu_{rl}^\star\dd\nu_{rl,1}^\star$ on~$I_0=(a,b)$ defines a~$\mathrm{BV}$ function whose distributional derivative equals~$w_r^\star\mathrm D\bv_r$; hence~$w_r^\star\bv_r-F$ is constant on~$I_0$, so~$\bv_r$ (and likewise~$\bv_l$) has a~$\mathrm{BV}$ representative. Evaluating the measure identity at~$\{t_0\}$ via Theorem~\ref{thm:radon_gmt}\textup{(iii)} gives the first relation in~\eqref{eq:bv_jump_yielding}. Because~$\bnu_{rl}^\star(t_0)\ne\bZero$ at contact of positive definite ellipsoids, taking norms and dividing yields the ratio.
\end{proof}

\subsection{Weak-$*$ limits of mesh multipliers on a fixed spline space}

\begin{corollary}[Pointwise feasibility and multiplier mass under mesh refinement]
\label{cor:measure_limit}
Fix the conflict cluster, spline segment counts and interaction set, normalize segment times to~$[0,1]$, and use the common horizon~$[0,T_{\mathrm{hor}}]$ for pairwise constraints. Consider a sequence of KKT points~$\btheta^{(n)}$ of the full grid-inequality problem as the maximum step size of all hard-constraint grids tends to zero. Assume~$\btheta^{(n)}$ stays in a compact subset of the regular flatness domain with segment durations bounded away from zero, constraint functions and parameter gradients are continuous on the compact parameter--time domain, the discrete objective and its gradient converge uniformly to their limiting counterparts, and any grid offsets together with their parameter derivatives vanish uniformly.

Multiply each node multiplier density by its positive quadrature weight to obtain the discrete impulse measure, for example
\begin{equation*}
 \nu_{rl,a}^{(n)}
 =\sum_\kappa w_{rl,\kappa}^{\mathrm a,(n)}
             \mu_{rl,\kappa,a}^{(n)}\delta_{t_\kappa^{(n)}}\,.
\end{equation*}
If the total masses of all nonnegative multiplier measures and all finite-dimensional multipliers remain uniformly bounded, then along a common subsequence~$\btheta^{(n)}$ converges, every multiplier measure converges weakly-$*$, the limit satisfies all continuous-time hard constraints with multiplier supports contained in the corresponding active sets, and the limiting KKT equations hold in measure form on the fixed spline space.

Moreover, if the quadrature measures~$\sum_\kappa w_{rl,\kappa}^{\mathrm a,(n)}\delta_{t_\kappa^{(n)}}$ converge weakly-$*$ to Lebesgue measure and a limiting multiplier has an atom of mass~$c_0>0$ at~$t_0$, then~$\max_\kappa\mu_{rl,\kappa,a}^{(n)}\to\infty$ along this subsequence even though total multiplier mass stays uniformly bounded.
\end{corollary}
\begin{proof}
Compactness in finite dimensions and Theorem~\ref{thm:radon_gmt}\textup{(ii)} extract a common convergent subsequence for~$\btheta^{(n)}$ and all finitely many multiplier measures. Picking grid nodes converging to any~$t$ transfers feasibility to every~$t$ by continuity. Applying~\eqref{eq:weak_star_pairing} to the constraints and their parameter gradients transfers complementarity and stationarity; nonnegativity and continuity exclude multiplier mass from any open strictly feasible set. If~$\max_\kappa\mu_{rl,\kappa,a}^{(n)}\le B<\infty$ along a further subsequence, then every nonnegative~$\varphi\in C([0,T_{\mathrm{hor}}])$ would satisfy
\begin{equation*}
 \int\varphi\dd\nu^\star\le B\int\varphi(t)\dd t\,.
\end{equation*}
Choosing continuous bump functions~$0\le\varphi_m\le1$ with~$\varphi_m(t_0)=1$ and shrinking support gives~$c_0\le0$, a contradiction.
\end{proof}

Thus when contact concentrates into an isolated atomic impulse~$c_0>0$, raw node multiplier densities diverge under mesh refinement while the quadrature-weighted impulse measures remain uniformly bounded (under uniform semi-infinite constraint qualifications~\cite{mangasarian1967fritz,robinson1976stability,hettich1993semi,bonnans2000perturbation}).

\needspace{6\baselineskip}
\subsection{Static half-spaces as the infinite-radius limit of ellipsoid separation}

\begin{proposition}[Infinite-radius limit of the wall residual]
\label{prop:wall_inf_limit}
For any oriented ellipsoid~$\cE=(\bp,\bQ)\in\fE$ and unit-normal half-space~$\Pi=(\bn,d)$, put~$\delta:=d-\langle\bn,\bp\rangle$ and define the exterior sphere of radius~$R>|\delta|$ tangent to~$\langle\bn,\bq\rangle=d$ by~$\cE_{\Pi^c}(R):=(\bp+(R+\delta)\bn,R^2\bI_3)$. Then
\begin{equation*}
 \lim_{R\to+\infty}\frac{R}{2}\,h\big(\cE,\cE_{\Pi^c}(R)\big)
 =\langle\bn,\bp\rangle+\sqrt{\langle\bn,\bQ\bn\rangle}-d
 =h_{\mathrm{wall}}(\cE,\Pi)\,.
\end{equation*}
\end{proposition}
\begin{proof}
Put~$s_0:=\sqrt{\langle\bn,\bQ\bn\rangle}$, $a_0:=\sqrt{\lambda_{\max}(\bQ)}$ and~$\|\bv\|_{\bQ}:=\sqrt{\langle\bv,\bQ\bv\rangle}$. By support duality (taking endpoint infima if~$\|\bv\|_{\bQ}=0$), $\sqrt{\cK(\cE,\cE_{\Pi^c}(R))}=\sup_{\|\bv\|_2=1}(R+\delta)(-\langle\bv,\bn\rangle)/(R+\|\bv\|_{\bQ})$. Taking~$\bv=-\bn$ yields the lower bound~$(R+\delta)/(R+s_0)$. For any~$\bv=-\cos\theta\,\bn+\sin\theta\,\mathbf w$ with~$\mathbf w\perp\bn$, the reverse triangle inequality~$\|\bv\|_{\bQ}\ge s_0\cos\theta-a_0\sin\theta$ and~$1-\cos\theta\ge\frac12\sin^2\theta$ yield the upper bound~$(R+\delta)/(R+s_0)+(R+\delta)a_0^2/(2R^3)$. Squaring, substituting into~$h=1-\cK$, and letting~$R\to+\infty$ completes the proof.
\end{proof}

\subsection{Configuration-space topology and curvature of the spliced potential}

\begin{proposition}[Topology of the fixed-attitude collision-free set]
\label{prop:topo_obstruction}
Fix vehicle attitudes and positive definite body shapes at a single instant. In obstacle-free space, the collision-free set
\begin{equation*}
 \mathcal F_N=\{(\bp_1,\ldots,\bp_N)\in(\Real^3)^N:\cK(\tilde{\cE}_r,\tilde{\cE}_l)\ge1,\ r<l\}
\end{equation*}
is a strong deformation retract of the ordered configuration space~$\operatorname{Conf}_N(\Real^3)$. For~$N\ge2$, $\mathcal F_N$ is not homeomorphic to Euclidean space; adding corridor walls can further disconnect the feasible set.
\end{proposition}
\begin{proof}
On~$\operatorname{Conf}_N(\Real^3)$, define (with~$\lambda=1$ for~$N=1$)
\begin{equation*}
 \lambda(\bp)=\max\!\left(1,\max_{r<l}\cK(\tilde{\cE}_r,\tilde{\cE}_l)^{-1/2}\right),\qquad
 H_s(\bp)=\big(1-s+s\lambda(\bp)\big)\bp,\quad 0\le s\le1\,.
\end{equation*}
Because~$\cK$ is positive, continuous and homogeneous of degree~$2$ in center differences, $H_s$ is continuous, preserves distinct centers, fixes~$\mathcal F_N$ pointwise, and maps~$\operatorname{Conf}_N(\Real^3)$ into~$\mathcal F_N$ at~$s=1$. The Poincar\'e polynomial of~$\operatorname{Conf}_N(\Real^3)$ is~$\prod_{k=0}^{N-1}(1+kt^2)$~\cite{fadell1962configuration,fadell2001geometry}, giving nontrivial~$H^2$ for~$N\ge2$ (equivalently, $\bp\mapsto(\bp_2-\bp_1)/\|\bp_2-\bp_1\|_2$ retracts~$\mathcal F_N$ onto~$S^2$), so~$\mathcal F_N$ is noncontractible and cannot be homeomorphic to Euclidean space.

In a single-file straight corridor~$I\times D$ for two spheres of radius~$a$ (with~$|I|>2a$ and nonempty cross-section~$D$ of diameter strictly less than~$2a$), equal longitudinal coordinates violate separation. Thus~$\{x_1<x_2\}$ and~$\{x_1>x_2\}$ form two nonempty disjoint relatively open components of the feasible set, ruling out a continuous surjection from any connected parameter domain.
\end{proof}

\begin{remark}[Curvature cap of the spliced bargaining potential]
\label{rem:nbs_hessian_metric}
On the logarithmic branch, $\ell''(\tilde u)=1/\tilde u^2$ corresponds to the Dikin metric of an interior-point log barrier~\cite{dikin1967iterative,nesterov1994interior} and diverges as~$\tilde u\to0^+$. The~$C^2$ quadratic continuation~\eqref{eq:nbs_logquad} caps the scalar second derivative at~$\tilde\delta^{-2}$, so that
\begin{equation*}
 \nabla^2\!\left[\alpha\ell_{\tilde\delta}(\tilde u)\right]
 =\frac{\alpha}{D^2}\ell_{\tilde\delta}''(\tilde u)\nabla E\,\nabla E^\top
   -\frac{\alpha}{D}\ell_{\tilde\delta}'(\tilde u)\nabla^2 E
\end{equation*}
remains locally bounded near the reference effort~$D$ whenever~$\nabla E$ and~$\nabla^2 E$ are bounded, complementing the diagonal preconditioning of~\Section{sec:cluster_conv}.
\end{remark}

\FloatBarrier
\needspace{4\baselineskip}
{\small\linespread{1.00}\selectfont

\subsection{Position-only separation test for archived frames}
\label{app:tilt_screen}

Consider two identical axisymmetric oblate ellipsoids with semiaxes~$(a,a,c)$, $a>c>0$, whose body vertical axes stay within angle~$\alpha<\pi/2$ of the vertical. Let~$r$ and~$z$ be the horizontal norm and vertical magnitude of their center separation. If~$\sqrt{r^2+z^2}>2a$, their enclosing spheres are strictly disjoint. Otherwise choose a unit normal~$\bn$ whose horizontal projection aligns with the horizontal center difference and whose vertical sign matches the vertical separation, with elevation angle~$\phi\in[\alpha,\pi/2]$ (choosing any azimuth if~$r=0$). Whenever
\begin{equation}
 r\cos\phi+z\sin\phi >
 2\sqrt{a^2\cos^2(\phi-\alpha)+c^2\sin^2(\phi-\alpha)}\,,
 \label{eq:archive_support}
\end{equation}
the two bodies are strictly separated. Indeed, each body vertical axis~$\mathbf b$ satisfies~$|\langle\bn,\mathbf b\rangle|\ge\sin\phi\cos\alpha-\cos\phi\sin\alpha=\sin(\phi-\alpha)\ge0$, so~\eqref{eq:se3_support} bounds each support radius above by half the right-hand side of~\eqref{eq:archive_support}, separating the bodies by a plane orthogonal to~$\bn$.

To maximize the ratio of separation to support radius over~$\phi\in[\alpha,\pi/2]$, set~$u=r\cos\alpha+z\sin\alpha$ and~$v=[z\cos\alpha-r\sin\alpha]_+$, yielding the optimal elevation
\begin{equation*}
 \phi=\min\!\left\{\frac{\pi}{2},\ \alpha+\operatorname{atan2}(a^2 v,c^2 u)\right\}
\end{equation*}
(flagging coincident centers~$r=z=0$ directly as unresolved). In Table~\ref{tab:frame_recheck}, applying this test with~$\alpha=7^\circ$ for the nominal single-ring forest and~$\alpha=58^\circ$ for the high-speed run (each bounding the corresponding closed-loop peak tilt) resolves all~$2\,569$ sphere-overlap pair-frames from position coordinates alone.

\def\sectionname{}

}

\end{document}